\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing}
\usepackage{xurl,etoolbox,float,fancyvrb}
\usepackage[bookmarksnumbered=true,pdfstartview=FitH,colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\usepackage{bookmark}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}
\renewcommand{\themaintheorem}{\Alph{maintheorem}}
\theoremstyle{definition}

\theoremstyle{remark}

\microtypesetup{expansion=false}
\allowdisplaybreaks[2]

\theoremstyle{definition}
\newtheorem{research}{Question}
\AtBeginEnvironment{research}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{theorem}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{maintheorem}{\Needspace{6\baselineskip}}
\AtBeginEnvironment{lemma}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proposition}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{corollary}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proof}{\Needspace{3\baselineskip}}
\newcommand{\piece}[3]{%
  \par\Needspace{14\baselineskip}
  \setcounter{section}{0}\setcounter{subsection}{0}\setcounter{maintheorem}{0}%
  \setcounter{figure}{0}\setcounter{table}{0}%
  \renewcommand{\thesection}{#1.\arabic{section}}%
  \renewcommand{\theHsection}{#1.\arabic{section}}%
  \renewcommand{\theHequation}{\theHsection.\arabic{equation}}%
  \renewcommand{\theHtheorem}{\theHsection.\arabic{theorem}}%
  \renewcommand{\themaintheorem}{#1.\Alph{maintheorem}}%
  \renewcommand{\theHmaintheorem}{#1.\arabic{maintheorem}}%
  \renewcommand{\thefigure}{#1.\arabic{figure}}%
  \renewcommand{\theHfigure}{#1.\arabic{figure}}%
  \renewcommand{\thetable}{#1.\arabic{table}}%
  \renewcommand{\theHtable}{#1.\arabic{table}}%
  \phantomsection\label{part:#3}\pdfbookmark[0]{#1. #2}{unit#3}%
  \begin{center}\large\bfseries #1. #2\end{center}\par\nobreak}
\providecommand{\theHmaintheorem}{}
\providecommand{\theHtheorem}{}
\providecommand{\theHtable}{}
\providecommand{\theHfigure}{}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={The Varga–Carpenter conjecture and 370 decimal places of Bernstein's constant}}
\title[The Varga--Carpenter conjecture]{The Varga--Carpenter conjecture and 370 decimal\\ places of Bernstein's constant}
\author{Eren Ercan}
\email{eren321@gmail.com}
\begin{document}
\begin{abstract}
We prove the Varga--Carpenter conjecture for $B_n=2nE_{2n}(|x|)$ on $[-1,1]$. Every truncation at every degree has an error of the sign of the first omitted term and smaller magnitude. Every normalized remainder has positive divided differences of all orders in $-1/n^2$. The associated Hankel minors are strictly positive through order $24$. We also prove the conformal mapping conjecture of Nazarov, Peherstorfer, Volberg and Yuditskii for $|x|$.

Continuation of the extremal error gives $370$ decimal places of Bernstein's constant. Any $48$ samples of a normalized remainder admit positive quadrature on $24$ atoms, with initial coefficients allowed in place of samples. For the first $252$ degrees we obtain $126$ atoms. We give equivalent conditions for one measure to represent every degree. We quantify the recovery of growing coefficient indices and determine the shift needed to preserve Hankel positivity under geometric perturbations of a moment sequence.
\end{abstract}
\maketitle
Two positivity assertions enter the argument. Divided differences control every truncation. A positive measure interpolating all degrees would impose additional inequalities on Hankel minors. We prove finite interpolation results and give a separate stability criterion for minors of arbitrary order.

\par\medskip
\noindent\begin{minipage}{\linewidth}
\small\renewcommand{\arraystretch}{1.08}
\begin{tabularx}{\linewidth}{@{}r>{\raggedright\arraybackslash}Xr@{}}
\toprule
I. & \hyperref[part:unitI]{Alternating remainders and the value of the constant} & \pageref{part:unitI}\\
II. & \hyperref[part:unitII]{Stability of the Hankel minors under perturbation} & \pageref{part:unitII}\\
\bottomrule
\end{tabularx}
\end{minipage}\par\medskip

\begingroup
\piece{I}{Alternating remainders and the value of the constant}{unitI}
\definecolor{ink}{RGB}{26,69,101}
\definecolor{sea}{RGB}{29,99,93}
\definecolor{rust}{RGB}{145,61,38}
\definecolor{mist}{RGB}{225,240,240}
\newcommand{\dd}{\,d}
\newcommand{\RR}{\mathbb R}
\newcommand{\pf}[1]{\hyperref[I:proof:#1]{p.\,\pageref*{I:proof:#1}}}
\newcommand{\markpf}[1]{\phantomsection\label{I:proof:#1}}
\tikzset{>=Latex,every node/.style={font=\small},ax/.style={->,ink!85,semithick},
  coord/.style={thin,ink!55},arcplot/.style={line width=1.25pt,line cap=round,line join=round,ink}}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Ima}{\operatorname{Im}}
\newcommand{\pv}{\operatorname{pv}}

\newcommand{\av}[1]{\left\langle #1\right\rangle}
\newcommand{\imc}{\operatorname{Im}_{*}}

\newcommand{\CC}{\mathbb C}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\LL}{\mathcal L}
\hypersetup{pdftitle={The Varga--Carpenter conjecture and 370 decimal places of Bernstein's constant},pdfauthor={Eren Ercan}}

\section{The Varga--Carpenter conjecture}\label{I:p1:sec1}
By symmetry the best polynomial approximation to $|x|$ of degree at most $2n+1$ is even and has degree at most $2n$. Write
\[
 E_m=\min_{\deg p\le m}\max_{-1\le x\le1}\big||x|-p(x)\big|,
 \qquad B_n=2nE_{2n},\qquad \beta=\lim_{n\to\infty}B_n.
\]
Varga and Carpenter \cite[(1.19)]{vc} used Richardson extrapolation to estimate Bernstein's constant $\beta$. They conjectured that $B_n$ has an expansion in even powers of $1/n$ with strictly alternating signs. Already $B_2+(B_2-B_1)/3$ lies strictly between $B_2$ and $\beta$. This improvement persists at every step of extrapolation on arbitrary nested sets of degrees.

Put $x_n=-1/n^2$ for $n\ge1$ and $x_\infty=0$. For a nonempty finite set $S$ of these nodes, $[S]$ denotes the divided difference of order $|S|-1$, with a singleton giving evaluation.

\begin{maintheorem}\label{I:p1:main}
There are strictly positive $K_j$, with $K_0=\beta$, such that
\begin{equation}\label{I:p1:bound}
 0<(-1)^N\left(B_n-\sum_{j<N}(-1)^jK_j n^{-2j}\right)<K_N n^{-2N}
 \qquad(n,N\ge1).
\end{equation}
Define $U_0(x_n)=B_n$, $U_j(0)=K_j$ and $U_{j+1}(x_n)=(U_j(x_n)-K_j)/x_n$ for finite $n$. For every $S$ and $j\ge0$, $[S]U_j>0$. Every minor of order at most $24$ of
\[
                 \big([S]U_{i+j}\big)_{i,j\ge0}
\]
is strictly positive.
\end{maintheorem}

For $S=\{0\}$ the two-row minors show that $K_{j+1}/K_j$ increases strictly. Two finite nodes show that each normalised remainder increases with the degree. Larger sets control every coefficient obtained by extrapolation.

In Theorem~\ref{I:p1:mixed}, for example, $23$ samples and $25$ initial coefficients of a remainder determine a unique positive formula with $24$ atoms. For the first $252$ degrees we obtain $126$ atoms by a separate finite calculation. The same extremal polynomials and the continuation of the error give $370$ decimal places of $\beta$ (Theorems~\ref{I:p2:positive} and~\ref{I:p2:number}).
\Needspace{13\baselineskip}
\begin{maintheorem}\label{I:p1:rich}
For a nonempty finite set $I$ of positive integers, interpolate $B_i$ at $x_i$, $i\in I$, by $p_I$ of degree below $m=|I|$. For $0\le j<m$ we have $0<[x^j]p_I<K_j$. Adding a degree or increasing one strictly increases every existing coefficient, provided the degrees remain distinct. For fixed $j$ it tends to $K_j$ uniformly in $I$ as $m\to\infty$.

The unique largest error at zero occurs for $I=\{1,\ldots,m\}$. In that case
\begin{equation}\label{I:p1:rate}
 \beta-\underbrace{2\sum_{i=1}^m\frac{(-1)^{m-i}i^{2m}B_i}{(m-i)!(m+i)!}}_{\displaystyle p_I(0)}
 \ \sim\ \frac{32}{\sqrt\pi\,\beta w_0^2}\frac{\sqrt m}{(1+w_0^2)^m},
 \qquad \tan w_0=w_0,\quad \pi<w_0<3\pi/2 .
\end{equation}
\end{maintheorem}

The transition in the recovered coefficients occurs at a fixed fraction of the interpolation degree. Put $p_m=p_{\{1,\ldots,m\}}$ and let $\Phi$ be the standard normal distribution function.

\begin{maintheorem}\label{I:p1:transition}
Put $\gamma=\pi/w_0=0.69915\ldots$ and $\sigma^2=\frac{\gamma}{2}(1-\gamma(1+w_0^{-2}))$. Uniformly for $0\le j<m$,
\[
 \frac{[x^j]p_m}{K_j}
   =\Phi\left(\frac{\gamma m-j}{\sigma\sqrt m}\right)+o(1)
                   \qquad(m\to\infty).
\]
\end{maintheorem}

A random finite set $\mathcal S$ of positive integers gives the identities
\begin{equation}\label{I:p1:prob}
 \frac{B_n}{\beta}=\Pr(n\notin\mathcal S),\qquad
 \frac{\beta-p_I(0)}{\beta}=\Pr(I\subseteq\mathcal S).
\end{equation}
Given its size, $\mathcal S$ has weights proportional to $\prod_{i\in\mathcal S}i^{-2}$.
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\begin{scope}[x=10.25cm,y=2.32cm,shift={(-.357,.09)}]
 \draw[ax] (.40,0)--(1.044,0) node[above left] {$j/m$};
 \draw[ax] (.40,0)--(.40,1.26);
 \draw[coord,dashed] (.40,.5)--(.69916,.5) (.69916,0)--(.69916,1.091);
 \node[left] at (.4,1) {$1$};
 \node[left] at (.4,.5) {$\tfrac12$};
 \node[below] at (.4,0) {$0.4$};
 \node[below] at (.69916,0) {$\pi/w_0$};
 \node[below] at (1,0) {$1$};
 \draw[rust,thick] plot[mark=o,mark size=1.45pt,mark options={fill=white,thin}] coordinates {(0.416667,0.999992) (0.458333,0.999884) (0.500000,0.998842) (0.541667,0.992037) (0.583333,0.961772) (0.625000,0.870121) (0.666667,0.682182) (0.708333,0.424199) (0.750000,0.191556) (0.791667,0.057642) (0.833333,0.010516) (0.875000,0.001026) (0.916667,0.000043) (0.958333,0.000001) };
 \draw[sea,line width=1.15pt] plot[mark=*,mark size=.9pt] coordinates {(0.406250,1.000000) (0.416667,1.000000) (0.427083,1.000000) (0.437500,1.000000) (0.447917,1.000000) (0.458333,1.000000) (0.468750,1.000000) (0.479167,1.000000) (0.489583,1.000000) (0.500000,1.000000) (0.510417,1.000000) (0.520833,1.000000) (0.531250,1.000000) (0.541667,1.000000) (0.552083,0.999998) (0.562500,0.999990) (0.572917,0.999959) (0.583333,0.999851) (0.593750,0.999508) (0.604167,0.998523) (0.614583,0.995960) (0.625000,0.989943) (0.635417,0.977178) (0.645833,0.952746) (0.656250,0.910577) (0.666667,0.845016) (0.677083,0.753290) (0.687500,0.637947) (0.697917,0.507761) (0.708333,0.376074) (0.718750,0.256893) (0.729167,0.160567) (0.739583,0.091184) (0.750000,0.046750) (0.760417,0.021511) (0.770833,0.008834) (0.781250,0.003220) (0.791667,0.001036) (0.802083,0.000293) (0.812500,0.000072) (0.822917,0.000015) (0.833333,0.000003) (0.843750,0.000000) (0.854167,0.000000) (0.864583,0.000000) (0.875000,0.000000) (0.885417,0.000000) (0.895833,0.000000) (0.906250,0.000000) (0.916667,0.000000) (0.927083,0.000000) (0.937500,0.000000) (0.947917,0.000000) (0.958333,0.000000) (0.968750,0.000000) (0.979167,0.000000) (0.989583,0.000000) };
 \draw[sea,thin] (.59,.317)--(.67,.317)--(.72,.25);
 \node[sea,left] at (.59,.317) {$m=96$};
 \draw[rust,thin] (.833,.63)--(.785,.63)--(.72,.353);
 \node[rust,right] at (.833,.63) {$m=24$};
 \node[anchor=west] at (.422,1.23) {$[x^j]p_m\,/\,[x^j]p_{2m}$};
\end{scope}
\begin{scope}[shift={(7.95,1.26)},x=1.02cm,y=1.06cm]
 \draw[ax] (-.12,0)--(6.53,0) node[right] {$v$};
 \draw[ax] (0,-1.41)--(0,1.32);
 \draw[arcplot] plot[domain=0:6.25,samples=94] (\x,{sin(deg(\x))});
 \draw[rust,very thick] (0,0)--(6.14,-1.3338);
 \draw[coord,densely dashed] (4.49341,0)--(4.49341,-.97612);
 \fill[sea] (4.49341,-.97612) circle(2.05pt);
 \node[above] at (4.49341,0) {$w_0$};
 \node[ink,right] at (2.36,.9) {$\sin v$};
 \node[rust] at (1.54,-.87) {$v\cos w_0$};
\end{scope}
\end{tikzpicture}
\caption{The transition at $\pi/w_0$ for $m=24,96$. The tangent at $w_0$ passes through the origin. Its squared slope gives the error ratio in the limit \eqref{I:p1:rate}.}\label{I:p1:fig:saddle}
\end{figure}

\clearpage

\begin{center}\small
\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.31\linewidth} >{\raggedright\arraybackslash}X r@{}}
\toprule
\textbf{Subject}&\textbf{Result}&\textbf{Proof}\\
\midrule
Theorem~\ref{I:p1:main}&Signs and divided differences at all orders&\pf{p1:main}\\
Theorem~\ref{I:p1:rich}&Largest extrapolation error and its asymptotic&\pf{p1:rich}\\
Theorems~\ref{I:p1:transition}, \ref{I:p1:arbitrary}&The fraction of coefficients recovered&\pf{p1:arbitrary}, \pf{p1:transition}\\
Corollary~\ref{I:p1:sharp}&Relative asymptotics outside the transition&\pf{p1:sharp}\\
Theorem~\ref{I:p1:phase}&Conformal map for the Bernstein problem&\pf{p1:phase}\\
Theorem~\ref{I:p1:fourier}&Fourier series for coefficients and remainders&\pf{p1:fourier}\\
Theorem~\ref{I:p1:asym}&Factorial growth and optimal truncation&\pf{p1:asym}\\
Corollary~\ref{I:p1:pade}&Pad\'e bounds and strict concavity&\pf{p1:pade}\\
Theorem~\ref{I:p1:disc}&Analytic continuation and sign of the jump&\pf{p1:disc}, \pf{p1:cont}\\
Theorem~\ref{I:p1:mixed}&Samples and coefficients on a common support&\pf{p1:mixed}\\
Theorem~\ref{I:p1:grow}&Growing orders and repeated real nodes&\pf{p1:grow}\\
Theorems~\ref{I:p2:positive}, \ref{I:p2:number}&The first $252$ degrees and $370$ decimal places&\pf{p2:positive}, \pf{p2:number}\\
Theorem~\ref{I:p2:noisy}&Exponential accuracy through $j/m<\pi/\sqrt8$&\pf{p2:noisy}\\
\bottomrule
\end{tabularx}
\end{center}

One sequence controls all choices of degrees. A density on a half-line controls its high moments, leaving $105$ matrices to check. The sign of the density comes from the interaction of two neighbouring translates in a periodic Hilbert transform. Sections~\ref{I:p1:sec:period} and \ref{I:p1:sec:jump} prove the sign before Sections~\ref{I:p1:sec:inverse}--\ref{I:p1:sec:end} establish the continuation estimates.
\section{One sequence for all degrees}\label{I:p1:sec2}\label{I:p1:sec:sequence}
The change of variable $w=i/(2\pi n)$ brings the limiting degree to zero. The values on the real radius will determine the large coefficients.
\begin{theorem}\label{I:p1:disc}
There is a holomorphic function $b$ on the upper half-disc $|w|<1/42$, continuous on its closure, satisfying
\[
 b(-\bar w)=\overline{b(w)},\qquad b(i/(2\pi n))=B_n\quad(n\ge7).
\]
With $.0439674<K_1<.0439677$ and $c_1=(2\pi)^2K_1$,
\begin{equation}\label{I:p1:small}
 |b(w)-\beta-c_1w^2|<.0002,\qquad
 b(w)=\beta+c_1 w^2+o(w^2)\quad(w\to0,\ w\in\RR_+\cup i\RR_+).
\end{equation}
For $L\ge42$ we have $\Ima b(1/L)>0$. As $L\to\infty$,
\begin{equation}\label{I:p1:jump}
 \Ima b(1/L)=\frac{8e^{-L}}{\pi\beta}\{L-d+O(L^{-1})\},
 \qquad .00274<d<.00291 .
\end{equation}
\end{theorem}

\subsection{Cauchy's formula}
Put $z=45(2\pi w)^2$, $f(z)=b(w)$ and $R=42^2/(45(2\pi)^2)\in(.99,1)$. The $z$-disc of radius $1/R$ has a slit on the positive radius. Write $\nu$ for the image of $2\Ima b(1/L)\dd L/(\pi L)$ under $t=L^2/(45(2\pi)^2)$. Its density in $L$ is
\begin{equation}\label{I:p1:density}
 C_* e^{-L}(1-d/L+O(L^{-2})),\qquad C_*=\frac{16}{\pi^2\beta}.
\end{equation}
Cauchy's formula on the slit disc gives $f(z)=\Lambda((1-zt)^{-1})$, where
\begin{align}
 \Lambda(g)&=\beta g(0)+(K_1/45) g'(0)+\int_R^\infty g\dd\nu+\tau(g),\notag\\
 \tau(g)&=\frac1{2\pi i}\int_{|\zeta|=1/R}
 (f(\zeta)-\beta-K_1\zeta/45)g(1/\zeta)\frac{\dd\zeta}{\zeta}.
 \label{I:p1:measure}
\end{align}
Boundedness removes the small circle at zero. Expand the kernel by finite geometric division along the negative radius. All moments exist by \eqref{I:p1:density}, and \eqref{I:p1:small} gives $\Lambda(1)=\beta$, $\Lambda(t)=K_1/45$. In particular $\int\dd\nu,\int t\dd\nu\le.0002$. Put $K_j=45^j\Lambda(t^j)$ for $j\ge2$.

\subsection{Absorbing the small degrees}
Write $a_i=45/i^2$, $t_i=-1/a_i$ and
\[
 \Pi(t)=\prod_{i\ge1}(1+a_i t)
 =\frac{\sinh(\pi\sqrt{45t})}{\pi\sqrt{45t}}
 =\sum_{h\ge0}e_ht^h,\qquad e_h=\frac{(45\pi^2)^h}{(2h+1)!}.
\]
Exactly six zeros are inside the circle $|t|=R$. For $1\le i\le6$ let
$\eta_i=B_i-\Lambda((1+a_i t)^{-1})$. Then $|\eta_i|<20$ by $B_i\le2i$, $a_iR-1>.23$ and \eqref{I:p1:measure}. Define
\begin{equation}\label{I:p1:functional}
 \Gamma(g)=\Lambda(g/\Pi)+2\sum_{i=1}^6(-1)^{i-1}\eta_i g(t_i),
 \qquad h_j=\Gamma(t^j).
\end{equation}
The quotient in $\Lambda$ is evaluated only at zero, on the circle and on the ray. Omitting factor $i$ from $\Pi$ gives the value $(-1)^{i-1}/2$ at $t_i$. Consequently
\[
 \Gamma(\Pi)=\beta,\qquad
 \Gamma\big(\Pi/(1+a_i t)\big)=B_i\quad(i\ge1).
\]
Deleting one factor gives the extremal error at the corresponding degree.

For $S$ as in Theorem~\ref{I:p1:main} put $\Pi_{S^c}=\prod_{x_i\notin S,\,i<\infty}(1+a_i t)$. Apply the recursion for $U_j$ and then the divided difference formula for $(1-45xt)^{-1}$, clearing the factors before evaluation at the $t_i$. For $r=|S|-1$ this gives
\begin{equation}\label{I:p1:one}
 [S]U_j=45^{j+r}\Gamma(t^{j+r}\Pi_{S^c}).
\end{equation}
Every coefficient of $\Pi_{S^c}$ is nonnegative. Termwise application of $\Gamma$ is justified by domination by $\Pi$ on the ray and normal convergence on compact sets.

\begin{lemma}\label{I:p1:pos}
For any real polynomial $p$ of degree at most $23$ with coefficient vector of Euclidean norm one,
\[
 \Gamma(t^j p^2)>10^{-56}\quad(0\le j<104),\qquad
 \Gamma(t^j p^2)>.9 R^{j-104}\quad(j\ge104).
\]
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{I:p1:main} from Lemma~\ref{I:p1:pos}]\markpf{p1:main}
Equation \eqref{I:p1:one} and diagonal rescaling give strictly positive definite matrices for consecutive rows and columns through order $24$, allowing any initial shift. Thus all contiguous minors of these orders are positive.

To pass to gaps, fix consecutive rows and normalise the columns by their first entries. Subtract successive columns and delete the row of ones. Minors of initial rows on consecutive columns of the difference matrix are positive by adjoining that first row. Induction gives positivity on arbitrary columns of the initial rows. A difference across a gap is a sum of successive differences, with disjoint ordered ranges for successive gaps. Multilinearity now gives positivity for the selected columns. Apply the same argument to the transpose with these columns fixed. Finally $U_N(x_n)>0$ and $K_N=U_N(x_n)+U_{N+1}(x_n)/n^2$ give \eqref{I:p1:bound}.
\end{proof}

\subsection{Proof of the quadratic form bound}
For $N=195$ let $\Pi_N$ contain the first $N$ factors of $\Pi$. Put $\Gamma_N(g)=\Gamma(g\Pi/\Pi_N)$. For $0\le j<N$, partial fractions give
\begin{equation}\label{I:p1:momfinite}
 v_j=\Gamma_N(t^j)=2\sum_{i=1}^N(-1)^{i-1}
 \frac{\binom{2N}{N-i}}{\binom{2N}N} B_i t_i^j .
\end{equation}
Indeed multiply the partial fractions of $t^j/\Pi_N$ by $\Pi$ and use \eqref{I:p1:functional}. We can therefore test $\Gamma_N$ directly from finite degrees.

The delicate point in passing to $\Gamma$ is that the ray is unbounded. Let $Q$ be the Taylor polynomial of degree $43$ of $D=\Pi_N/\Pi$ at zero. Then
\begin{equation}\label{I:p1:onesided}
 D(t)\ge Q(t)\quad(t\ge0),\qquad
 \max_{|t|\le1}|D(t)-Q(t)|\le 3^{33}/120^{44}.
\end{equation}
For the first assertion the derivatives of each reciprocal factor alternate in sign, so Taylor's integral remainder is nonnegative for finite products. Take the limit. For the second, the sum of the absolute Taylor terms at radius $120$ is
\[
 D(-120)\le\exp\left(\frac{120\cdot45/N}{1-120a_{N+1}}\right)<e^{33}.
\]
Thus we need an upper bound for the error only on a compact set.

\begin{proof}[Proof of Lemma~\ref{I:p1:pos}]
On $|t|=R$, $1/|\Pi_N|$ and $1/|\Pi|$ are below $40$. For $\Pi_N$ use the product of $.99a_i-1$ through $6$ and $1-a_i$ thereafter, and for $\Pi$ use $|\sin 21|/21$. On $|t|\le1$ we have $|p|^2\le24$ and at $t_i$, $i\le6$, the factor $\Pi/\Pi_N$ lies in $[0,1]$. Hence \eqref{I:p1:onesided} gives
\begin{equation}\label{I:p1:transfer}
 \Gamma(t^jp^2)\ \ge\ \Gamma_N(Qt^jp^2)-6000\cdot 3^{33}/120^{44}.
\end{equation}
The subtracted term is below $10^{-60}$. The terms at zero cancel exactly.

Write $u_j=\sum_{\ell=0}^{43} [t^\ell]Q\,v_{j+\ell}$. The finite comparisons, in the sense of positive definiteness, are
\begin{equation}\label{I:p1:tests}
 (u_{j+s+t})_{s,t=0}^{23}>
 \begin{cases}10^{-55}\,\mathrm{Id},&0\le j\le103,\\
 \mathrm{Id},& j=104 .
 \end{cases}
\end{equation}
The last index used in \eqref{I:p1:momfinite} is $193$. At shift $104$, the circle in \eqref{I:p1:functional} costs at most $.008$ by the circular mean of $|p|^2$, and the six evaluations cost at most $5760(.8)^{104}$. Thus
\[
                   \int_R^\infty t^{104}p^2\,\dd\nu/\Pi>.99 .
\]
For $j\ge104$ divide by $R^{j-104}$. The ray contribution can only increase, and the same two error bounds still apply. This proves the lemma.
\end{proof}

\subsection{Verification of \eqref{I:p1:tests}}\label{I:p1:sec:verify}
This calculation uses only integers.

For $i\le195$ the integer test of Section~\ref{I:p2:sec2} encloses $B_i$ to within $2^{-1600}$. The computation in \texttt{positive.py} uses the resulting dyadic heights.

In \eqref{I:p1:momfinite} the input error is bounded by $2^{-1600}$ times the absolute weight sum. Formal division by $\Pi$ gives $Q$. The program uses intervals with $245$ decimal places, enclosing $\pi$ by $190$ terms of each arctangent in Machin's formula and the next term. It rounds $u_j$ out to $75$ places. From the lower endpoint matrix it subtracts on the diagonal $24$ times the largest entry width and the bound in \eqref{I:p1:tests}. Fraction-free elimination gives $2520$ positive leading pivots. The same test on the leading block of size $12$ at shift $104$ gives the stronger bound $10^9\,\mathrm{Id}$ used in Section~\ref{I:p1:sec:conseq}.

\section{Extrapolation and the divergent expansion}\label{I:p1:sec3}\label{I:p1:sec:conseq}
\begin{proof}[Proof of Theorem~\ref{I:p1:rich}]\markpf{p1:rich}
Now $\Pi_{I^c}=\prod_{i\notin I}(1+a_it)$. Interpolate the geometric kernel, multiply by $\Pi$ and apply $\Gamma$ coefficient by coefficient. The formal identity is
\begin{equation}\label{I:p1:inter}
 \sum_{j\ge0}K_j x^j-p_I(x)=
 \prod_{i\in I}(x-x_i)\,
 \Gamma\left(\frac{(45t)^m\Pi_{I^c}(t)}{1-45xt}\right).
\end{equation}
Every coefficient on the right is positive. On adjoining a node Newton's formula adds a positive divided difference times $\prod_{i\in I}(x-x_i)$, so each coefficient through degree $m$ increases. Replacing $i$ by $k>i$ adds $(x_k-x_i)[S]U_0\prod_{\ell\in I\setminus\{i\}}(x-x_\ell)$, with $S$ the nodes of $I\cup\{k\}$, by Newton's formula in the two orders. For convergence of coefficient $j$, use just the largest $j+1$ indices in $I$. By \eqref{I:p1:one} the leading coefficient on this subset tends uniformly to $K_j$, by dominated convergence since its least index is at least $m-j$.

For a finite set $J$ put
\[
 \Pr(\mathcal S=J)=\frac{h_{|J|}}{\beta}\prod_{i\in J}a_i .
\]
These numbers sum to $\Gamma(\Pi)/\beta=1$. Equation \eqref{I:p1:inter} at zero gives \eqref{I:p1:prob}. For $i<j$ outside $I$, pair sets containing $I$ and exactly one of $i,j$ by exchanging these indices. The ratio of their probabilities is $j^2/i^2>1$. This proves strict extremality.

For $I=\{1,\ldots,m\}$ the Lagrange weights at zero give the sum in \eqref{I:p1:rate}. In \eqref{I:p1:inter} the circle and the six evaluations contribute $O(45^m/(m!)^2)$, since $\Pi_{I^c}$ is uniformly bounded there. For $m\ge2$ the terms at zero vanish. The ray contributes
\[
 \int_R^\infty\prod_{i=1}^m\frac{L^2}{L^2+(2\pi i)^2}\,\dd\nu(t).
\]
Set $L=2\pi m y$. By the trapezoidal rule, locally uniformly for $y>0$,
\begin{align}
 e^{-L}\prod_{i=1}^m\frac{1}{1+(i/my)^2}
 &=\frac{e^{-m\phi(y)}}{\sqrt{1+y^{-2}}}(1+O(m^{-1})),\label{I:p1:saddle}\\
 \phi(y)&=2\pi y+\int_0^1\log(1+v^2/y^2)\dd v\notag\\
 &=2\pi y+\log(1+y^{-2})-2+2y\arctan(1/y).\notag
\end{align}
The left side is bounded globally by $e^{-m\phi(y)}$ by the right endpoint rule. Since $\phi''=2/(y^2(1+y^2))$, the unique minimum is at $y=1/w_0$ where $w_0=\pi+\arctan w_0$. There $\phi=\log(1+w_0^2)$. The density in \eqref{I:p1:density} divided by $e^{-L}$ is bounded. The global bound and linear growth at infinity therefore justify Laplace's method. The prefactor is
\[
 \frac{2\pi m C_*}{\sqrt{1+w_0^2}}\sqrt{\frac{2\pi}{m\phi''(1/w_0)}}
 =\frac{32\sqrt m}{\sqrt\pi\,\beta w_0^2}.\qedhere
\]
\end{proof}

\subsection{A Fourier series for the errors}
The weights have a direct description in terms of the data. The cancellation of $\Pi$ in the following proof is also a way to recover the expansion without fitting any of its coefficients.

\begin{theorem}\label{I:p1:fourier}
The function on $[-\pi,\pi]$ given by
\begin{equation}\label{I:p1:fs}
 \Psi(s)=\beta+2\sum_{n\ge1}(-1)^n(\beta-B_n)\cos(ns)
\end{equation}
extends analytically to $|\Rea s|<3\pi$. Its even Taylor derivatives at zero are $45^jh_j$. Every derivative is positive for $0<s<3\pi$, and
\[
 K_j=\frac{\Psi^{(2j-1)}(\pi)}{\pi}\quad(j\ge1),\qquad
 U_j(x_n)=\frac1\pi\int_0^\pi(1-(-1)^n\cos(ns))\Psi^{(2j)}(s)\dd s.
\]
As $s\uparrow3\pi$, $\Psi(s)\sim 32/(\beta(3\pi-s)^2)$. Moreover
\[
 \Pr(|\mathcal S|=j)\sim \frac{64}{9\pi^2\beta^2}\,9^{-j}.
\]
\end{theorem}
\begin{proof}\markpf{p1:fourier}
Consider $\Gamma(\cosh(s\sqrt{45t}))$. On the ray $\sqrt{45t}=L/(2\pi)$ and $\Pi(t)=2\sinh(L/2)/L$. This gives the strip and the stated singularity by \eqref{I:p1:density}. Its Taylor coefficients are positive in even degrees by Lemma~\ref{I:p1:pos}. The mean of the kernel on $[0,\pi]$ is $\Pi$ and its $n$th cosine integral divided by $\pi$ is
$(-1)^n(\Pi-\Pi/(1+a_nt))$, with removable values at the zeros. This proves \eqref{I:p1:fs} by absolute convergence and gives both identities by differentiation of the kernel. Finally
\[
 \Pr(|\mathcal S|=j)=e_j h_j/\beta
 \sim \frac{C_*}{\beta\,4^j(2j+1)!}
             \int_0^\infty L^{2j+1}e^{-3L/2}\dd L .
\]
Indeed the bounded part of the functional grows at most geometrically before multiplication by $e_j$, and the relative error on the ray tends to zero by splitting at any fixed large $L$. Evaluation gives the formula.
\end{proof}

\begin{theorem}\label{I:p1:asym}
With $d$ as in \eqref{I:p1:jump},
\[
 K_j=C_*\frac{(2j)!}{(2\pi)^{2j}}\left(1-\frac{d}{2j}+O(j^{-2})\right),\qquad
 \frac{U_j(x_n)}{K_j}=\frac{1+O(j^{-1})}{1+(j/(\pi n))^2}
\]
uniformly in $n\ge1$. For $N=\pi n+O(1)$,
\[
 B_n-\sum_{j<N}K_jx_n^j\sim(-1)^N\frac{16\sqrt n}{\pi\beta}e^{-2\pi n}.
\]
\end{theorem}
\begin{proof}\markpf{p1:asym}
Integrate \eqref{I:p1:density} against $(L/(2\pi))^{2j}$. The two main integrals are factorials, and an extra $L^{-2}$ costs $O(j^{-2})$ relatively. For $U_j$ the ray has the additional factor $v(L)=(1+(L/(2\pi n))^2)^{-1}$. The circle and evaluations are $O(45^j)$ uniformly, since $\inf_n|1-a_n R|>0$.

Under the gamma density $L^{2j}e^{-L}/(2j)!$, $L-2j$ has mean $1$ and second moment $2j+2$. On $L\ge j$ the first two derivatives of $v(L)/v(2j)$ are $O(1/j)$ and $O(1/j^2)$ uniformly. The lower tail has exponentially small mass by integration against $e^{j-L}$ and the ratio there is $O(j^2)$. Taylor's formula proves the second assertion. At the least terms the ratio tends to $1/2$, and Stirling's formula gives the last assertion.
\end{proof}

\subsection{How many coefficients does extrapolation recover?}\label{I:p1:sec:transition}
For any $I$ put $c_j(I)=[x^j]p_I$ and $D_j(I)=1-c_j(I)/K_j$. To see what controls this relative error, set
\[
 q_i(t)=\frac{1}{1+(t/(\pi i))^2},\qquad
 M_I(t)=\sum_{i\in I}q_i(t),\qquad V_I(t)=\sum_{i\in I}q_i(t)(1-q_i(t)).
\]
Let $N_I(t)$ be a sum of independent Bernoulli variables with probabilities $q_i(t)$. 

\begin{theorem}\label{I:p1:arbitrary}
As $j\to\infty$, uniformly over finite $I$, with $T_j$ of gamma law of shape $2j+1$ and rate $2$,
\begin{equation}\label{I:p1:mixture}
 D_j(I)=\Pr(N_I(T_j)\le j)+O(j^{-3/2}),
\end{equation}
where the Bernoulli trials are taken conditionally on $T_j$. Put $V=V_I(j)$. If $V\to\infty$, then
\begin{equation}\label{I:p1:normal}
 D_j(I)=\Phi\left(\frac{j-M_I(j)}{\sqrt{V(1+2V/j)}}\right)+o(1).
\end{equation}
For $V=o(j)$ one can also replace $T_j$ by $j$ in \eqref{I:p1:mixture} with total error $O(\sqrt{V/j}+j^{-3/2})$.
\end{theorem}

\begin{proof}\markpf{p1:arbitrary}
For a finite set $J$ put $\Pr(\mathcal S_j=J)=45^j h_{j+|J|}\prod_{i\in J} a_i/K_j$. These weights sum to one. In \eqref{I:p1:inter} select the factors from which the term $x$ is taken. The result is
\[
                   D_j(I)=\Pr(|I\setminus\mathcal S_j|\le j).
\]
In the sum over $J$ the total absolute contribution of the circle and the six evaluations to the law of $\mathcal S_j$ is $O(45^j\Pi(1)/K_j)$ for $j\ge2$ by \eqref{I:p1:functional}. On the ray the product law has exclusion probabilities $1/(1+a_it)=q_i(L/2)$. Its mixing measure is $(L/(2\pi))^{2j}\dd\nu/K_j$. Up to normalisation this is the law of $L=2T_j$ multiplied by $1-d/L+O(L^{-2})$ above $42$, by \eqref{I:p1:density}. The missing lower tail is exponentially small. Under this gamma law $1/L$ has mean $1/(2j)$ and variance $1/((2j)^2(2j-1))$. Subtracting the mean of the multiplier proves \eqref{I:p1:mixture} in total variation, even for the whole random set.

Write $M=M_I$ and $v=V_I$. Then
\[
 tM'(t)=-2v(t),\qquad |tv'(t)|\le2v(t),\qquad
 v(t)\le\sum_{i\ge1}(1-q_i(t))\le t/2 ,
\]
the last by integral comparison. On $j/2\le t\le2j$ the total variation distance per unit change in $t$ of the joint Bernoulli law is at most $\sqrt{v(t)}/t$ by Cauchy--Schwarz, since the logarithmic derivative is $-2(N_I(t)-M(t))/t$. Integration and $\mathbb E|T_j-j|=O(\sqrt j)$ prove the replacement estimate.

If $V\to\infty$, the centred conditional sum divided by $\sqrt{v(T_j)}$ tends to a standard normal independently of $(T_j-j)/\sqrt{j/2}$. Indeed the conditional characteristic function tends to $e^{-u^2/2}$ uniformly on $j/2\le T_j\le2j$ by Taylor expansion, since the sum of third absolute central moments is at most $v(T_j)$ and $v(T_j)\ge V/4$ there. The gamma central limit theorem applies to the second variable. Now $v(T_j)/V\to1$ in probability, and
\[
           M(T_j)=M(j)-2V\,(T_j-j)/j+O_{\Pr}(V/j),
\]
where $V=v(j)$. After division by $\sqrt V$ the linear term adds variance $2V/j$ and the remainder vanishes. Taking subsequences along which $V/j$ converges proves \eqref{I:p1:normal}, including moving thresholds by continuity of the normal distribution.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{I:p1:transition}]\markpf{p1:transition}
Take $I=\{1,\ldots,m\}$ and $r=j/m$. For $r$ in compact subintervals of $(0,1]$, the Riemann sums give
\[
 M_I(j)=m\,\ell(r)+O(1),\qquad V_I(j)=-mr \ell'(r)/2+O(1),\qquad
 \ell(r)=1-\frac r\pi\arctan\frac\pi r .
\]
The fixed point $r=\ell(r)$ is $\gamma=\pi/w_0$. Thus \eqref{I:p1:normal} gives the asserted limit on both sides and, for $j=\gamma m+O(\sqrt m)$, the scale
$\sigma^2=-\gamma \ell'(\gamma)/(2(1-\ell'(\gamma)))$. When $j=o(m)$ and $j\to\infty$, the expected number of inclusions in the mixture is at most $\mathbb E T_j/2$. Markov's inequality gives $D_j(I)\to0$. Fixed $j$ follows from Theorem~\ref{I:p1:rich}. This proves uniformity by subsequences. In particular the denominator $[x^j]p_{2m}$ used in Figure~\ref{I:p1:fig:saddle} is asymptotic to $K_j$ uniformly for $j<m$, since $\gamma>1/2$.
\end{proof}

Outside the transition interval, the smaller of the recovered and missing fractions tends to zero. The integral for the error at zero gives a relative estimate for this fraction.

\begin{corollary}\label{I:p1:sharp}
Let $\delta_m=\beta-p_m(0)$ and $e_{m,j}=[x^j]\prod_{i=1}^m(1+i^2 x)$. For fixed $j$ we have $K_j-[x^j]p_m\sim e_{m,j}\delta_m\sim (m^3/3)^j\delta_m/j!$. Suppose instead that $r=j/m$ stays in a compact subinterval of $(0,1)$ and $\sqrt m\,|r-\gamma|\to\infty$. Define $y>0$ by $1-y\arctan(1/y)=r$. Then
\begin{equation}\label{I:p1:smalltail}
 \min\{[x^j]p_m,K_j-[x^j]p_m\}
       \sim\frac{e_{m,j}\delta_m}{|1-(w_0y)^{-2}|}.
\end{equation}
\end{corollary}
\begin{proof}\markpf{p1:sharp}
Write $t=L/(2\pi m)$, $t_*=1/w_0$ and $P(t)=\prod_{i\le m}(1+(i/mt)^2)$. On the ray the integrand for $\delta_m$ is $1/P(t)$. For $K_j-[x^j]p_m$ it is
\[
             \frac1{P(t)}\sum_{k\le j} e_{m,k}(mt)^{2(j-k)} ,
\]
and for $[x^j]p_m$ sum over $k>j$. For fixed $j$ the circle and evaluations in the error are $O_j(m^{2j}45^m/(m!)^2)$ by \eqref{I:p1:inter}. The ray localises at $t_*$ even with any fixed power of $t$ inserted, by \eqref{I:p1:saddle}. Since $e_{m,k}\sim(m^3/3)^k/k!$ for fixed $k$ by summing over distinct indices, only $k=j$ contributes to leading order.

Now let $r$ vary as stated. The compact contributions to either quantity are $O(45^j\Pi(1))$ by the absolute bound in the proof of Theorem~\ref{I:p1:arbitrary}, negligible beside $e_{m,j}\delta_m$ since $e_{m,j}\ge(m-j+1)^{2j}$. Divide the sum by $e_{m,j}$. Its $k$th term is
\[
 (t/y)^{2(j-k)}\,\frac{\Pr(N_I(\pi m y)=k)}{\Pr(N_I(\pi m y)=j)},
 \qquad I=\{1,\ldots,m\}.
\]
The mean is $j+O(1)$ and variance comparable to $m$. The probability ratio is bounded uniformly and tends to one for $|k-j|=o(\sqrt m)$. Indeed the modulus of the characteristic function on $[-\pi,\pi]$ is at most $\exp(-2V_I(\pi m y)\sin^2(u/2))$. Fourier inversion after scaling by the standard deviation and the Taylor expansion used above give these assertions and $\Pr(N_I(\pi m y)=j)\asymp m^{-1/2}$.

Put $b=|y-t_*|$, so $\sqrt m\,b\to\infty$. In $|t-t_*|\le b/2$ sum over $k\le j$ if $y>t_*$ and over $k>j$ otherwise. The geometric sum gives $1/|1-(t/y)^2|$ to relative error $o(1)$, since the contributing offsets are $O(1/b)$ up to an arbitrarily small relative tail. Integration replaces $t$ by $t_*$ by concentration on scale $m^{-1/2}$.

On the same side of $y$ as $t_*$ but outside this neighbourhood the sum is at most $O(\sqrt m)$ by the probability formula. The relative cost is $O(\sqrt m\,b e^{-c m b^2})$ for some $c>0$ by \eqref{I:p1:saddle}. Across $y$ use the full sum $(mt)^{2j}P(t)/e_{m,j}$. After division by $P(t)$ and multiplication by $e^{-2\pi mt}$, this is at most $O(\sqrt m)e^{-m\phi(y)}$ at $y$, and decays away from $y$ at logarithmic rate at least $2m|\pi-r/y|\gg mb$ by concavity of the logarithm. This costs $O(e^{-c m b^2})$ relatively. Theorem~\ref{I:p1:transition} identifies the smaller term on either side.
\end{proof}
\subsection{Rational bounds}
\begin{corollary}\label{I:p1:pade}
Let $[r/s]_j$ denote the Pad\'e approximant at zero of $\sum_{h\ge0}K_{j+h}(-x)^h$. For $n\ge1$, $j\ge0$, $1\le k\le23$ and $x=n^{-2}$,
\[
               [k-1/k]_j(x)<U_j(x_n)<[k/k]_j(x).
\]
The sequence $B_n$ is strictly increasing and strictly concave.
\end{corollary}

\begin{proof}[Proof of Corollary~\ref{I:p1:pade}]\markpf{p1:pade}
Let $L_j(t^h)=K_{j+h}$ and $L_{j,n}(t^h)=U_{j+h}(x_n)$. Then $L_{j,n}((1+xt)g)=L_j(g)$. Both forms are positive on $q^2$ for $0\ne q$ of degree at most $23$ by Theorem~\ref{I:p1:main}. Take the monic polynomial $p$ of degree $k$ orthogonal to lower degrees for $L_j$. It cannot vanish at $y=-1/x$, since $L_j((t-y)q^2)>0$ for every nonzero $q$ of degree below $k$. Then
\[
 U_j(x_n)-\frac1{p(y)}L_j\left(\frac{p(y)-p(t)}{1+xt}\right)
                 =\frac{L_{j,n}(p^2)}{p(y)^2}>0 .
\]
Indeed apply the functional identity twice and use orthogonality. The rational term has type $(k-1,k)$ and the same formal division gives error $O(x^{2k})$. The upper bound follows by applying the lower one at $j+1$ and using $[k/k]_j=K_j-x[k-1/k]_{j+1}$.

By \eqref{I:p1:measure}, $\int t\dd\nu=-\tau(t)\le.0002$. Put $B(s)=f(-45/s^2)$ for real $s\ge7$. Take $s\ge12$ and $y=45t/s^2$. Differentiate $(1+y)^{-1}$ twice to get $90t(y-3)/(s^4(1+y)^3)$. On the ray $|y-3|/(1+y)^3\le3$ and on the circle $|y|\le5/16$. Thus
\[
 |s^4 B''(s)+6K_1|\le90\cdot.0002\left(3+\frac{3+5/16}{(1-5/16)^3}\right)<6K_1.
\]
The enclosures in Section~\ref{I:p1:sec:verify} give $\Delta^2B_n<0$ for $1\le n\le11$. Convergence then gives strict increase.
\end{proof}

\subsection{Real degrees}
The continuation $B(s)=b(i/(2\pi s))$ also satisfies \eqref{I:p1:bound} and the single-node minor inequalities of Theorem~\ref{I:p1:main} for every real $s\ge50$. For $s\ge7$ the minor inequalities hold from shift $104$, or from shift $71$ through order $12$. At shift $j$ the entries are $U_{j+k+l}(-1/s^2)$, using $B(s)$ in the recursion.

Indeed the quadratic form after rescaling is $\Lambda(t^jp^2/(1+at))$, $a=45/s^2$. For $s\ge50$ write $b_{-1}=0$, $b_h=e_h-ab_{h-1}$. Then $0\le b_h\le e_h$ through $77$, since $e_h/e_{h-1}\ge45/50^2$ in this range. Put $Q_0=\sum_{h=0}^{76} b_ht^h$. The coefficients of $\Pi-(1+at)Q_0$ are nonnegative with sum at most $\sum_{h\ge77}e_h<2\cdot10^{-70}$. Hence replacing the form by $\Gamma(t^jp^2Q_0)$ lowers the ray term. The error on the circle is below $10^{-68}$, and at the six zeros $|Q_0(t_i)|<3\cdot10^{-70}$. Lemma~\ref{I:p1:pos} proves positivity for $j<104$.

For $s\ge7$ and $j\ge104$ the ray after division by $R^j$ gives at least $.99/(1+aR)$ since $t/(1+at)$ increases and $\Pi\ge1$. The circle costs at most $.0002/(1-aR)<.003$. In order $12$, \eqref{I:p1:transfer} and the additional block test give $\Lambda(t^{70}p^2)=\Gamma(t^{70}p^2\Pi)\ge e_{34}(10^9-10^{-60})>6$ by retaining a single term. Hence $\int t^{70}p^2\dd\nu>5$, which gives the same comparison from shift $71$.

\section{The phase of the extremal entire function}\label{I:p1:sec4}\label{I:p1:sec:phase}
The construction of $b$ starts with the extremal error at infinite degree. It oscillates between $-\beta$ and $\beta$ on the positive axis. Writing it as a cosine turns its contact points into equally spaced values of the phase. On the imaginary axis the same cosine gives a scalar equation for the boundary of a conformal map.

Write $H$ for the Hilbert transform with kernel $1/(\pi x)$. Let $G_*$ be the best entire approximation of exponential type one to $|x|$ on the line. We use Lubinsky's convergence theorem \cite[Theorem~1.1]{lub} for the scaled extremal polynomials and the coarse bounds $.278<\beta<.286$ from \cite[(1.11)]{vc}.

\begin{theorem}\label{I:p1:phase}
In the right half-plane $G_*(z)=z+\beta\cosh\phi(iz)$, where $\phi$ maps the upper half-plane conformally onto the region above the graph $\phi(\RR)$. It satisfies $\phi(0)=0$, $\phi(\zeta)=\zeta+i\pi+O(1/\zeta)$ at infinity. On $x>0$,
\begin{equation}\label{I:p1:initial}
 \phi(x)=u(x)+i(\pi-\rho(x)),\qquad
 u=x+H\rho,\qquad \beta\sinh u\sin\rho=x .
\end{equation}
Here $\rho$ is even, strictly decreasing from $\pi$ to $0$ on the positive axis, and $u$ is odd and strictly increasing. This proves the conformal representation of Nazarov, Peherstorfer, Volberg and Yuditskii \cite[Conjecture~7.1]{npvy} for $|x|$, with the rotation from their (7.1) to (7.6) explicit.
\end{theorem}

\begin{proof}\markpf{p1:phase}
Let $G_n$ be the even best polynomial of degree at most $2n$ on $[-2n,2n]$ and put $R_n(z)=G_n(z)-z$, $R_*(z)=G_*(z)-z$. We first locate the zeros of $R_*^2-\beta^2$.

\smallskip\noindent\emph{Separation of contacts.}
On $[0,2n]$ there are $n+2$ alternating contacts, including the endpoints since $R_n'$ has at most $n$ positive roots. In the variable $q=\cos s$, $z=2n\sin(s/2)$, the residual $g=R_n/B_n$ has positive divided differences of orders $N=n+1$ and $N+1$ by the derivatives of $-\sqrt{1-q}$. Thus in increasing order $q_i$ of contacts, $g(q_i)=(-1)^{N-i}$.
If $q_i<-\cos(i\pi/N)$, concatenate $q_0,\ldots,q_i$ with $-\cos(j\pi/N)$ for $i\le j\le N$. The weak signs of $g-T_N$ alternate and end nonpositive, contradicting positivity in order $N+1$. Here $T_k(\cos s)=\cos(ks)$. If $q_i>-\cos(i\pi/n)$ for $i\le n$, concatenate $-\cos(j\pi/n)$ for $0\le j\le i$ with $q_i,\ldots,q_n$ and use $g+T_n$ in order $N$.

Consequently the positive interior contacts $z_j=2n\sin(s_j/2)$ in increasing order satisfy $(j-1)\pi/n\le s_j\le j\pi/(n+1)$. Along a subsequence $z_j\to a_j\in[(j-1)\pi,j\pi]$, $j\ge1$. Compact convergence and alternating signs separate the limits from one another and from zero. From here on $a_j$ denotes a contact. Put
\[
 D_0(x)=\prod_{j\ge1}(1+x^2/a_j^2),\qquad
 F_0=cD_0,\qquad \dd\lambda(x)=\frac{2\dd x}{\pi\beta F_0(x)}\quad(x>0),
\]
choosing $c>0$ so that $\lambda$ is a probability. Indeed
$\sinh(x)/x\le D_0(x)\le(1+x^2/a_1^2)\sinh(x)/x$.

Interpolate $1/(2\sqrt t)$ at $z_1^2,\ldots,z_n^2$ by the derivative of $G_n(\sqrt t)$. The integral $\pi^{-1}\int_0^\infty(t+y^2)^{-1}\dd y$ and the interpolation error of a reciprocal give, in the limit,
\begin{equation}\label{I:p1:der}
 -zR_*'(z)=\beta F_0(iz)\int_0^\infty\frac{z^2}{z^2+y^2}\dd\lambda(y).
\end{equation}
The finite products converge locally by $z_j\ge2(j-1)$ and the first factors dominate the reciprocal integrals. In particular the $a_j$ are all the positive stationary points and are simple.

At either level $\pm B_n$, count an interior contact twice and an endpoint once. There are $n+1$ entries. The interpolation remainder of $\sqrt t$ at this list divided by the nodal polynomial is, up to sign,
\[
 \frac1\pi\int_0^\infty
 \frac{\sqrt v\dd v}{(v+t)\prod_{\rm list}(v+z_j^2)}.
\]
This follows by integrating $t/(v+t)$ against $\dd v/(\pi\sqrt v)$. Its imaginary part has strict sign off the real axis. Hurwitz's theorem therefore excludes other zeros of $R_*^2-\beta^2$ in the right half-plane.

\smallskip\noindent\emph{The analytic phase.}
Choose the analytic square root of $1-(R_*/\beta)^2$ positive on $(0,a_1)$. Integrating $-R_*'$ divided by $\beta$ times this root from zero gives $\theta$ with $R_*=\beta\cos\theta$, $\theta(a_j)=j\pi$. Near zero $\theta(z)\sim\sqrt{2z/\beta}$. Put $\phi(\zeta)=i\theta(-i\zeta)$. For $x>0$ write $\phi(x)=u+iv$. Then
\begin{equation}\label{I:p1:cosh}
 \beta\cosh\phi=\beta-Q(x)+ix,\qquad Q(x)=\beta-G_*(ix).
\end{equation}
Continuity from zero gives $u>0$, $0<v<\pi$. Separating the integral of $z/(z^2+y^2)$ in \eqref{I:p1:der} and taking boundary values gives
\begin{equation}\label{I:p1:Q}
 \frac{Q'(x)}x=\frac2\pi\int_0^\infty
       \frac{D_0(x)-D_0(t)}{(x^2-t^2)D_0(t)}\dd t,\qquad
        \phi'=\frac{-Q'+i}{\beta\sinh\phi}.
\end{equation}
The divided difference has nonnegative coefficients in $x^2$ and its value at zero is at least $1/(a_1^2+t^2)$ after division by $D_0(t)$. Hence $Q'/x\ge1/a_1$ and $xQ'\ge2Q$. Restricting the integral to $0<t<1$ gives $Q'(x)\gg e^x/x^2$ for large $x$. Thus $\rho=\pi-v$ tends to zero exponentially, by \eqref{I:p1:cosh}. Its derivatives are bounded by a polynomial times $e^{-x}$, by \eqref{I:p1:Q}, the product bounds and differentiation. On $t<x/2$ or $t>2x$ differentiate the quotient directly, and in between use the integral of the derivative in $x^2$. Here $|D_0^{(k)}(x)|\le C_k D_0(x)$ for $x\ge1$ by Cauchy's formula and $D_0'/D_0\le 1+2/x$.

For $\Rea z>0$ Schwarz reflection gives
\begin{equation}\label{I:p1:Lzero}
 \theta(z)=z+\pi-L_0(z),\qquad
 L_0(z)=\frac{2z}{\pi}\int_0^\infty\frac{\rho(t)}{z^2+t^2}\dd t .
\end{equation}
Indeed $\theta-\pi+L_0$ has purely imaginary boundary values, is bounded at zero by local H\"older continuity and extends to an entire function. Its imaginary part grows at most linearly since $|\sinh(\Ima\theta)|\le |R_*|/\beta$. The Cauchy integral is $O(1/z)$ uniformly at infinity, with derivative $O(1/z^2)$. To see this split at $|z|/2$ and, within one unit of a possible pole, subtract the density at its projection on the line. For derivatives first integrate by parts on a smooth cutoff. The same estimates apply to the integral in \eqref{I:p1:der}, giving $1+O(z^{-2})$ there. The reflected function is affine, and its values at zero and the contacts give \eqref{I:p1:Lzero}. This proves $u=x+H\rho$.

\smallskip\noindent\emph{The graph.}
Keeping only the first factor in the product ratio in \eqref{I:p1:der} gives $-R_*'(x)\le1-x/a_1$ on $(0,a_1)$, hence $a_1\ge4\beta$. If $a_1\ge A=\sqrt2$, replace $a_1$ by $A$ and $a_{j+1}$ by $j\pi$ in that ratio, decreasing it for $0<x<A$. Bound the product after the first factor below by $1-(x^2+y^2)/6$. Integration gives
\[
 2\beta\ge\int_0^A\{1-x/A-xA(1-x^2/A^2)/6\}\dd x
           =A/2-A^3/24>2(.286).
\]
Thus $1<a_1<\sqrt2$. For an upper bound in \eqref{I:p1:Q} telescope the product of $(a_j^2+x^2)/(a_j^2+t^2)$, taking the first factor last. The other factors have $\sum_{j\ge2}a_j^{-2}\le1/6$. Their divided difference is bounded by $e^{x^2/6}$ times its value at zero, which is at most $\min(1/6,t^{-2})$. Thus $Q'/x\le e^{x^2/6}(1/a_1+4/(\pi\sqrt6))$. While $Q\le\beta$, $x^2\le2\beta a_1$ and $\beta Q'/x<1$.

From \eqref{I:p1:Q}, $u'$ has the sign of $x-(\beta-Q)Q'\tanh^2u$, and $v'$ that of $\beta-Q+xQ'\coth^2u$. Both are positive. By symmetry $\phi(-x)=-\overline{\phi(x)}$. The boundary therefore closes at infinity to a Jordan curve. The minimum principle gives $\Ima\phi>0$ inside. After a fractional linear map to the disc the argument principle gives multiplicity one on the side containing the image of the positive imaginary axis and zero on the other.
\end{proof}

Subtracting $\rho(x)$ in the principal value gives $u\ge x$. For $x\ge1$ we have $Q\ge x^2/(2a_1)>\beta$, so $\rho<\pi/2$. Splitting at $1,4$ gives
\[
 \mu_0=\frac2\pi\int_0^\infty\rho\dd x
 \le 2+3+\int_4^\infty\frac{x\dd x}{\beta\sinh x}<6,\qquad
 0\le a_{j+1}^2-(j\pi)^2\le2\mu_0 ,
\]
the latter by $a_{j+1}-j\pi=L_0(a_{j+1})$.

Define the analytic function
\begin{equation}\label{I:p1:M}
 M(\zeta)=\frac{\sinh\phi(\zeta)}{F_0(\zeta)},\qquad
 \int_0^\infty\Ima M(x)\dd x=\frac\pi2 .
\end{equation}
It has no zeros in the upper half-plane since the simple zeros at $ia_j$ cancel. At zero $\phi(x)\sim(1+i)\sqrt{x/\beta}$, so $|M|\asymp|\zeta|^{1/2}$. By \eqref{I:p1:der}, $M(\zeta)$ equals $i$ times the probability integral there divided by $z\theta'(z)$, $z=-i\zeta$. Thus $M\sim-1/\zeta$ uniformly, proving the integral by an upper semicircle. Since $u=x+O(1/x)$, we also have $F_0(x)\sim xe^x/2$.

\section{The periodic equation}\label{I:p1:sec5}\label{I:p1:sec:period}
The change of variable $v=2n\sin(y/(2n))$ makes the endpoint $2n$ correspond to $y=\pi n$. After rotation the sine becomes a hyperbolic sine. This suggests replacing $x$ on the right of \eqref{I:p1:initial} by $\xi(x)$ and the Cauchy kernel by the cotangent kernel,
\[
  \xi(x)=\frac{\sin(\pi w x)}{\pi w},\quad
  K_w f(x)=\pv\int_\RR w\cot(\pi w(x-y)) f(y)\dd y,\quad D=(K_w-H)f .
\]
At $w=0$ take $\xi=x$ and the line transform. The physical degrees correspond to $w=i/(2\pi n)$. The jump is read on the positive real radius $w=1/L$, as a limit from above. Write $H_L$ for the periodic Hilbert transform with kernel $L^{-1}\cot(\pi x/L)$.

\begin{proposition}\label{I:p1:cont}
There exists a function $b$ with the regularity, symmetry, interpolation property and bounds \eqref{I:p1:small} of Theorem~\ref{I:p1:disc}. It is obtained from an even density $f$ with $f(0)=\pi$ by
\begin{equation}\label{I:p1:eq}
           \sinh(x+K_w f)\sin f=\xi(x)/b .
\end{equation}
For $w=1/L$ use the limit from above. On $0<x\le L/2$ put
\[
 F=\sum_{k\in\mathbb Z} f(x+kL)=r+is,\quad U=x+H_L F=Y+iV .
\]
Here $r,s,Y,V$ are real. Put $g=\xi\Rea(1/b)$. For $0<x\le5$,
\begin{align}
 &|s|,|V|<.10,\quad 0<r<\pi,\qquad 0<Y<6.2,\label{I:p1:near1}\\
 &\sin r>.014\sqrt x,\quad \sinh Y>.3\sqrt x,\quad
 g<2.5\sin r\sinh Y,\qquad \cos r<0\ \Longrightarrow\ Y<2.2 .\label{I:p1:near2}
\end{align}
At zero $Y/\sqrt x$ and $(\pi-r)/\sqrt x$ have positive limits with H\"older continuous extensions. For $4.95\le x\le L/2$,
\begin{equation}\label{I:p1:outer}
  g>14,\quad e^{-Y}<.009,\quad ge^{-Y}<.15,\qquad e^{Y-L}\le e^{3.6-L/2},\quad |f(x)|<.36 .
\end{equation}
In both ranges $|f(x+kL)|\le150|\xi(x)|e^{-|x+kL|}$ for $k\ne0$.
On $0<x\le L/4$ the differences $r-\rho,s,Y-u,V$ are $O(L^{-2}(1+x)^p)$ for some fixed power $p$, also in local H\"older norms of exponent $1/3$ on unit intervals, dividing by $\sqrt x$ at the first interval. From $L/4$ to $L/2$ one has $Y=x+O(1)$ and the local H\"older norms of $Y-x,V$ are uniformly bounded. \end{proposition}

\subsection{A scalar identity}
At $w=1/L$ put $q=e^{-L}$, $f_k=f(x+kL)$, $\alpha=\Ima b/\Rea b$, $\widehat g=\xi/b=g(1-i\alpha)$. The partial fractions of cotangent give
\begin{equation}\label{I:p1:list}
 \sinh(U+kL-i\Delta_k)\sin f_k=(-1)^k\widehat g,\qquad
 \Delta_k=\sum_{j<k}f_j-\sum_{j>k}f_j .
\end{equation}
Indeed $1/w$ approaches $L$ from below, so the Cauchy transform at $x-1/w$ contributes $-if(x-L)$ in addition to its principal value.

The next identity eliminates $s$ and $V=H_Ls$ from the imaginary part of \eqref{I:p1:list}, leaving only the scalar $\alpha$.

\begin{lemma}\label{I:p1:circle}
Suppose $h$ is real, even, $L$-periodic and H\"older continuous, and
\[
                   Ah+C H_Lh+D_1\alpha=W_1\qquad(0<x\le L/2).
\]
Suppose $A+iC$ never vanishes there and has an argument $\vartheta$ H\"older continuous on the closed half-period with $\pi/2<\vartheta(0)<\pi$ and $\vartheta(L/2)=0$. Extend $\vartheta$ oddly and periodically. With
\[
 \omega=\frac{\exp(H_L\vartheta)}{\xi^2|A+iC|},
 \qquad \int=\int_0^{L/2},
\]
we have, whenever $D_1\omega,W_1\omega$ are integrable,
\begin{equation}\label{I:p1:project}
        \alpha\int D_1\omega=\int W_1\omega,\qquad
                   \int \xi^2 A\omega=L/2 .
\end{equation}
In particular $Ah+CH_Lh$ cannot be strictly positive throughout the half-period.
\end{lemma}
\begin{proof}
In the variable $z=e^{2\pi i x/L}$, $\exp(H_L\vartheta-i\vartheta)$ is the boundary value of an analytic function with value one at zero. Its real mean gives the second identity. Multiply it by
\[
             -\frac{4\pi^2 z}{L^2(1-z)^2}\,(h+iH_Lh).
\]
The rational factor has boundary value $1/\xi^2$. The product has value zero at the centre and real part $\omega(Ah+C H_Lh)$ on the upper semicircle. Its real part is even. To justify the mean, subtract from $\vartheta$ the odd sawtooth $\vartheta(0)(1-2x/L)$ on the positive half. The continuous remainder has bounded conjugate. The exponential of the sawtooth contribution is $(1-z)^{2\vartheta(0)/\pi}$. The remaining singularity has exponent greater than $-1$, so radial integration is legitimate. In particular the weighted integral of $Ah+CH_Lh$ exists and vanishes, which excludes strict positivity.
\end{proof}

\subsection{Two comparisons}
Fix the real parts $r,Y$ and the function $g$. We use a real residual $\mathcal R(s,V,\alpha)$ vanishing at the solution. Near zero we eliminate all $f_k$ except $f_0$ and take the imaginary part of the equation at zero. Farther out we solve the small inverse sine equations for all indices and subtract the imaginary part of their sum from $s$. We join these two residuals by a smooth convex combination on $[4.95,5]$.

For either $J=0$ or $J=qg^2$, set $h=s-J$ and
\[
 W_1=-\mathcal R(J,H_LJ,0).
\]
Let $A,C,D_1$ be the averages of the three partial derivatives along the segment from $(J,H_LJ,0)$ to $(s,V,\alpha)$. Then Lemma~\ref{I:p1:circle} applies under its angle condition. For the nonzero trial,
\begin{equation}\label{I:p1:trial}
 J=qg^2,\qquad H_L J=-qgK,\qquad K=\frac{L}{\pi}\Rea(1/b)\cos(\pi x/L).
\end{equation}
The identity $g e^{-Y}\cdot g e^{Y-L}=qg^2$ explains the choice of $J$. Its conjugate has the sign needed where $\cos r<0$ (Figure~\ref{I:p1:fig:circle}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\begin{scope}[x=6.5cm,y=2.24cm,shift={(.045,0)}]
\draw[ax] (0,1.04)--(1.03,1.04) node[right] {$x$};
\draw[ax] (0,.05)--(0,1.26);
\draw[densely dashed,coord] (0,.55)--(1,.55);
\draw[very thick,ink] (0,1.04)--(1,.06);
\draw[very thick,rust] (0,.06)--(1,1.04);
\draw[coord,dashed] (.5,.06)--(.5,.55);
\fill[sea] (.5,.55) circle (2pt);
\node[ink] at (.32,.873) {$-x$};
\node[rust] at (.68,.873) {$x-L$};
\node[below] at (.5,0) {$L/2$};
\node[below] at (1,0) {$L$};
\draw[coord] (0,.06)--(1,.06)--(1,1.04);
\node[left] at (0,1.04) {$0$};
\node[left] at (0,.06) {$-L$};
\end{scope}
\begin{scope}[shift={(8.35,1.15)},x=6.03cm,y=1.64cm]
\draw[ax](-.05,0)--(1.065,0)node[right]{$x$};
\draw[ax](0,-.63)--(0,1.23);
\draw[coord,dashed](1,0)--(1,1);
\draw[sea,very thick,domain=0:1,samples=91]plot(\x,{sin(90*\x)^2});
\draw[ink,very thick,domain=0:1,samples=91]plot(\x,{-.5*sin(180*\x)});
\node[above,sea]at(.55,.61){$J$};
\node[below,ink]at(.5,-.515){$H_LJ$};
\node[below]at(1,0){$L/2$};
\node[left]at(0,1){$1$};
\end{scope}
\end{tikzpicture}
\caption{The logarithms of the neighbouring exponential factors have constant sum $-L$, also after replacing $x$ by $Y$. On the half-period at right the common scale is $q(L\Rea(1/b)/\pi)^2$. The conjugate vanishes linearly at zero, while $J$ vanishes quadratically.}\label{I:p1:fig:circle}
\end{figure}

\smallskip\noindent
\emph{The end of the period, $0<x\le5$.}
Hold $F,U$ fixed, replace $f_0$ by $F-\sum_{k\ne0} f_k$ and solve \eqref{I:p1:list} at the other indices on the small branch. Let $\mathcal R=\Ima T$, where $T$ is the left side minus the right side at index zero after this substitution. Then
\begin{align}
 T={}&\sinh U\sin F-\widehat g\notag\\
 &-4q\widehat g e^{iF}(\sinh^2 U\cos F+i\cosh^2 U\sin F)+R,\qquad
 |R|,\ |R_F|,\ |R_U|\le10^{13}q^2(g+g^2) .\label{I:p1:first}
\end{align}
Here $\widehat g$ is held fixed in the derivatives. The bounds hold along the segment joining the trial values to the given values.

Allow complex changes of $F,U$ of modulus $.1$ about the segment, with $|\widehat g|<1.001g$ by \eqref{I:p1:small}, so $|\Rea U|\le6.3$, $|\Ima F|\le.2$. In the ball $\sum_{k\ne0}|f_k|\le4000qg$, the small inverse at either of $\pm k$, $k>0$, is
\[
 \arcsin\frac{2(-1)^k \widehat g\,t}{1-t^2}\quad\text{or}\quad
 \arcsin\frac{-2(-1)^k \widehat g\,t}{1-t^2},
 \qquad t=q^k e^{\mp U\pm i\Delta_{\pm k}} .
\]
Thus $|t|<670q^k$. The sum maps the ball into itself with derivative norm below $6000qg$, since each $\Delta$ changes by at most twice the sum norm. The given tails lie in this ball by \eqref{I:p1:list} on their small branches, using first the last bound in Proposition~\ref{I:p1:cont}. Keeping only the neighbours gives
\[
 f_{-1}=2q\widehat g e^{U+iF},\qquad f_1=-2q\widehat g e^{-U+iF}
\]
to first order. The sum of the absolute errors, including the other terms, is at most $3\cdot10^7 q^2g^2$ plus $3000 q^2g$ for the more distant indices.

Indeed the terms beyond the neighbours sum to at most $3000q^2g$. In each neighbour the change of the exponent is at most $8000qg$, and the error of replacing the inverse by its linear term is at most $10(g+g^3)|t|^3$. Both first partials of $\sinh U\sin F$ and its second partials are bounded by $400$ on the enlarged set with these changes of arguments. Taylor's formula followed by Cauchy's estimate gives \eqref{I:p1:first}. For $x<1$ the bound on $|R|$ can be sharpened to
\begin{equation}\label{I:p1:rest}
     |R|\le10^{13}q^2 g(g+|\sinh U|+|\sin F|).
\end{equation}
Indeed every error linear in $g$ enters multiplied by one of the first partials of $\sinh U\sin F$, while the quadratic Taylor remainder already has the factor $g^2$.

For $J=qg^2$, taking imaginary parts at the trial values gives
\begin{equation}\label{I:p1:comparison}
 \frac{\Ima T(Y-iqgK,r+iJ)}{qg}
 =-K\cosh Y\sin r+\cos r\{g\sinh Y-4\sin r(1+2\sinh^2Y)\}
       +\epsilon .
\end{equation}
Here $|\epsilon|<.01\cosh Y\sin r$. To check the bound, for $x\ge1$ the error from \eqref{I:p1:first} is at most $10^{13}q(1+g)$ after division, with $g<19$. For $x<1$, $\sinh Y<5\sqrt x$ and $\sin r>.1\sqrt x$ by the bounds in Section~\ref{I:p1:sec:end}. Use \eqref{I:p1:rest} with $|\sinh U|+|\sin F|\le16\sqrt x$ at the trial values. In either case the changes in the first order term and the Taylor error of the unperturbed term are bounded after division by
$10^7 qg(1+K+g)^2$. These estimates use $g\le 3.61x$, $K\le1.16L$ and $L\ge42$.

The braces in \eqref{I:p1:comparison} are negative by \eqref{I:p1:near2}. If $\cos r<0$, their absolute value divided by $\cosh Y\sin r$ is at most $8\cosh(2.2)<37$, whereas $K>43$. Thus $W_1>0$ for $J=qg^2$.

For either trial $C>0$ on this interval. Indeed the leading derivative in $V$ is
\[
 \cosh Y\cos V\sin r\cosh s-\sinh Y\sin V\cos r\sinh s .
\]
The second term divided by the first has modulus at most $.011\tanh Y/\sin r<.8$ by \eqref{I:p1:near2} for $x\ge1$ and the bounds above for $x<1$. The perturbation in \eqref{I:p1:first} and its derivatives is $O(qg)$, bounded by $10^7 qg+10^{13}q^2(g+g^2)$ on this segment. At zero $A,C$ divided by $\sqrt x$ tend to the limits of $-Y/\sqrt x,(\pi-r)/\sqrt x$. Thus the angle starts in $(\pi/2,\pi)$. Also $D_1=O(x)$ and $W_1=O(x^{3/2})$. For integrability of $D_1\omega$ the exponent is $2\vartheta(0)/\pi-3/2>-1$. On the overlap $A>0$ by $|f_0|<.36$ and the tail bound.

\subsection{The small branches for \texorpdfstring{$4.95\le x\le L/2$}{the rest of the period}}
There is a useful cancellation if one treats the two neighbouring exponentials as independent variables. Write
\[
 a=\widehat g e^{-U},\qquad c=\widehat g e^{U-L},\qquad q=ac/\widehat g^2 .
\]
For $k\ge0$ solve for $f_k$ and $f_{-1-k}$ by the small inverse
\[
 \arcsin\frac{2(-1)^k\widehat g\, t}{1-t^2},\qquad
 t=\frac a{\widehat g}q^ke^{i\Delta_k}\quad\text{or}\quad
 t=\frac c{\widehat g}q^ke^{-i\Delta_{-1-k}},
\]
respectively. Their sum over all indices, denoted by $\mathcal S(a,c;\widehat g)$, is holomorphic for $|a|<.20$, $|c|<.04$, $|\widehat g|>14$, and has modulus below $.7$. Indeed use the ball
\[
 |f_0|\le.51,\qquad |f_{-1}|\le.15,\qquad
                  \sum_{k\ne0,-1}|f_k|\le.00006 .
\]
Here $|q|\le .008/196$. For the first two arguments use the bounds $2(.20)e^{.15006}/(1-.001)$ and $2(.04)e^{.51006}/(1-.001)$, and for the rest sum a geometric series with exponential factor $e^{.66006}$. These bounds preserve the ball. Multiplying each argument bound $b_0$ by $1.003/\sqrt{1-b_0^2}$ and summing gives a derivative bound below $.75$ in the sum norm. The given solution lies in the ball by \eqref{I:p1:outer} and the tail estimates. Throughout our segments $|a|<.151$, $|c|<2\cdot10^{-6}$.

Take $\mathcal R=s-\Ima\mathcal S$. Thus $A=1$. At $x=L/2$ one has $Y=L/2$, $V=H_LJ=0$ and interchanging the two lists gives $C=0$. This verifies the angle condition also through the overlap. The convergent inverses and Proposition~\ref{I:p1:cont} give H\"older continuity. In the overlap $A>0$ for both choices, so the arguments join in $(-\pi/2,\pi)$.

At $\alpha=V=0$ write $a=g e^{-Y}$, $c=g e^{Y-L}$. The imaginary part vanishes on both axes. If $r_*=\arcsin(g/\sinh Y)$, the terms linear in $c$ come from
\[
 f_{-1}=2ce^{ir_*},\quad f_1=-2a^2ce^{ir_*}/g^2,\quad
 f_0=r_*+i\coth Y\tan r_*\,(f_{-1}-f_1)
 \pmod{c^2}.
\]
Consequently
\begin{equation}\label{I:p1:far}
 \frac{\Ima\mathcal S(a,c;g)}{ac}
   =8+\frac4{\sinh^2Y}+E,\qquad
 |E|\le\frac{.7c}{.20\cdot.04\cdot.25(.04-c)}<.02 .
\end{equation}
The estimate sums Cauchy's coefficient bounds for powers $a^i c^j$, $i\ge1,j\ge2$.

For $J=qg^2$ replace $(a,c)$ by $(ae^{i\eta},ce^{-i\eta})$ with $\eta=qgK$. The term at $c=0$ has nonnegative imaginary part, since the argument of its arcsine does. The derivative in $\eta$ of the remaining sum is bounded by $200c$, by Cauchy's estimate on a disc of radius $.1$ and summation in $c$. Thus the loss is at most $200c qgK<.01qg^2$, since $cK/g\le1.16L e^{3.6-L/2}$. It follows that $W_1=\Ima\mathcal S-J>0$.

For this trial the right side of the first identity in \eqref{I:p1:project} is strictly positive. Hence $\alpha$ cannot vanish anywhere on $42\le L<\infty$.

\section{The size and sign of the jump}\label{I:p1:sec6}\label{I:p1:sec:jump}
\begin{proof}[Proof of Theorem~\ref{I:p1:disc} given Proposition~\ref{I:p1:cont}]\markpf{p1:disc}
We use the other trial, $J=0$. By \eqref{I:p1:small}, $\Rea(1/b)=1/\beta+O(L^{-2})$. The term $8$ in \eqref{I:p1:far} persists across a half-period of increasing length. The second identity of \eqref{I:p1:project} integrates it without approximating the weight over that long interval.

Set $a_0=\sinh u\cos\rho$, $c_0=\cosh u\sin\rho$ and $\vartheta_\infty=\arg(a_0+ic_0)$ on $x>0$, extended oddly. In the limit the three coefficients $(A,C,D_1)$ are
\[
                \sigma(x)(a_0,c_0,x/\beta),
\]
where $\sigma=1$ near zero, $\sigma=1/a_0$ on $x\ge5$ and the same convex combination is taken in the overlap. This follows by differentiating the two residuals at the limiting solution. From the analytic logarithm of $-\zeta M(\zeta)$ vanishing at infinity,
\[
       e^{H\vartheta_\infty}=|-xM(x)|,\qquad
             \omega_\infty=\frac{1}{\sigma x F_0(x)}.
\]
Indeed its imaginary boundary part is $-\vartheta_\infty$, and the logarithmic singularity at zero contributes nothing on a shrinking semicircle.

Subtract $8g^2 A$ from $W_1/q$ and denote the difference by $Z$. Equation \eqref{I:p1:first} gives the limit $4(x/\beta)\sin\rho\cos\rho$ near zero. On $x\ge5$ the remaining term in \eqref{I:p1:far} is $4g^2/\sinh^2Y+O(g^2 c)$, with limit $4\sin^2\rho$. The two expressions agree after including $\sigma$. Thus
\begin{equation}\label{I:p1:limits}
 \int D_1\omega=\frac\pi2+O(L^{-2}),\qquad
 \int Z\omega=\frac4\beta\int_0^\infty\frac{\sin\rho\cos\rho}{F_0}\dd x
                 +O(L^{-2}).
\end{equation}
In the first integral we used the normalisation of $\lambda$.

Let $\Delta$ denote subtraction of the limiting function. On a fixed interval at zero, \eqref{I:p1:first}, \eqref{I:p1:rest} and Proposition~\ref{I:p1:cont} give in the local H\"older norm
\[
 \left\|\Delta\left(\frac{A}{\sqrt x},\frac{C}{\sqrt x},
                   \frac{D_1}{x},\frac{Z}{x^{3/2}}\right)\right\|
      =O(L^{-2}).
\]
For the remainder divided by $x^{3/2}$ use the analytic tail equations, whose terms contain $g$ times a first partial or $g^2$. On $5\le x\le L/4$ the errors in $C,D_1,Z$ are $O(L^{-2}(1+x)^p e^{-x})$ for a fixed $p$, also on unit intervals in that norm. Indeed in the small inverses every term has a factor $a$ or $c$, and \eqref{I:p1:far} removes the constant from $W_1/(qg^2)$. On the last quarter the functions themselves satisfy a polynomial times $e^{-x}$ bound since $e^{x-L}\le e^{-x}$.

These bounds hold for the angle difference on the first quarter, without division by $\sqrt x$ at zero. For $0<x\le L/4$ they give
\[
 H_L\vartheta-H\vartheta_\infty
             =O\big(L^{-2}(1+x+|\log x|)\big).
\]
Indeed on $|y|\le L/2$ the kernel difference is $O(|x-y|/L^2)$. Within a unit of the pole subtract the value at $x$, separating the jump at zero, whose contribution costs $O(L^{-2}|\log x|)$. On the remaining quarter $H_L\vartheta$ stays bounded by the same local subtraction using periodicity. Since $\vartheta_\infty(0+)=3\pi/4$, $\omega_\infty=O(1/x)$ at zero. Exponentiating the error costs at most an additional $x^{-1/4}$ there for large $L$. The resulting errors are integrable against $D_1,Z$ with the rates in \eqref{I:p1:limits}, using $\xi/x=1+O(x^2/L^2)$ and $\xi/x\ge2/\pi$.

Put
\begin{equation}\label{I:p1:dconst}
                  d=-\beta\int_0^\infty\frac{\sin\rho\cos\rho}{F_0}\dd x .
\end{equation}
Equations \eqref{I:p1:project} and \eqref{I:p1:limits} now give
\[
 \alpha(\pi/2+O(L^{-2}))=
 q\{4L(\Rea(1/b))^2-4d/\beta^2+O(L^{-2})\}.
\]
Multiplication by $\Rea b$ gives \eqref{I:p1:jump}. The sign for all $L\ge42$ follows from continuity and nonvanishing. Section~\ref{I:p1:sec:data} encloses $d$.
\end{proof}

\section{An inverse on the line}\label{I:p1:sec7}\label{I:p1:sec:inverse}
To prove Proposition~\ref{I:p1:cont} we linearise \eqref{I:p1:initial}. Division by $\sinh\phi$ would introduce a pole at every contact. The factor $F_0$ cancels them all. One scalar condition then determines the height.

With $M,F_0$ from Section~\ref{I:p1:sec:phase} put
\begin{equation}\label{I:p1:data}
 M=\frac{\sinh\phi}{F_0},\quad W=1+x^2,\quad
 N=\frac{x}{WM},\quad T=\coth\phi,\quad P=\frac{W}{\beta F_0},
 \quad C=\coth u.
\end{equation}
Let
\[
 \av{A}=\frac2\pi\int_0^\infty A(x)\frac{\dd x}{W(x)},\qquad
 \av P=1,\qquad \av{PxC}=1,\qquad
 K_1=\frac{\beta}{24}(2\mu_0-\av{Px^2}).
\]
The two means follow from the normalisation of $\lambda$ and \eqref{I:p1:M}. For now the last formula defines $K_1$. We identify the coefficient in Section~\ref{I:p1:sec:rate}.
All norms without a domain below are on the positive half-line. We write $p=3/2$ for the derivative exponent.

\subsection{The linear unknown}
Take an even complex $G$ with $\av G=0$,
\begin{equation}\label{I:p1:ball}
          \|G\|_2<.012,\qquad \|G'\|_p<.026 .
\end{equation}
In formulas involving a real or imaginary part of a variation, first take real unknowns and then extend complex linearly or by power series. In particular put
\[
  Z_\pm=-HG\pm iG,\qquad
  \psi_+=NZ_+,\quad\psi_-=\bar N Z_-,\qquad
  h=\frac{\psi_--\psi_+}{2i}.
\]
The bar here and below conjugates only a fixed multiplier. Then
\[
                \psi_\pm=Hh\mp ih,\qquad
              \frac W x\imc(M\psi_+)=G ,
\]
where $\imc$ denotes the difference between the two expressions divided by $2i$. Indeed $Z_+$ is a Hardy function in the upper half-plane and vanishes at $i$ by the mean condition. This cancels the only pole of $N$ there, and multiplication preserves the Hardy class $H^2$ by division first by the corresponding Blaschke factor. The two opposite half-plane projections now give the assertion. Parity makes $h$ even.

Write $R=(|G|^2+|HG|^2)^{1/2}$. The Hilbert transform is isometric on $L^2$ and has norm $\sqrt3$ on $L^p$ \cite{graf}. The latter bound extends to complex functions by averaging the real projections over the circle. By parity,
\begin{equation}\label{I:p1:embed}
 \|R\|_2<.017,\quad
 \big\|(|G'|^2+|HG'|^2)^{1/2}\big\|_p
 \le(1+3^{3/4})^{2/3}\|G'\|_p<.0576,\quad
 \|R\|_\infty<.0481 .
\end{equation}
For the last inequality integrate $(R^{5/3})'$ towards infinity and use H\"older's inequality with the unrounded bounds. The root mean square of $Z_+,Z_-$ is $R$, so $|h|,|Hh|\le |N|R$.

\subsection{The fixed point equation}
Let $\chi$ be even, one through $18$, zero from $19$ onwards and linear in between on the positive axis. In computing $D$ use the trial density
\[
 f=\chi(\rho+h)+(1-\chi)e^{-x}\xi(x)B(x)\quad(x>0)
\]
extended evenly. The auxiliary unknown $B$ on $[18,\infty)$ satisfies
\begin{center}\small
\begin{tabular}{@{}lrr@{}}\toprule
Range&$\|B\|_\infty$&$\|B'\|_{L^p[j,j+1]}$ for integer $j$ in the range\\\midrule
$[18,20)$&$<30$&$<75$\\
$[20,\infty)$&$<150$&$<4500$\\\bottomrule
\end{tabular}
\end{center}
Use the supremum of the derivative norms and locally absolutely continuous representatives.

Put $\kappa=\beta/b$, $j(x)=\xi(x)/x$ and $J_D=(1-e^{-2D})/2$. Multiply the perturbed cosine by $e^{-D}$ before taking its jump. The identity
\[
  e^{-D}\cosh(\phi+\psi_++D)
       =\cosh(\phi+\psi_+)-J_D e^{-\phi-\psi_+}
\]
keeps $D$ out of the growing exponential. Since $\imc e^{-\phi}=-e^{-u}\sin\rho$, the equation for $G$ becomes
\begin{align}
 G_{\rm new}&=P\{\kappa j e^{-D}-1-J_D(C-1)\}+\mathcal N,\label{I:p1:map}\\
 \mathcal N&=\sum_{k\ge1}\frac1{k!}\imc\left[
    \{(-1)^kJ_D(T-1)-T_k\}N^{k-1}Z_+^k\right],\label{I:p1:nonlin}\\
 T_1&=0,\qquad T_{2l}=T,\quad T_{2l+1}=1\quad(l\ge1).\notag
\end{align}
Under $\imc$, the varying scalars $J_D$ and $\kappa$ are unchanged. Choose $\kappa$ to give $\av{G_{\rm new}}=0$. The other update is
\begin{equation}\label{I:p1:tailmap}
 B_{\rm new}=\frac{e^x}{\xi(x)}
 \arcsin\frac{\kappa\xi(x)}{\beta\sinh(u+Hh+D)}\qquad(x\ge18),
\end{equation}
using the removable value at zeros. At a fixed point \eqref{I:p1:map} gives \eqref{I:p1:eq} with $\rho+h$ in the sine and $u+Hh+D$ in the hyperbolic sine. On $x\ge18$ the small branch is forced by $|h|<.056$ and decay of $\rho$. Thus the two parts of the trial density coincide there.

\section{Uniform bounds for the translations}\label{I:p1:sec8}
For the estimates write
\[
 \tau=(42w)^2,\quad S=\pi^2/42^2,\quad
 \mu_l=\frac2\pi\int_0^\infty x^{2l}\rho(x)\dd x,\quad
 A=S\mu_0/3,\qquad K=-4SK_1/\beta .
\]
The calculation in Section~\ref{I:p1:sec:data} gives
\begin{gather*}
 .2801694<\beta<.2801696,\qquad .0439674<K_1<.0439677,\\
 2.72135<\mu_0<2.72136,\qquad 13.48<\mu_1<13.49 .
\end{gather*}
Section~\ref{I:p1:sec:data} gives the bounds
\begin{align}
 &\|N\|_\infty,\|NT\|_\infty<1.16,\qquad
           \|N'\|_p,\|(NT)'\|_p<1.8,\label{I:p1:mult}\\
 &0\le u-x<1.06,\qquad \|\rho'\|_p<2.7,\qquad
       \rho(x)\le8xe^{-x}\quad(x\ge10).\notag
\end{align}
In particular $\|h\|_2<.0198$, $\|h'\|_p,\|(Hh)'\|_p<.154$.

\begin{lemma}\label{I:p1:translate}
For $0\le x\le20$ put
\begin{gather*}
 v=((x+19)/42)^2,\qquad
 l=\frac{2.17}{42^4}\frac{1-v/3}{(1-v)^2},\\
 \alpha=.00016+l(2.78x^2+105),\quad
 \gamma=.00017+l(8.34x^2+105).
\end{gather*}
Then, with $\|\omega\|_{L^p(0,20)}<.0003$ and $\omega\ge0$,
\begin{align}
 |D+A\tau x|&\le x\alpha,\qquad |D'+A\tau|\le\gamma+x\omega,\label{I:p1:dsmall}\\
 |D|&\le U_0:=x(A+\alpha)<.76,\qquad V_0:=A+\gamma<.10 .\notag
\end{align}
On $x\ge20$ we have $|\Rea D|\le2.4$ and $\|D'\|_{L^p[j,j+1]}\le22$ for every integer $j\ge20$.
\end{lemma}
\begin{proof}
First use the compact part $f_c=\chi(\rho+h)$. Its mass with measure $\dd x/\pi$ on the full line differs from $\mu_0$ by less than $.056$, since $(2/\pi)\sqrt{19}\|h\|_2<.055$ and the omitted initial tail is bounded by \eqref{I:p1:mult}. The mass and second moment of $|f_c|$ with this measure are below $2.78$ and $35$. For $x\le20$ expand the kernel in $x-y$. Its linear contribution is $-A\tau x$ with derivative error less than $.00011$. For the remaining terms, after differentiation use
\[
 \sum_{k\ge2}\frac{2\zeta(2k)(2k-1)|x-y|^{2k-2}}{42^{2k}}
       \le 3l |x-y|^2 .
\]
The cross term integrates to zero by evenness. Integration from zero, using that $l$ increases, gives the value bound.

For a Cauchy transform $\mathcal C a(z)=\int a(y)\dd y/(\pi(z-y))$, either horizontal boundary value is $Ha\mp ia$. On any horizontal line in one half-plane the same bounds follow by Poisson extension. In particular the derivative norm on the line is at most $(1+\sqrt3)\|a'\|_{L^p(\RR)}$. For $0<\delta<1$ an upper bound for the supremum of the transform is
\begin{equation}\label{I:p1:cauchy}
 \Big(1+\frac2\pi\log(1/\delta)\Big)\|a\|_\infty+
 \frac6\pi\delta^{1/3}\|a'\|_{L^p(\RR)}+\frac1\pi\|a\|_{L^1(\RR)} .
\end{equation}
Subtract the central value through distance $\delta$ and split again at distance one.

On a rectangle of $x,y$ values choose the integer $k$ nearest to $\Rea(w(x-y))$ at its centre. Write $z=w(x-y)-k$. The kernel difference is the sum of
\[
 w\{\cot(\pi z)-1/(\pi z)\},\qquad
 \frac1{\pi(x-y-k/w)}-\frac1{\pi(x-y)} .
\]
The second pair cancels if $k=0$. In $|\Rea z|\le b_0$ the bounds for the braces and their derivative are respectively
\[
 (1.6,8),\quad(2.3,13),\quad(12,370)
   \qquad\text{for } b_0=.76,\ .81,\ .97 .
\]
Use the maximum principle on the vertical boundaries, where $|\cot(\pi z)|\le\max(1,|\cot(\pi b_0)|)$, and let the horizontal boundaries tend to infinity.

For $f_c$ and a unit $x$ interval above $20$, choose the integer using the centre $y=0$. Use $.76$ through $|y|\le10$ and $.97$ outside. The total mass in ordinary measure is below $8.8$, of which less than $.16$ lies outside by \eqref{I:p1:mult} and Cauchy--Schwarz. The smooth term is bounded by $.39$, with derivative below $.08$. When $k\ne0$, the subtracted transform at $x$ is bounded by $(8.8/10+.16)/\pi<.34$, with derivative below $.09$. For the translated transform the real part for $\rho$ is bounded by $1.06$. The cutoff costs less than $.001$ by \eqref{I:p1:cauchy} and the tail estimates below. For $\chi h$ the full-line norms of the function in $L^2$ and derivative in $L^p$ are below $.029$ and $.30$. Integrating the derivative of $|H(\chi h)|^{5/3}$ in both directions as in \eqref{I:p1:embed} gives a supremum below $.16$ for the Hilbert transform. Adding the density costs at most $.056$. Finally $\|f_c'\|_{L^p(\RR)}<4.7$, which suffices for the derivative.

\smallskip\noindent
\emph{The tail and the cancellation at zero.}
Split the remaining part into functions $\xi a$ on disjoint half-lines, with
$a=\pm e^{-|y|}B(|y|)$ times translates of the trapezoid supported on $[18,24]$, equal to one on $[19,23]$ with linear ends. Translate by multiples of five to the right and reflect for the negative half-line. The sign makes $\xi a$ even after reflection. The following bounds are sums of full-line norms over the separate pieces.
\begin{center}\small
\begin{tabular}{@{}lrrr@{}}\toprule
Function&Supremum&$L^1$&Derivative in $L^p$\\\midrule
$a$&$10^{-6}$&$2.6\cdot10^{-6}$&$.000041$\\
$\xi a$&$.00008$&$.00023$&$.0045$\\\bottomrule
\end{tabular}
\end{center}
For example, sum on the unit intervals starting at $j\ge18$ the bounds $b_j e^{-j}$ and $(2b_j+c_j')e^{-j}$, where $b_j,c_j'$ are the two bounds for $B,B'$ in Section~\ref{I:p1:sec:inverse}. For $\xi a$ multiply by $(j+1)e^{.075 j}$ and add $b_j e^{-.925j}$ for the derivative, using $e^{.075x-x}$ before taking the supremum. Count both halves and the overlapping intervals twice where appropriate. For the first column take the largest bound on each trapezoid.

For each support interval we may use $.81$ in the rectangle estimate, even with $0\le x\le20$. If $k\ne0$, $|x-y|\ge .19\cdot42$. Thus the smooth terms including the unshifted subtraction have derivative bounded in sum by $.000003$. On $x\ge20$ the Cauchy bounds with $\delta=10^{-6}$ immediately give the asserted margins. On $[0,20]$ write the translated term at $z_0=x-k/w$ as
\[
  \xi(z_0)\mathcal C a(z_0)+
   \frac1\pi\int\frac{\xi(y)-\xi(z_0)}{z_0-y}a(y)\dd y .
\]
The last integral has derivative bounded by $(.075/(2\pi))\int e^{.075\max(x,|y|)}|a(y)|\dd y$ since the imaginary parts of $\pi w z_0$ and $\pi w x$ agree. The bounds for $a$ give less than $.000001$ in sum. Now $\xi(z_0)=(-1)^k\xi(x)$, $|\xi(x)|\le1.43x$ and $|\xi'(x)|\le2.36$. Formula \eqref{I:p1:cauchy} with $\delta=10^{-6}$ bounds the sum of the Cauchy suprema by $.000012$. When differentiating the Cauchy factors, the $L^p$ cost after division by $x$ is at most $1.43(1+\sqrt3)\cdot.000041$. The remaining smooth sum vanishes at zero by oddness of the full translation difference. These estimates give \eqref{I:p1:dsmall}, including the allowances above $.00011$. At $w=0$ there is no translation term.
\end{proof}

\section{Estimates for the fixed point}\label{I:p1:sec9}
\label{I:p1:sec:data}
Only the initial functions on $[0,20]$ require subdivision. All estimates allow complex $\tau$ of modulus at most one.

\subsection{The initial functions beyond 20}
By the contact equation in \eqref{I:p1:Lzero},
$0\le a_{j+1}^2-(j\pi)^2\le 2\mu_0$ for $j\ge1$. The normalization $F_0(x)\sim xe^x/2$ there and the product for $\sinh x$ give
\[
 \frac{F_0(x)}{x\sinh x}=
  (1+a_1^2/x^2)\prod_{j\ge1}
  \left(1+\frac{a_{j+1}^2-(j\pi)^2}{x^2+(j\pi)^2}\right).
\]
For $x\ge18$ this ratio lies between $1$ and $(1+1.46/x^2)e^{2.722/x}$ since Section~\ref{I:p1:sec:contacts} gives $a_1<1.205$. Its logarithmic derivative has modulus at most $3/x^2$ by comparing the sums to integrals. In particular $F_0<.60xe^x$. 
Here $Q(0)=0$ and $Q$ has nonnegative coefficients by \eqref{I:p1:Q}. For $x\ge18$, $Q'<\beta e^x$. Indeed the part through $x/2$ costs at most $4\beta F_0(x)/(3x)$. On $[x/2,x]$ the integrand is at most $2D_0(x)/(xD_0(x/2))$ since $0<D_0'/D_0<2$ there. On $[x,2x]$ use $2/x$, and beyond $2x$ use $1/(t^2-x^2)$. Use $D_0(x/2)\ge 2^{-1}x\sinh(x/2)/c$ in these bounds.

As $Q''(x)\le Q'(x+1)$, \eqref{I:p1:Q} gives $|\phi'|<2.1$, $|\phi''|<11$. From the sine equation and $\rho<\pi/2$ from $x=1$ onwards,
\[
 \rho\le8xe^{-x}\ (x\ge10),\qquad
 |\rho'|\le 20xe^{-x},\quad |\rho''|\le200xe^{-x}\ (x\ge18).
\]
For $x\ge20$ differentiate $H\rho$ outside $|t-x|\le1$ by the kernel and inside by local subtraction. This gives
\[
 |u'-1|\le\frac{4\mu_0}{x^2}+
 \frac{16(1+x/2)e^{-x/2}+416(x+1)e^{1-x}}{\pi}<\frac{14}{x^2}.
\]
The corresponding undifferentiated bound, with $2\mu_0/x$ in place of $4\mu_0/x^2$, gives $u-x<.3$. Hence $|N|,|NT|<1.16$ from $x=20$ onwards. Logarithmic differentiation gives $|N'|,|(NT)'|<23/x^2$, using $|T-1|\le3e^{-2x}$ and $|T'|\le10e^{-2x}$. Each tail derivative costs less than $.28$ in $L^p$.

\subsection{The finite interval}
The code starts from $F_0(0)\in[2.8439,2.847]$, checked by integrating $1/D_0$ as described below. On $[0,20]$,
\begin{gather}
 |N|,\ |NT|\le1.01,\quad
 \|N'\|_p\le1.68,\quad \|(NT)'\|_p\le1.02,\quad
 \|\rho'\|_p\le2.68,\quad e^{u-x}<2.86 .\label{I:p1:init}\\
 .41<\sinh u/\sqrt x<115,\quad |N|/\sqrt x<1.2,\quad(0<x\le5),\notag\\
 |N|/\sin\rho<9.5,\quad |N|C<1.3,\quad U_0 C<.031
                   \quad(0<x\le5).\label{I:p1:init2}
\end{gather}
Also $\sinh u/\sqrt x<4$ up to one and $\cos\rho>.13$ on $[1,5]$. This proves \eqref{I:p1:mult} with the tail estimates.

To state the remaining bounds, put
\begin{gather*}
 \kappa_0=1+K\tau,\quad L=P(K+AxC-Sx^2/6),\quad
 \mathcal A=Pje^{-D},\\
 \mathcal E=P\{\kappa_0je^{-D}-1-J_D(C-1)\}-\tau L,
 \quad \mathcal T=J_D(T-1).
\end{gather*}
Here $L$ denotes a function of mean zero by \eqref{I:p1:M} and the definition of $K_1$. 

On $[0,20]$ the derivative column omits $x\omega$ in \eqref{I:p1:dsmall}. Add the last column times $\|\omega\|_p$ to restore it.
\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}\toprule
Function $Y$&$\|Y\|_2$&$\|Y'\|_p$&$\av{|Y|}$ on the interval&Multiplier\\\midrule
$L$&.0045&.008&.0017&0\\
$\mathcal E$&.0017&.0028&.0004&2.2\\
$\mathcal A$&2.1&.85&1.01&2.2\\
$\mathcal A-P$&.03&.043&.007&2.2\\
$\mathcal T$&.0004&.0058&.0002&.55\\\bottomrule
\end{tabular}
\end{center}
In addition $\|\mathcal T\|_\infty\le.0004$. For the two cancellations in the table put $E=e^{U_0}$, $I=C-1$, $j_2=1.1 S^2 x^4/120$, $j_*=Sx^2/6+j_2$. The absolute errors in replacing $j$ by $1-\tau Sx^2/6$ and its derivative by $-\tau Sx/3$ are at most $j_2$ and $1.2 S^2x^3/30$, respectively, by the sine series. For $\mathcal E$ divide by $P$ and sum
\begin{align*}
 &x\alpha C,\qquad \tfrac12 U_0^2 E+I U_0^2 E^2,\\
 &j_2+\{j_*+|K|(1+j_*)\}U_0 E+|K|j_* .
\end{align*}
For their derivative bounds use $\gamma C+x\alpha|C'|$ in the first term. For the exponential remainders $e^{-D}-1+D$, $J_D-D$ use $V_0 U_0 E$, $2V_0 U_0 E^2$. For the single factor $e^{-D}-1$ use $V_0 E$. These are bounds for derivatives of the original terms. Include the derivative of $P$ by the product rule. For $\mathcal T$ use $U_0 E^2|T-1|$ and $E^2(V_0|T-1|+U_0|T'|)$. The two multipliers bound
\[
 x P E\big(1.02(1+j_*)+E I\big),\qquad x E^2|T-1| .
\]

\smallskip\noindent
\emph{Arithmetic for the table.}
Section~\ref{I:p1:sec:contacts} encloses $D_0$ and $Q$ through degrees $60$ and $45$ in $x^2$, respectively. For the discarded terms use the coefficientwise bounds
\[
 D_0(x)\preceq (1+x^2)\sinh(x)/x,\qquad
                    Q'(x)/x\preceq 2(1+x^2)\sinh(x)/x .
\]
For the second bound telescope the product in \eqref{I:p1:Q}. Each preceding product is bounded by the first series. The integrated coefficients are $1/a_1$ for the first term and at most $a_1/a_j^2$ thereafter, with sum below $2$. Thus $10^{-17}$ covers each omitted tail, including the derivatives and $(Q/x)'$, through $20.01$.

Set $x=t^4$ and use intervals in $t$ of length $1/9000$, ending with the first one covering $20$. For a derivative $D_1$ integrate $4|\sqrt{x}D_1|^{3/2}$ in $t$. This removes the singularity at zero. In the code $s=\sinh\phi/\sqrt x$ is obtained by squaring, using
\[
 s^2=\frac{-Q/x+i}{\beta}\left(2+\frac{-Q+ix}{\beta}\right),
 \quad \Ima s>0,\qquad
                \frac{\sinh^2 u}{x}
     =\frac12\left(|s|^2+\frac{x+Q^2/x-2\beta Q/x}{\beta^2}\right).
\]
The integral for $c$ uses the same subdivision with upper tail at most $10^{-7}$ before normalization, from $D_0\ge\sinh(x)/x$. The check of $c$ uses only $D_0$. For exponentials up to $20.01$ the degree 90 Taylor sum has error below $10^{-16}$. For \eqref{I:p1:dconst} the same subdivision suffices, with tail below $10^{-14}$ by $\rho\le8xe^{-x}$ and $F_0\ge x\sinh x$. Interval operations use a 64-bit significand, rounding to nearest and enlargement by $1.5\cdot10^{-19}$ times the modulus plus $10^{-3600}$. 

\subsection{Enclosing the contacts}\label{I:p1:sec:contacts}
The program \texttt{continuation.cpp} starts with the contact intervals of Section~\ref{I:p1:sec:phase} and the coarse interval for $\beta$ there. At each step it encloses $Q$ by \eqref{I:p1:Q}, then $\beta$ by the first contact, then $\rho$ by \eqref{I:p1:cosh}. The next contact intervals come from the decreasing equation
\begin{equation}\label{I:p1:contract}
        \frac{j\pi}{a}+\frac2\pi\int_0^\infty
                \frac{\rho(x)}{a^2+x^2}\dd x=1,\qquad a=a_{j+1}.
\end{equation}
Only certified endpoint signs narrow an interval. For $j\ge96$ put $z=a^{-2}$ and $l=a(a-j\pi)$. Then
\[
 \mu_0-\mu_1z\le l\le\mu_0-\mu_1z+\mu_2z^2,\quad
 a^2=(j\pi)^2+2l-zl^2 ,
\]
by geometric division. These inclusions need no convergence assumption.

\smallskip\noindent\emph{Products and integrals.}
Keep $J=448$ contacts and factor $D_0=D_JD_{\rm tail}$. Let $b_k=\sum_{j\ge J}(j\pi)^{-2k}$. The omitted reciprocal squared contacts have power sums in $[b_k-12kb_{k+1},b_k]$. For $p=2k$, Euler--Maclaurin gives $(J\pi)^p b_k$ in
\[
 \frac{J}{p-1}+\frac12+\frac p{12J}
 -\frac{p(p+1)(p+2)}{720J^3}
 +[0,2]\frac{p(p+1)(p+2)(p+3)(p+4)}{30240J^5},
\]
using $|B_6(\{x\})|\le1/42$ in the integral remainder. Newton's identities give the elementary and complete homogeneous functions $e_i,h_i$ of these omitted numbers through $60$, in local notation.

The quotient in \eqref{I:p1:Q} increases coefficientwise with each reciprocal squared contact. Indeed writing the changed factor last, its contribution is the preceding product ratio times $1/(a_i^2+t^2)$. For each endpoint list of the retained contacts the integrals
\[
 M_r=\frac2\pi\int_0^\infty\frac{t^{2r}\dd t}{D_J(t)}
 =\sum_{i=1}^J\frac{a_i(-a_i^2)^r}{\prod_{k\le J,k\ne i}(1-a_i^2/a_k^2)}
 \quad(0\le r\le7)
\]
follow by partial fractions. The same formula at each prefix for $r=0$ integrates the successive terms of the telescoping product. To add the omitted factors, let $J_r$ be the same integral with $D_0$. For $0\le r\le6$,
\[
 \left|J_r-\sum_{k=0}^{6-r}(-1)^k h_k M_{r+k}\right|\le h_{7-r}M_7
\]
by Taylor's inequality for $1/D_{\rm tail}$. After factoring out $D_J(x)$ the missing contribution to $Q'/x$ in degree $x^{2k}$ is $\sum_{r\ge0}e_{k+1+r}J_r$. After $r=6$ its remainder is at most $e_{k+8}M_7$, since $e_{i+j}\le e_i e_j$. The full coefficient is at most $M_0 e_{k+1}\le M_0 e_1^{k+1}/(k+1)!$ by the same argument. For $0\le x\le169$ bound the sum from $k=46$ by a geometric series at $169$, folding it into the term $k=45$ before integration. Higher powers than $192$ of $x^2/169^2$ in the resulting polynomial can similarly be enclosed in degree $192$.

For the first contact $2\beta=a_1+Q(ia_1)$. The right side increases with the contact list, by integrating $-R_*'$ from \eqref{I:p1:der} to the first contact. Use the endpoint lists before the degree reduction. The allowance $(e_1a_{1,+}^2)^{45}$ for the endpoint upper bound $a_{1,+}$ covers the omitted series and its folded majorant, by $e_1<.001$, $M_0\le1.42$, $D_J(ix)\le1$ up to each first contact and the factorial bound above. Finally $\av{Px^2}=J_1/J_0$ in the integral notation of this paragraph.

\smallskip\noindent\emph{Quadrature.}
With $x=t^2$ and $C_*'=(\sqrt{Q^2+x^2}+\sqrt{(Q-2\beta)^2+x^2})/2$ we have $\cos\rho=(Q-\beta)/C_*'$. The angle decreases with $Q$ and increases with $\beta$ by differentiation. Integrate the two bounding functions separately, fixing their polynomial coefficients. Use four-point Gauss quadrature on $0\le t\le13$ with $64$ panels per unit for $16$ rounds and $128$ for four more. At zero use
\[
 \rho=\pi-2\arcsin\left(t\sqrt{
 \frac{\sqrt{1+(Q/x)^2}+Q/x+x/(\sqrt{(Q-2\beta)^2+x^2}+2\beta-Q)}
 {4C_*'}}\right).
\]
From $t=11/8$ use $\arcsin(x/\sqrt{(C_*')^2-\beta^2})$. On a panel of half-width $h$, polynomial exactness gives an error at most $4h^9$ times the supremum of the absolute eighth Taylor coefficient of the integrand. Interval differentiation encloses the coefficients $c_k$ of $\rho(t^2)$ on cells of width $1/64$. Multiply $\sum_{k=0}^8 4^{8-k}|c_k|$ by a bound for the remaining weight on a circle of radius $1/4$. For $2t^{4j+1}$ take $2(t+1/4)^{4j+1}$, and for $2t/(a^2+t^4)$ take $12(t+1/4)/a^2$, since the four poles have distance at least $\sqrt{a/2}$ and $a\ge1.1$. Beyond $169$, $\rho\le 20xe^{-x}$ gives a tail below $5\cdot10^{-70}169^{2j}$ for the moments through $j=2$. The final enclosure gives $1.203<a_1<1.205$. The angle evaluations use two half-angle reductions and the arctangent series through degree $33$, with error after rescaling below $10^{-21}$ times the reduced argument.

\subsection{Closing the estimates}
For $x\ge20$ one has $P\le 7.2(x+1)e^{-x}$, $|P'|<1.2P$, $|j|,|j'|\le e^{.075x}$. Thus for each of $L,\mathcal E,\mathcal A,\mathcal A-P$ the additional bounds in the first three columns are $.00006,.0011,.0000003$ respectively. To detail the largest cost, on $[m,m+1]$ the derivative of $P\kappa_0 j e^{-D}$ costs at most
\[
     7.2(m+1)e^{-.925m}\,1.004 e^{2.4}(1.2+1+22)
\]
in $L^p$. Sum from $20$ on. For $J_D I$ use $|J_D|\le62$, $|J_D'|\le122|D'|$, $I\le3e^{-2x}$ and $|I'|\le10e^{-2x}$. For $T-1$ the same bounds yield $\|\mathcal T\|_\infty<.00041$ and $\|\mathcal T'\|_p<.0063$ on the half-line.

For the nonlinear sum in \eqref{I:p1:nonlin} one obtains
\begin{equation}\label{I:p1:nonest}
 \|\mathcal N\|_2<.00055,\quad \|\mathcal N'\|_p<.0062,\qquad
                    \av{|\mathcal N|}<.00013 .
\end{equation}
Set $z=.0481$, $b_0=1.16$ and $v_k=.00041+\mathbf1_{k\ge2}$. On either bank the coefficients before division by $k!$ are bounded by $B_k=v_k b_0^{k-1}$, their derivatives in $L^p$ by $D_k=.0063 b_0^{k-1}+1.8(k-1)v_k b_0^{k-2}$. Use $NT$ as one factor for even $k$. For $k\ge2$ the mean of $|Z_\pm|^k$ over the two signs is at most $(\sqrt2 z)^{k-2}R^2$. The differentiated powers use Cauchy--Schwarz in the signs. Thus the contributions to the three bounds are at most
\[
 \frac{(\sqrt2 z)^{k-2}}{k!}
  \left(B_k z\cdot.017,\ \ D_k z^2+kB_k z\cdot.0576,\
                          \frac2\pi B_k(.017)^2\right).
\]
For $k=1$ use $.017 B_1$, $zD_1+.0576B_1$ and $.017 B_1$ respectively. Summing proves \eqref{I:p1:nonest}.

Since $|\av{\mathcal A}-1|<.008$, we have
$|\kappa-\kappa_0|=|\av{\mathcal E+\mathcal N}/\av{\mathcal A}|<.00055$.
Hence $|\kappa-1|<.0041$ and $|\beta/\kappa-\beta-c_1w^2|<.0002$.
The table applied to $G_{\rm new}=\tau L+\mathcal E+\mathcal N+(\kappa-\kappa_0)\mathcal A$ gives
$\|G_{\rm new}\|_2<.009$ and $\|G_{\rm new}'\|_p<.021$.

In \eqref{I:p1:tailmap} the arcsine argument $z$ has $|z|<.0001$ by Lemma~\ref{I:p1:translate}. Hence $|B_{\rm new}|<17$ through $20$ and $<85$ thereafter. The logarithmic derivative of $e^x/\sinh(u+Hh+D)$ costs at most $1+1.001(2.1+.154+\|D'\|_p)$ on each unit interval, with $\|D'\|_p\le.106$ through $20$ and $\le22$ thereafter. Differentiating the remaining factor $\arcsin(z)/z$ by its series adds below $.01$ to the output derivative norm, using $|\xi|,|\xi'|\le(1+x)e^{.075x}$. These estimates give the bounds $75$ and $4500$.

\section{The continued height}\label{I:p1:sec10}\label{I:p1:sec:end}
\markpf{p1:cont}\emph{Proof of Proposition~\ref{I:p1:cont}.} Use the maximum of the scaled norms in \eqref{I:p1:ball} and the two ranges for $B$ as a Banach norm on the pair. The preceding estimates show that the update is holomorphic in this unit ball and maps it into a concentric ball of radius strictly smaller than one, uniformly in $w$. Indeed the translation estimates are bounds for linear maps, the series converge locally normally in the indicated norms, and the scalar denominator is bounded away from zero.

At $z$ in the unit ball give $v$ the norm $\sup_f|Df(z)v|$, over holomorphic maps to the unit disc. This is between $\|v\|$ and $\|v\|/(1-\|z\|)$ by linear functionals and Cauchy's estimate. For the update $T_*$ the map $y\mapsto T_*(y)+\delta(T_*(y)-T_*(z))$ still maps the ball into itself for a fixed $\delta>0$. Composition therefore shows that $T_*$ decreases the infinitesimal norm by the factor $(1+\delta)^{-1}$. Integrate along the segment between the initial pair zero and its first image and then along successive images. The resulting geometric bound proves existence and uniqueness.

For $\Ima w>0$ the iterates depend holomorphically on $w$ by local subtraction in the kernel and uniform convergence on compact subsets. Up to the real diameter each finite iterate is continuous locally in $x$ and continuous for the scalar $\kappa$. Indeed the compact-interval derivative bounds give uniform H\"older continuity of exponent $1/3$. The Hilbert integrals converge by local subtraction and the $L^2$ bound at infinity. For the translated poles use the same argument for the lateral Cauchy values, truncating the tail by the summable bounds in Lemma~\ref{I:p1:translate}. The scalar integral converges by the bounds with weight $1/W$. These arguments apply also at zero, where each fixed compact piece has vanishing translation difference. Uniform iteration gives continuity of $b=\beta/\kappa$. At zero $G=0$ is preserved and $\kappa=1$. Conjugation gives the stated symmetry.

For $X=2\pi n$, $n\ge7$, the solution at $w=i/X$ is real. In $0<\Ima z<2\pi n$ put
\[
 \Phi_n(z)=z+i\pi+\frac1{2\pi n}\int_\RR
                  \coth((z-y)/(2n))f(y)\dd y,\qquad
                    v=-2ni\sinh(z/(2n)).
\]
On the bottom boundary $\Phi_n=x+K_w f+i(\pi-f)$, hence $-v-b\cosh\Phi_n$ is real on that edge for $x\ge0$ by \eqref{I:p1:eq}. On the imaginary axis $\Phi_n$ is imaginary, and on the line $\Ima z=n\pi$ its imaginary part is $(n+1)\pi$. The right half of this half-strip maps onto the fourth quadrant in $v$. Reflection in the two axes gives an even entire function, the corners being removable by boundedness. The integral is bounded by local subtraction and the tail decay. Since $\Rea z=2n\log |v|+O_n(1)$ at infinity the function has degree at most $2n$. On $0\le v\le2n$ the residual for $-v$ is bounded by $b$ and has alternating values at $n+2$ points since $\Phi_n$ runs continuously from zero to $(n+1)\pi i$. Alternation in $v^2$ gives $b=B_n$.

On the real bank for $x\le L/2$ we have
\[
 F=\rho+h+\sum_{k\ne0} f_k,\qquad
 Y+iV=u+Hh+D+i\Delta_0 .
\]
Each sum over the nonzero indices is bounded in modulus by $301 x e^{x-L}$ using \eqref{I:p1:tailmap}. Up to $5$ this is below $10^{-12}x$. By \eqref{I:p1:init2} the change from $\rho$ is at most $.458\sin\rho$, and the change from $u$ multiplied by $C$ is below $.095$. Thus $\sin r>.54\sin\rho$, $\sinh Y>.89\sinh u$, and \eqref{I:p1:near1}--\eqref{I:p1:near2} follow from \eqref{I:p1:init}--\eqref{I:p1:init2}. In particular $\cos r<0$ forces $x<1$. For $x\le1$ we have $\sinh Y<5\sqrt x$ and $\sin r>.1\sqrt x$. At zero $N/\sqrt x$ is analytic in $\sqrt x$, and $G,HG$ are H\"older continuous. The translation term is $O(x)$ with derivative in $L^p$ and, by the cancellation in Lemma~\ref{I:p1:translate}, its quotient by $x$ is H\"older continuous there. The translated tails have the same property since they contain $\xi$. This gives the claimed endpoint regularity.

For $x\ge4.95$ the two tail sums are below $.000006$. Use $u\ge x$ and $U_0<.034$ up to $6$, $U_0<.062$ from $6$ to $10$, then $.76$ through $20$. Beyond $20$ use $|\Rea D|\le2.4$. These estimates give \eqref{I:p1:outer} by $g\le3.61x$, $\rho(4.95)\le\arcsin(4.95/(\beta\sinh(4.95)))$ and $|Hh|,|h|<.056$. 

\subsection{Convergence at infinite degree}\label{I:p1:sec:rate}
For the rates in \eqref{I:p1:small} and \eqref{I:p1:limits} put $X=1/|w|$ along either radius. Hold the tail variable $B$ at its fixed point value. The first component of the update is still a holomorphic contraction of the $G$ ball with uniform factor in the metric above.

At $G=0$ this component is $O(X^{-2})$ in the two norms of \eqref{I:p1:ball}. For bounded $G$ and $0\le x\le X/4$ split the defining integral for $D$ by a smooth even cutoff at $|y|=X/3$ with transition of width one. On the inner part the derivative of the kernel difference is $O(X^{-2})$ by the cotangent series, so oddness gives $D=O(xX^{-2})$ there for this part. The outer contribution and its derivative on each unit interval are $O(e^{-X/5})$ in supremum and $L^p$, respectively, by the tail summation in Lemma~\ref{I:p1:translate} starting at $X/3-2$. On the first interval the same bounds hold after division by $x$ for the translated Cauchy terms since $\xi(x-k/w)=(-1)^k\xi(x)$, and the smooth odd remainder has exponentially small first two derivatives by the same kernel bounds. Thus $D/x$ is $O(X^{-2})$ in the local H\"older norm there. The sine factor satisfies $|j-1|+|j'|=O(X^{-2}(1+x)^2)$ up to $X/4$. These estimates give the asserted norm bound at zero by \eqref{I:p1:map}, since $P$ decays exponentially, $C-1=O(x^{-1/2})$ near zero, and the estimates of Section~\ref{I:p1:sec:data} starting at $X/4$ give exponentially small tails. In particular the mean condition gives $\kappa-1=O(X^{-2})$ at this update.

Summing the contraction estimate with this initial displacement gives $\|G\|_2+\|G'\|_p=O(X^{-2})$ at the fixed point. Thus $\mathcal N=O(X^{-4})$ in mean by \eqref{I:p1:nonlin}, since $J_D(T-1)$ is $O(X^{-2})$ uniformly. The representation by $N Z_\pm$, the bounds for $D$ and the translated tails give the local rates stated after Proposition~\ref{I:p1:cont}. Indeed $N/\sqrt x$ is analytic in $\sqrt x$ at zero, $G,HG$ have exponent $1/3$ by integration of their derivatives, and the translated terms contain $\xi(x)$ there. On the last quarter use Lemma~\ref{I:p1:translate} and the unit interval bounds on the tail.

For fixed $x$, the density tends to $\rho$ with a common integrable exponential majorant at infinity, by \eqref{I:p1:tailmap}. Hence $D/w^2\to-\pi^2\mu_0 x/3$ by the same splitting and $ (j-1)/w^2\to-\pi^2x^2/6$. Taking the mean in \eqref{I:p1:map}, with domination as above, yields
\[
 \lim_{w\to0}\frac{\kappa-1}{w^2}
 =\frac{\pi^2}{6}(\av{Px^2}-2\mu_0\av{PxC})=-\frac{4\pi^2K_1}{\beta}.
\]
This proves \eqref{I:p1:small}.\hfill$\square$
\begin{research}\label{question-1}
For which positive powers $p$ does the normalized error $(2n)^p E_{2n}(|x|^p)$ satisfy a strict first-omitted-term bound at \emph{every} truncation and every degree $2n>p$? At even $p$ take $|x|^p\log|x|$ in place of the power. The issue is uniformity in both indices, including the small degrees.
\end{research}

\section{Interpolation at arbitrary degrees}\label{I:p1:sec11}\label{I:p1:sec:mix}
The coefficient and the sample at a prescribed degree are two evaluations of the same functional. Clearing the corresponding denominators costs one degree per sample. This gives a bound in terms of the number of data, independent of their positions and of the order of the remainder.

\begin{maintheorem}\label{I:p1:mixed}
Let $j,r\ge0$ be integers and let $I$ be a finite set of positive integers. If $1\le m=|I|+r\le48$, then with $d=\lceil m/2\rceil$ there are distinct $y_s>0$ and weights $w_s>0$ such that
\begin{equation}\label{I:p1:simul}
 \begin{aligned}
 U_j(x_i)&=\sum_{s=1}^d\frac{w_s}{1+y_s/i^2}&& (i\in I),\\
 K_{j+l}&=\sum_{s=1}^d w_s y_s^l&& (0\le l<r).
 \end{aligned}
\end{equation}
No positive measure on $[0,\infty)$ with fewer support points satisfies these equations. For even $m$ the measure with $d$ points is unique.
\end{maintheorem}

\begin{proof}\markpf{p1:mixed}
Put $A_I(t)=\prod_{i\in I}(1+a_it)$ and
\[
               L(p)=\Gamma\big((45t)^j\Pi_{I^c}p\big).
\]
By Lemma~\ref{I:p1:pos} both $L(p^2)$ and $L(tp^2)$ are positive for every nonzero real polynomial of degree below $d$. Indeed the coefficients of $\Pi_{I^c}$ are nonnegative and its constant term is one. The convergence argument following \eqref{I:p1:one} applies also after multiplication by any fixed polynomial.

On this space take the inner product $L(pq)$ and define $T$ by $\langle Tp,q\rangle=L(tpq)$. Then $T>0$ and $T^a1=t^a$ for $0\le a<d$. Thus $1$ is cyclic. Its spectral measure has $d$ distinct positive atoms and integrates every polynomial of degree at most $2d-1$ according to $L$. For powers through $2d-2$ split the exponent between the two arguments of the inner product. The last moment is $\langle Tt^{d-1},t^{d-1}\rangle$.

Multiply the measure by $A_I$ and send $t$ to $y=45t$. Formula \eqref{I:p1:one} gives \eqref{I:p1:simul} since
\[
 \frac{A_I(t)}{1+a_it}\quad(i\in I),\qquad
 (45t)^l A_I(t)\quad(0\le l<r)
\]
have degrees below $m$. These polynomials form a basis up to degree $m-1$, by evaluating at $-1/a_i$ and then dividing by $A_I$. Hence every representing measure, after reversing the change of variable and weight, gives the same Gram matrix of rank $d$. For $m=2d$ it also gives the same operator $T$. On $d$ points the polynomial space is the whole $L^2$ space and $T$ is multiplication by $t$.
\end{proof}

\begin{corollary}\label{I:p1:loew}
Put $f(i^{-2})=U_j(x_i)$ and $f(0)=K_j$. For disjoint increasing lists from this grid, the two kernels
\[
 \frac{f(x)-f(y)}{y-x},\qquad
 \frac{xf(x)-yf(y)}{x-y}
\]
have strictly positive minors through order $24$, for every $j\ge0$.
\end{corollary}
\begin{proof}
For a minor of order $k$ use \eqref{I:p1:simul} on its $2k$ arguments, taking $r=1$ if zero occurs. Each kernel matrix factors as $C_x D C_y^\top$ with $C_z=((1+z_i y_s)^{-1})_{i,s=1}^k$. The diagonal entries of $D$ are respectively $w_s y_s$ and $w_s$. Both Cauchy determinants have the same nonzero sign.
\end{proof}

\subsection{The random set in extrapolation}
The same argument gives a conditional description of the set $\mathcal S$ in \eqref{I:p1:prob}. With $p_\varnothing(0)=0$, let $\Delta_i$ act on functions of finite sets by adjoining $i$ and subtracting the original value. For disjoint finite sets $I,J$ with $J\ne\varnothing$,
\begin{equation}\label{I:p1:gain}
 (-1)^{|J|-1}\prod_{i\in J}\Delta_i\, p_I(0)
 =\beta\Pr(I\subseteq\mathcal S,\ J\cap\mathcal S=\varnothing)>0.
\end{equation}
Indeed the product is inclusion--exclusion applied to \eqref{I:p1:prob}. The event $\mathcal S=I$ already has positive probability.

\begin{theorem}\label{I:p1:conditional}
Prescribe inclusion of a finite set $A$ and exclusion of any disjoint set $D$. On any $m$ other indices, $1\le m\le47$, the conditional law of $\mathcal S$ is a mixture of $\lfloor m/2\rfloor+1$ independent Bernoulli laws with odds $45t/i^2$ at site $i$. The same parameter $t>0$ applies to every site in each component. The number of components is minimal among mixtures of this form.

On arbitrarily many sites the conditional law is positively associated. In particular two distinct unprescribed indicators have strictly positive covariance.
\end{theorem}
\begin{proof}
Write $I$ for the $m$ sites and $R$ for the complement of $A\cup D\cup I$. The conditioning event contains $\{\mathcal S=A\}$. Summing over all finite subsets of $R$ gives probabilities for patterns $J\subseteq I$ proportional to
\[
 \prod_{i\in J}a_i\ L(t^{|J|}),\qquad
 L(p)=\Gamma\left(t^{|A|}p\prod_{i\in R}(1+a_i t)\right).
\]
For $m\le47$ the preceding construction integrates through degree $m$ on $\lfloor m/2\rfloor+1$ points. Multiply its weights by $A_I$ and normalize. Conversely each mixture determines the moments through degree $m$ up to a common factor by considering one pattern of each size. The Gram matrix gives minimality.

For general $m$ write $c_k=L(t^k)$. Lemma~\ref{I:p1:pos} applied to linear polynomials gives $c_kc_{k+2}>c_{k+1}^2$. For two sites this is strict positive covariance. To prove association induct on $m$. The conditional law on the first $m-1$ sites given presence at the last has likelihood ratio proportional to $c_{k+1}/c_k$ against the law given absence, where $k$ is the number present. This ratio increases. By association under absence, conditioning on presence therefore increases the expectation of every increasing function of the first $m-1$ indicators. For two increasing functions of all the indicators, both conditional expectations increase with the last indicator. The covariance decomposition and induction finish the proof.
\end{proof}

\subsection{Growing orders and repeated nodes}
Two features of the moment argument allow larger matrices. Taking a divided difference increases the moment index. At high indices the ray in \eqref{I:p1:measure} dominates the bounded part of the functional even on polynomials of growing degree.

\begin{theorem}\label{I:p1:grow}
There is an absolute $C$ with the following properties.
\begin{enumerate}
\item In Theorem~\ref{I:p1:main} the minors of order $m$ are strictly positive whenever
\[
                       j+|S|-1\ge C\log(2m)
\]
for the matrix $([S]U_{j+u+v})_{u,v\ge0}$. Theorem~\ref{I:p1:mixed} holds for any number $m$ of data if $j\ge C\log(2m)$. The mixture statement in Theorem~\ref{I:p1:conditional} holds for any $m$ if $|A|\ge C\log(2m)$.
\item Allow $S$ to be a list of $r+1$ real nodes $x$ in $[-1/512^2,0]$, including repetitions, using $U_0(x)=f(45x)$ and the same recursion. Every minor of order $m$, and every mixed derivative of the minor in the nodes, is strictly positive if
\[
                 m\le24\qquad\text{or}\qquad j+r\ge C\log(2m).
\]
The second alternative holds throughout $[-1/100,0]$. At zero use one-sided derivatives.
\end{enumerate}
\end{theorem}

\begin{proof}\markpf{p1:grow}
\emph{Growth of the order.}
For $B>1$ sufficiently large the measure $\dd\nu/\Pi$ on $[B,\infty)$ dominates $e^{-c\sqrt t}\dd t$ for some $c$, by \eqref{I:p1:density}. We use
\begin{equation}\label{I:p1:polyprice}
 \max_{|z|\le1}|P(z)|^2\le (2m)^{C_0}
          \int_B^\infty |P(t)|^2 e^{-c\sqrt t}\dd t,\qquad \deg P<m .
\end{equation}
Take $X=2m+2B$ and $T(\zeta)=B+(X^2-B)(2-\zeta-\zeta^{-1})/4$. The inverse image $\xi$ of $z$ inside the disc satisfies $1-|\xi|\asymp 1/X$ and $|\arg\xi|=O(1/X)$ by the quadratic formula. Apply the submean inequality to the logarithm of the modulus of $\zeta^{m-1}P(T(\zeta))$ at $\xi$. With $\omega$ the image of Poisson measure this gives
\[
  \log |P(z)|^2\le \int\log|P|^2\dd\omega+O(1).
\]
The folded angular density on $(0,\pi)$ is bounded by $CX/(1+X^2\theta^2)$. Thus $\int\sqrt t\,\dd\omega=O(\log X)$ since $\sqrt t\le C(1+X\theta)$. Also $\int\log^+(\dd\omega/\dd t)\dd\omega=O(1)$ by dividing the angular bound by $(X^2-B)\sin\theta/2$ and integrating at the two endpoints. Jensen's inequality applied to $|P|^2e^{-c\sqrt t}\dd t/\dd\omega$ gives \eqref{I:p1:polyprice}.

In $\Gamma(t^h P^2)$ the part off the ray costs at most a constant times the left side of \eqref{I:p1:polyprice}, whereas the ray gives at least $B^h$ times the integral. Thus the form is positive for $h\ge C\log(2m)$ and $0\ne P$ real of degree below $m$. Use \eqref{I:p1:one} and the proofs of Theorems~\ref{I:p1:mixed} and \ref{I:p1:conditional} to obtain (1).

\emph{Real nodes.}
Write $\alpha_i=-45x_i$. Apart from powers of $45$ the requisite quadratic forms are
\begin{equation}\label{I:p1:multiform}
                 \Lambda(t^h P^2/A),\qquad
 A(t)=\prod_{i=1}^l(1+\alpha_i t),\quad l\le h+1 .
\end{equation}
Initially $h=j+r$ and $l=r+1$. For $\alpha_i\le.45$ pair all but one denominator with powers of $t$. Each paired factor has modulus at most $1/.55$ on the unit disc and is at least $2$ on $[B,\infty)$ for $B\ge 20$. Bare powers give the same comparison. Absorb the one remaining denominator by increasing $c$ in \eqref{I:p1:polyprice}. This proves positivity when $h\ge C\log(2m)$.

For $m\le24$ take $\alpha_i\le45/512^2$ and normalize the coefficient vector of $P$ to have norm one. If $h\ge104$ reserve $104$ powers and up to $105$ denominators. The product of these denominators is bounded above by $\Pi$ on the ray, by comparison factor by factor. The integral of $t^{104}P^2\dd\nu/\Pi$ above $1.01$ exceeds $.96$ by the proof of Lemma~\ref{I:p1:pos}, since the omitted part costs at most $24(1.01)^{150}\cdot.0002$. Each extra power, bare or paired, gains a factor greater than one there compared with its maximum modulus on the circle. The cost on the circle for the reserved factors is at most $.0002(1-45/512^2)^{-105}$ by the circular mean of $|P|^2$.

If $h<104$ then $\sum\alpha_i<.018$. Let $Q$ be the degree-$76$ truncation of $\Pi/A$. Its coefficients lie between zero and $e_k$ and its constant term is one. Indeed on successive division by $1+\alpha_i t$ each coefficient through $77$ decreases by at most $\alpha_i e_{k-1}$, and $e_k/e_{k-1}>.018$ there. We have $AQ\le\Pi$ coefficientwise. At index $77$ this is the sign just proved. Through index $180$, the largest possible degree, use
\[
 \frac{[t^k]AQ}{e_k}
 \le\sum_{v\ge k-76}\frac{1}{v!}
        \left(\frac{.018(2k+1)2k}{45\pi^2}\right)^v .
\]
At $k=78$, $79\le k\le90$ and $91\le k\le180$ the bases are bounded by $1,1.33,5.3$ and the sums start at least at $2,3,15$, respectively. All three tails are below one. Thus on the ray replacement by $\Gamma(t^hP^2Q)$ can only lower the integral. On $|t|\le1$ the discrepancy in the multiplier $\Pi/A-Q$ is at most $(1-.018)^{-1}\sum_{k\ge77}e_k<3\cdot10^{-70}$. The circle and the six evaluations in \eqref{I:p1:functional} therefore cost less than $10^{-65}$, and the terms at zero agree. Lemma~\ref{I:p1:pos} gives \eqref{I:p1:multiform} with strict positive sign.

\emph{Derivatives of minors.}
Expand a determinant under $\Lambda^{\otimes m}$ and symmetrize. Apart from positive constants the integrand is the squared Vandermonde times the two Schur polynomials for the chosen row and column indices and the product of $t^{j+r}/A(t)$ over the variables. Each differentiation of a denominator in $x_i$ introduces a positive constant and another $t/(1+\alpha_i t)$. Expand the Schur polynomials into monomials with nonnegative coefficients and apply the product rule. Every resulting term evaluates the squared Vandermonde by a tensor product of the positive forms \eqref{I:p1:multiform}, since each added denominator comes with another power. The Vandermonde has degree $m-1$ in each variable. This proves strict positivity. All differentiations follow from the finite moments on the ray and the uniform separation of the poles from the circle.
\end{proof}

\begin{corollary}\label{I:p1:jets}
Theorem~\ref{I:p1:mixed} also holds for any $m\le48$ data on $[-1/512^2,0]$, counting values and successive derivatives at a point with multiplicity. The interpolating function is $\sum_s w_s/(1-xy_s)$.
\end{corollary}
\begin{proof}
Use \eqref{I:p1:multiform} with $h=j,j+1$ and one denominator per nonzero node counted with multiplicity. For polynomials of degree below $24$ the argument there needs only $l\le104$ at low shifts or $l\le105$ for the reserved factors. Compression as in Theorem~\ref{I:p1:mixed} applies. The polynomials after clearing denominators form a basis by uniqueness of partial fractions at the distinct poles, with the polynomial part supplied by the data at zero.
\end{proof}
\begin{research}\label{question-2}
In the even case $m=2d$ of Theorem~\ref{I:p1:mixed}, suppose $j,d\to\infty$ with $d/j\to\rho>0$ and all $2d$ data are initial coefficients. What is the limiting distribution of $y_s/j^2$ under equal counting weights? How does it change when a positive fraction of the coefficients is replaced by samples at degrees proportional to $j$?
\end{research}

\section{The first 252 degrees and the digits of the constant}\label{I:p2:sec1}
The first $252$ degrees serve two purposes. Clearing the denominators gives a finite moment problem. Choosing the residues of a rational function as weights gives an enclosure for $\beta$.

\begin{maintheorem}\label{I:p2:positive}
For $1\le i\le252$ there are common $w_j,t_j>0$ such that
\[
                   B_i=\sum_{j=1}^{126}\frac{w_j}{1+t_j/i^2}.
\]
Put
\[
          r_-=1.210409937\cdot2^{-1572},\qquad
          r_+=1.210409947\cdot2^{-1572}.
\]
The minimum support size is $126$ and the measure of that size is unique, even after arbitrary real changes of modulus at most $r_-$ in each value. Changing $B_i$ by $(-1)^{i-1}r_+$ precludes every positive representing measure on $[0,\infty)$.
\end{maintheorem}

\begin{maintheorem}\label{I:p2:number}
The first $370$ digits after the decimal point of $\beta$, in order, are
\begin{center}\normalfont\small\ttfamily
28016 94990 23869 13303 64364 91230 67200 00424 82139 81236\\
13931 24253 96783 92299 24725 72659 50500 92938 22826 32468\\
86012 40544 35225 77564 96617 91574 22530 96175 60330 32192\\
97392 47556 41303 91103 17377 98761 29334 93681 26731 55172\\
31780 89703 12346 94585 40396 93754 59913 81712 93438 39509\\
04841 63815 28327 68099 97869 85678 72180 71255 11549 81226\\
25790 30859 04169 86216 85433 46350 27944 12366 56532 23375\\
55940 91550 51438 17094
\end{center}
\end{maintheorem}
Theorem~\ref{I:p2:positive} uses only polynomial inequalities and integer arithmetic. Theorem~\ref{I:p2:number} also uses the analytic continuation in Proposition~\ref{I:p1:cont} and the estimate in Lemma~\ref{I:p2:jump}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\draw[ax] (-3,0)--(2.6,0);
\draw[ink,thick] (0,0) circle (1.35);
\draw[sea,line width=1.2pt,->] (.075,.065)--(1.345,.065);
\draw[sea,line width=1.2pt,->] (1.345,-.065)--(.075,-.065);
\foreach \x in {-2.55,-1.69,-1.22,-.945,-.745,-.603,-.497,-.418,-.355,-.306,-.266,-.233,-.206,-.184,-.165}
 \fill[rust] (\x,0) circle (1pt);
\draw[<-,rust] (-1.69,.035)--(-2.06,.43)node[above]{$-\tfrac1{36}$};
\draw[<-,rust] (-1.22,-.035)--(-1.74,-.82)node[below]{$-\tfrac1{49}$};
\node[ink,above] at(0,1.34){$|\zeta|=1/T$};
\node[sea] at(.7,.39){cut};
\draw[->,ink,thick] (2.25,.7)--(4.4,.7)node[midway,above]{$t=1/\zeta$};
\begin{scope}[shift={(7.6,0)}]
\draw[ax] (-3,0)--(3.15,0);
\draw[ink,thick] (0,0) circle (1.35);
\draw[sea,line width=1.2pt,->] (1.35,0)--(3.15,0);
\foreach \j in {1,...,9}\fill[rust] (-.0302*\j*\j,0) circle(1.1pt);
\draw[<-,rust] (-1.48,.035)--(-1.94,.40)node[above]{$-49$};
\draw[<-,rust] (-1.087,-.045)--(-.64,-.72)node[below]{$-36$};
\node[ink,above] at(0,1.34){$|t|=T$};
\node[sea,above] at(2.17,.05){$[T,\infty)$};
\end{scope}
\end{tikzpicture}
\caption{Inversion sends the sample points to the poles of the residual. The circle separates the first six indices from all later ones. The integral uses the values of the rational residual on the circle and the outgoing ray. The dots represent selected indices and $T=(42/(2\pi))^2$.}\label{I:p2:f:inv}
\end{figure}
\section{Positive interpolation on the finite grid}\label{I:p2:sec2}
Fix $N=252$. The integer $H_i$ in \texttt{values252.txt} satisfies
\begin{equation}\label{I:p2:heights}
                     |2^{-1700}H_i-B_i|<2^{-1600}.
\end{equation}
For each $i$, \texttt{extrema.cpp} proposes an even polynomial $p$ of degree at most $2i$ and $i$ interior nodes on $[0,1]$. The coefficients and nodes are multiples of $2^{-1700}$. Put $v(x)=p(x)-x$ and include both endpoints, indexing from zero. The verifier \texttt{verify252.py} tests by Horner evaluation that $2i(-1)^j v(x_j)$ differs from $2^{-1700}H_i$ by less than $2^{-1610}$ before allowing for rounding. At the ends of disjoint brackets $x_j\pm2^{-1590}$ about the interior nodes it checks opposite signs of $v'$ with computed magnitudes between $2^{-1660}$ and $2^{-1200}$. Each multiplication discards less than $2^{-1700}$, so the error before scaling is at most $(i+1)2^{-1700}$.

Descartes' rule gives at most $i$ positive zeros of $v'$. Every bracket therefore contains a single stationary point. Put $M=\|v\|_{\infty,[0,1]}$. By evenness $\|p\|_{\infty,[-1,1]}\le M+1$, so Markov's inequality twice gives $\|v''\|_\infty\le(2i)^4(M+1)$. Expanding about the stationary point bounds the change to the trial node by $(2i)^4(M+1)2^{-3181}$. Thus $M\le1+2^{-3145}(M+1)$, giving $M<2$ and a change below $2^{-3142}$. The norm bound and alternation in $x^2$ prove \eqref{I:p2:heights}.

\begin{proof}[Proof of Theorem~\ref{I:p2:positive}]\markpf{p2:positive}
For data $f_i$ define a functional on polynomials of degree below $N$ by
\[
 \LL(Q)=\sum_{i=1}^N a_i f_i Q(-i^2),\qquad
 a_i=2(-1)^{i-1}\binom{2N}{N-i}\bigg/\binom{2N}N .
\]
Partial fractions show that if $\lambda$ represents the data then $\LL(Q)=\int Q(t)\dd\lambda(t)/\prod_{i=1}^N(1+t/i^2)$. The converse follows by testing on the numerator of each fraction.

For $s=0,1$ and $\deg p<126$, the least possible $\LL(t^s p^2)$ over the box of radius $r$ about the dyadic data is
\[
        \sum_i \left(a_i 2^{-1700}H_i-(-1)^s r |a_i|\right)(-i^2)^s p(-i^2)^2 .
\]
Both forms have $126$ positive pivots for $r=r_-+2^{-1600}$ rounded up to the mesh $2^{-1700}$. For $s=1$, $r=r_+-2^{-1600}$ rounded down to that mesh, the first $125$ pivots are positive and the last negative. The verifier clears the common positive scale and divides row and column $j$ by $2^{\lceil b_j/2\rceil}$, with $b_j$ the bit length of the diagonal entry before scaling. It encloses the Schur complements on the mesh $2^{-1936}$, taking all endpoint products and dividing outwards at each positive pivot. The alternating change in the theorem gives a shifted form bounded above by the last tested form by \eqref{I:p2:heights}.

Apply the compression argument of Theorem~\ref{I:p1:mixed} to $\LL$ with $d=126$. Its spectral measure integrates through degree $251$. Multiplication by $\prod_{i=1}^{252}(1+t/i^2)$ gives the unique representing measure of minimal size $126$.
\end{proof}

\begin{corollary}\label{I:p2:minor}
For the data $f(i^{-2})=B_i$ in Theorem~\ref{I:p2:positive}, including all the perturbations of radius $r_-$, consider
\[
 L(x,y)=\frac{f(x)-f(y)}{y-x},\qquad
 M(x,y)=\frac{xf(x)-yf(y)}{x-y}.
\]
For either kernel every square minor with disjoint row and column lists, each in increasing order, is strictly positive through order $126$. The two lists may interlace.
\end{corollary}
\begin{proof}\markpf{p2:minor}
Use the factorization of Corollary~\ref{I:p1:loew} with $126$ columns. For each choice of $k$ atoms the two $k$-row Cauchy determinants have the same strict sign, so every term of Cauchy--Binet is positive.
\end{proof}

\section{A uniform estimate on the cut}\label{I:p2:sec3}
Let $b$ be the continued height of Theorem~\ref{I:p1:disc} and Proposition~\ref{I:p1:cont}. It is holomorphic in the upper half-disc $|w|<1/42$, continuous on its closure, and satisfies
\[
 |b|<1,\quad b(-\bar w)=\overline{b(w)},\quad b(0)=\beta,\qquad
 b(\mathrm i/(2\pi n))=B_n\quad(n\ge7).
\]
The asymptotic formula in \eqref{I:p1:jump} gives a leading term proportional to $Le^{-L}$. Extrapolation uses the whole ray $L\ge42$.

\begin{lemma}\label{I:p2:jump}
For every $L\ge42$,
\[
                 |\Ima b(1/L)|\le 15000 L^2 e^{-L}.
\]
\end{lemma}
\begin{proof}\markpf{p2:jump}
Use the notation of Section~\ref{I:p1:sec5} at $w=1/L$. Put
\[
 q=e^{-L},\quad \alpha=\frac{\Ima b}{\Rea b},\quad
 g=\frac L\pi\Rea(1/b)\sin\frac{\pi x}L,\quad
 K=\frac L\pi\Rea(1/b)\cos\frac{\pi x}L .
\]
By \eqref{I:p1:small},
$|\alpha|<.0008$, $\Rea b<.282$ and $3.54<\Rea(1/b)<3.61$.
Write $F=r+\mathrm i s$ for the periodized density, $Y+\mathrm i V=x+H_L F$ for its conjugate plus $x$, with $H_L$ the periodic Hilbert transform. Thus $V=H_Ls$ and $H_L(g^2)=-gK$.

On $0<x\le L/2$ write the imaginary equation as $As+C V+D\alpha=W$ by taking divided differences from zero. The coefficients chosen below satisfy
\begin{equation}\label{I:p2:projection}
 D>0,\qquad |gC|\le20LD,\qquad
     |W/q-8g^2A|\le 50000L^2D .
\end{equation}
For the positive weight $\omega$ of Lemma~\ref{I:p1:circle}, applied first to $s$ and then to $g^2$,
\[
 \alpha\int D\omega=\int W\omega,\qquad
        \int g^2 A\omega=\int gK C\omega ,
 \qquad \int=\int_0^{L/2}.
\]
The second identity removes the term $8g^2A$ even where $D$ is exponentially small. Since $|K|\le1.16L$, these identities give
\[
 |\Ima b|\le .282q L^2(50000+8\cdot1.16\cdot20)<15000q L^2 .
\]

\emph{The interval $0<x\le5$.}
Use the segment from zero to $(s,V,\alpha)$ in \eqref{I:p1:first}. Take $A,C,D$ to be the mean partial derivatives of the imaginary residual and $W$ minus its value at zero. The leading complex residual is
\[
   \sinh(Y+\mathrm i V)\sin(r+\mathrm i s)-g(1-\mathrm i\alpha).
\]
Here $Y<6.2$, $g<19$ and $|s|,|V|\le.10$. The perturbation and its $s,V$ derivatives have modulus at most $10^7 qg+10^{13}q^2(g+g^2)$. The bound on the perturbation holds also on discs of radius $10^{-4}$ in $\alpha$ about the segment, since $|1-\mathrm i\alpha|<1.001$ there in the small inverse estimates of \eqref{I:p1:first}. Cauchy's inequality gives $D\ge g/2$. Thus $|A|,|C|\le400$ and $|W|\le2\cdot10^7qg$, which imply \eqref{I:p2:projection}.

\emph{The interval $4.95\le x\le L/2$.}
Set $a=g e^{-Y}$, $c=g e^{Y-L}$ and $l=1-\mathrm i\alpha$. By \eqref{I:p1:outer}, $a<.15$, $c\le1.16L e^{3.6-L/2}<2\cdot10^{-6}$ and $ac=qg^2$. Also $g>17$ by the sine formula. The residual is
\[
 s-\Ima\mathcal S(lae^{-\mathrm i V},lce^{\mathrm i V};lg)
\]
with the sum of the small inverse branches from Section~\ref{I:p1:sec5}. Thus $A=1$. For $|z|<.20$, $|v|<.04$, $|G|>14$ the sum $\mathcal S(z,v;G)$ is bounded by $.7$. On the axes it equals $\arcsin(2z/(1-z^2/G^2))$ and the corresponding expression in $v$. After both are subtracted, the mixed terms have sum of modulus at most
\[
                  \frac{.7|zv|}{(.20-|z|)(.04-|v|)}
\]
by Cauchy's coefficient estimates.

Vary $\alpha$ first with $V=0$, then vary $V$ at fixed $\alpha$. On complex discs of radius $.05$ about either segment, $|z|<.158$, $|v|<.000003$, $|zv|<1.11ac$ and $|G|>14$. Hence the mixed sum has modulus at most $600ac$ and its derivative at most $12000ac$. The axes contribute to $D$ the mean real parts of
\[
 \frac{R}{\sqrt{1-l^2R^2}},\qquad
 R=\frac{2a}{1-e^{-2Y}}\quad\text{or}\quad
 R=\frac{2c}{1-e^{2Y-2L}}.
\]
Each real part exceeds $.9R$ since $R<.31$. The two axis derivatives in $V$ have total modulus at most $3(a+c)$ by the same arcsine formula. Thus $D\ge a+c$ and $|C|\le4(a+c)$. At $V=\alpha=0$, \eqref{I:p1:far} gives
\[
 |W/q-8g^2|\le g^2(4/\sinh^2Y+10^4 c)
           \le36a^2+10^4(1.16L)^2 c.
\]
This proves \eqref{I:p2:projection} on the second interval.

Join the equations by the smooth convex combination on $[4.95,5]$ in Section~\ref{I:p1:sec5}. Both have $A>0$ there. In the first interval $C>0$, and $(A,C)/\sqrt x$ has a H\"older limit with signs $(-,+)$ by the zero trial in that section. In the second $A=1$, and interchange of the two axes gives $C=0$ at $L/2$, since $a=c$ and $V=0$. Thus the argument $\vartheta$ of $A+\mathrm i C$ is H\"older continuous with $\pi/2<\vartheta(0)<\pi$ and $\vartheta(L/2)=0$. At zero $D,W=O(x)$ and $\omega=O(x^{2\vartheta(0)/\pi-5/2})$. Both projections are integrable there, including the terms $g^2A\omega$ and $gKC\omega$.
\end{proof}

\section{The interval calculation}\label{I:p2:sec4}
\begin{proof}[Proof of Theorem~\ref{I:p2:number}]\markpf{p2:number}
With $b$ as in Lemma~\ref{I:p2:jump} and the inversion of Figure~\ref{I:p2:f:inv}, put $T=(42/(2\pi))^2\in(44,45)$ and $f((2\pi w)^2)=b(w)$ using the upper half-disc. For $k_i(t)=(1+t/i^2)^{-1}$, Cauchy's formula gives $\Lambda(1)=\beta$ and $\Lambda(k_i)=B_i$ for $i\ge7$, where
\begin{align*}
 \Lambda(h)&=\frac{1}{2\pi\mathrm i}\int_{|\zeta|=1/T} f(\zeta)h(1/\zeta)\frac{\dd\zeta}{\zeta}\\
 &\qquad +\frac2\pi\int_{42}^\infty h\bigl((L/(2\pi))^2\bigr)\Ima b(1/L)\frac{\dd L}{L}.
\end{align*}
Indeed the two sides of the slit are conjugate, the small circle disappears at each negative argument, and the jump bound permits passage to zero. For $i\le6$ we have $|B_i-\Lambda(k_i)|<20$ by $B_i\le2i$, $|k_i|\le4.5$ on the circle and the same bound.

Use the rational function
\[
 R(t)=\prod_{j=1}^N\frac{t-u_j/1000}{t+j^2}
       =1-\sum_{i=1}^N A_i k_i(t),\qquad
 A_i=\frac{2(-1)^{N-i}\prod_j(1000i^2+u_j)}
               {1000^N(N-i)!(N+i)!}.
\]
The integers $u_j$ are in \texttt{zeros.txt}. Putting $115$ zeros at the origin reduces the bound on the circle. The other $137$ approximately equalize the successive maxima of $Le^{-L}|R((L/(2\pi))^2)|$ on $L\ge42$. The error bound uses only the prescribed integers.

The centre is $S=2^{-1700}\sum A_i H_i$. By \eqref{I:p2:heights} and the two integrals, $|\beta-S|$ is at most the sum of the four left sides below. In the last integral use $2|\Ima b(1/L)|/(\pi L)\le10^4 L e^{-L}$ by Lemma~\ref{I:p2:jump}.
\begin{align*}
 2^{-1600}\sum |A_i|&<10^{-390},\qquad 20\sum_{i\le6}|A_i|<10^{-383},\\
 \prod_{j=1}^N\frac{45+u_j/1000}{\dist(j^2,[44,45])}&<10^{-372},\\
 10^4\int_{42}^\infty Le^{-L}|R((L/(2\pi))^2)|\dd L&<10^{-371}.
\end{align*}
For the last line use intervals of length $1/4$ to $1100$. Enclose $t$ using $3.14159<\pi<3.14160$, rounding outwards to thousandths. Bound each numerator by its larger endpoint modulus, each denominator from below at the left, and $e^{-j/4}$ by $(779/1000)^j$. Round each integral bound up to the mesh $10^{-410}$. Beyond $1100$ all roots lie below $t$, so $|R|\le1$ and the last integral there is bounded by $10^4\cdot1101 e^{-1100}$. With these rational upper bounds, \texttt{verify252.py} gives a sum $\delta<7\cdot10^{-372}$. The integers $\lfloor10^{370}(S-\delta)\rfloor$ and $\lfloor10^{370}(S+\delta)\rfloor$ both equal the integer in Theorem~\ref{I:p2:number}.
\end{proof}

\section{Recovery from noisy degrees}\label{I:p2:sec5}\label{I:p2:stable}
Theorem~\ref{I:p1:transition} describes polynomial interpolation. Different linear combinations of the same $m$ values recover more than $m$ coefficients to exponentially small relative error.

\begin{maintheorem}\label{I:p2:noisy}
Put
\[
 L=4\log(1+\sqrt2),\quad M=\operatorname{arcosh}(19+12\sqrt3),
 \quad \theta_*=\pi/\sqrt8 .
\]
Suppose $|\widetilde B_i-B_i|\le e^{-Mm}$ for $1\le i\le m$. There are real weights independent of the data for which, uniformly for $0\le j\le\theta_*m$,
\begin{equation}\label{I:p2:allrates}
 \left|1-\frac1{K_j}\sum_{i=1}^m a_{i,j}^{(m)}\widetilde B_i\right|
        \le C m^C e^{-m E(j/m)}.
\end{equation}
Here $E(0)=L$, $E(\theta_*)=0$ and $E$ is strictly decreasing. For $0<\theta<\theta_*$ put
\[
 E(\theta)=2\operatorname{artanh}\frac{\sqrt{x^2-b^2}}{x\sqrt{1+b^2}}
                +2\theta\log\frac{\theta}{\pi x},
 \qquad b=1/\sqrt8,
\]
where $x>b$ is the unique solution of
\[
          \theta=x\left(3\arcsin\frac b x
                   -\arcsin\sqrt{\frac{1+b^2}{1+x^2}}\right).
\] For every fixed $j$ the absolute error is $O_j(m^{C_j}e^{-Lm})$.
\end{maintheorem}

In particular each fixed coefficient, including $\beta$, is recovered to $(L/\log2)m-O_j(\log m)$ bits of absolute accuracy from $(M/\log2)m$ bits per degree. At $j=m$ the estimate gives $E(1)/\log2=0.01729\ldots$ bits of relative accuracy per degree in the limit.

\begin{proof}\markpf{p2:noisy}
Put $b=1/\sqrt8$ and $h(r)=3r+1-\sqrt{1+r^2}$ on $[0,b]$. Since $h(0)=0$, $h(b)=1$, we can mix the arcsine probability measures on $[0,r^2]$ against $\dd h(r)$. Denote the resulting probability by $\rho$. Let $v_i$ be its quantiles of orders $(i-1/2)/m$ and put
\[
 R_m(z)=\prod_{i=1}^m\frac{z-m^2v_i}{z+i^2},
 \quad U(v)=\int\log|v-t|\dd\rho(t)-\int_0^1\log|v+y^2|\dd y .
\]

\smallskip\noindent\emph{The two sides of the origin.}
The mean of $\log|v-t|$ for the arcsine law on $[0,r^2]$ is $2\log(r/2)$ on the interval. At $v=x^2>r^2$ add $2\operatorname{arcosh}(x/r)$, and at $v=-x^2<0$ add $2\operatorname{arsinh}(x/r)$. These identities follow by substituting $t=r^2\sin^2\theta$ and integrating the derivative off the interval. Thus integration by parts gives
\[
 U(0)=2+2\int_0^b\log(r/2)\dd h(r)
      =2\log\frac b{1+\sqrt{1+b^2}}=-L .
\]
For $x>0$ the derivative with respect to $x$ of $U(x^2)$ is
\[
 2\int_0^{\min(b,x)}\frac{h'(r)\dd r}{\sqrt{x^2-r^2}}
             -2\arctan(1/x)\le 2\pi.
\]
Extending the integral to $x$ gives equality, since
$\int_0^x r\dd r/(\sqrt{1+r^2}\sqrt{x^2-r^2})=\arctan x$.

On $0<y<1$ put $H(y)=U(-y^2)+L$. Then
\begin{align*}
 H'(y)/2&=\int_0^b\frac{\dd h(r)}{\sqrt{r^2+y^2}}-\operatorname{artanh} y\\
 &=3\operatorname{arsinh}(b/y)-
          \operatorname{artanh}\sqrt{\frac{b^2+y^2}{1+b^2}},\\
 H(y)-yH'(y)&=2\operatorname{artanh}
                \frac{y\sqrt{1+b^2}}{\sqrt{b^2+y^2}} .
\end{align*}
The last identity follows by differentiation and the value at zero. The first line decreases from $+\infty$ to $-\infty$. Taking the hyperbolic cosine of the equality of the two terms in the second line and squaring gives $(4v^2+7v+1)(8v^2-4v-1)=0$ for $v=y^2$. Thus $v=(1+\sqrt3)/4$ at the maximum, where $\cosh H=(1+17v)/(1-v)=19+12\sqrt3$.

\smallskip\noindent\emph{From the potential to a rational function.}
On bounded real intervals the logarithm of the scaled numerator $\prod(v-v_i)$ in absolute value is at most $m\int\log|v-t|\dd\rho(t)+O(\log m)$. For the scaled denominator the corresponding two-sided estimate holds for $v\ge0$ and for its derivative at the poles. Indeed both empirical counts differ from the model counts by at most two on every interval. Truncate the logarithm below at $-6\log m$. Its variation is $O(\log m)$, and the cost in either integral after multiplication by $m$ is bounded, since an interval of length $s<1/2$ has mass $O(\sqrt s\log(2/s))$. For $\rho$ integrate $\min(1,C\sqrt s/r)$ against $\dd h$. The poles have spacing at least $m^{-2}$, so at a pole we need only remove its own truncated term.

Write $\lesssim$ for an upper bound up to a factor $C m^C$ independent of $j$. We obtain
\[
 |R_m(z)|e^{-2\pi\sqrt z}\lesssim e^{-Lm}\quad(z\ge0),
 \qquad |\operatorname{Res}_{z=-i^2}R_m|\lesssim e^{(M-L)m}.
\]
For $z\ge m^2$ use $|R_m|\le1$. On every fixed circle $|z|=a^2$ with nonintegral $a>0$, $|R_m|\lesssim e^{-Lm}$. Indeed bound the numerator at $-a^2$ and the denominator below by its value at zero times $\prod_{i=1}^m|1-a^2/i^2|$, bounded away from zero. The extra potential costs $2m\int_0^b\operatorname{arsinh}(a/(mr))\dd h(r)=O_a(\log m)$.

\smallskip\noindent\emph{Extracting a block of coefficients.}
Write $q(v)=2\pi\sqrt v$. We have proved $q(v)-U(v)\ge L$, with equality on $[0,b^2]$. For $w>b^2$,
\[
 wU'(w)=\int\frac{t}{w-t}\dd\rho(t)+\int_0^1\frac{y^2}{w+y^2}\dd y .
\]
This decreases from $b^2 q'(b^2)=\theta_*$ to zero, by the derivative formula above. Put $w=x^2$ and $\theta=wU'(w)$. Substitution of $\sqrt{x^2-r^2}$ in the derivative integral gives the equation for $x$ in the theorem. Also
\[
 U(w)+L-2\theta=2\operatorname{artanh}\frac{\sqrt{x^2-b^2}}{x\sqrt{1+b^2}},
\]
since both sides vanish at $x=b$ and have derivative $2\sqrt{1+b^2}/((1+x^2)\sqrt{x^2-b^2})$ in $x$. Thus
\[
 E(\theta)=L+2\theta(\log(\theta/\pi)-1)+U(w)-\theta\log w.
\]
With $s=(\theta/\pi)^2$ we get $E'(\theta)=\log(s/w)<0$. The values at the endpoints follow by taking limits, since $w\asymp1/\theta$ near zero. In particular $E(j/m)=L+O_j(m^{-1}\log m)$ for fixed $j$.

Put $v=z/m^2$ and define
\[
 G(u)=\prod_{i=1}^m\frac{1+(i/m)^2u}{1-v_i u},
 \qquad Q_j(v)=[u^j]\frac{G(u)}{1-vu}.
\]
The polynomial part of $z^j/R_m(z)$ at infinity is $m^{2j}Q_j(v)$. Define the weights by
\[
 z^j-m^{2j}R_m(z)Q_j(v)=\sum_{i=1}^m\frac{a_{i,j}^{(m)}}{1+z/i^2}.
\]
At $v=-(i/m)^2$ the factor $1-vu$ cancels. All remaining factors have nonnegative Taylor coefficients. Hence both at these poles and for $|v|\le w$,
\[
                  |Q_j(v)|\le w^jG(1/w)\lesssim w^j e^{-mU(w)}.
\]
At $j=0$ take $w=\infty$ and the bound one. At $j/m=\theta_*$ take $w=b^2$. The last inequality follows from the count estimate, since the last quantile is separated from $b^2$ by an inverse power of $m$. For unbounded $w$ use the logarithms of the factors of $G(1/w)$ directly. For $v>w$ summing the full series gives $0\le R_m(z)Q_j(v)\le v^j$.

Apply $\Lambda$ in \eqref{I:p1:measure} at $z=45t$. Divide the error by $m^{2j}$. The bound on fixed circles controls the contour, both evaluations at zero by Cauchy's formula and the six corrections $a_{i,j}^{(m)}\eta_i/m^{2j}$ by taking residues between consecutive circles with radii $(i\pm1/2)^2$. The residue bound at all poles absorbs rounding. Together these terms cost at most a polynomial in $m$ times
\[
                         e^{-Lm}w^j e^{-mU(w)}.
\]
By \eqref{I:p1:density} the same bound holds on the ray up to $v=w$ with weight $e^{-mq(v)}$, using $|R_m|\le1$ for $v\ge1$. Beyond $w$ integrate $v^je^{-mq(v)}$ in $\sqrt z$. This costs $\lesssim w^j e^{-mq(w)}$ since $w\ge s$, $w=O(m)$ for $j>0$ and the logarithmic derivative in $\sqrt z$ is bounded above by $-\pi$ beyond $2m\sqrt w$. Finally $q(w)-U(w)\ge L$ and by Theorem~\ref{I:p1:asym} and Stirling's formula
\[
                 \log(K_j/m^{2j})=2m\theta(\log(\theta/\pi)-1)+O(\log m),
\]
with the term at zero interpreted by continuity. This gives \eqref{I:p2:allrates}.
\end{proof}

\section{A single measure for all degrees}\label{I:p2:sec6}
The positive formula at $252$ degrees concerns a single prefix. To pass to the infinite sequence it suffices to have arbitrarily long prefixes, even with unrelated representing measures. The compactness argument below also allows singular moment matrices.

\begin{theorem}\label{I:p2:equivalent}
The following conditions are equivalent.
\begin{enumerate}
\item For arbitrarily large $N$ a positive measure on $[0,\infty)$ represents $B_i$ by $\int (1+y/i^2)^{-1}\dd\lambda(y)$ for $1\le i\le N$.
\item One such measure represents every $B_i$.
\item The numbers $h_j$ of \eqref{I:p1:functional} are Stieltjes moments.
\item The entire law of $\mathcal S$ is a mixture over $0\le t<\infty$ of independent indicators with odds $a_i t$.
\item The function $y\mapsto\Psi(iy)$ of Theorem~\ref{I:p1:fourier} is positive definite on the real line.
\item For arbitrarily large even $N=2d$, the two forms $\LL(p^2)$ and $\LL(tp^2)$ of Section~\ref{I:p2:sec2} for the first $N$ unperturbed data are positive semidefinite on polynomials of degree below $d$.
\end{enumerate}
Under these conditions the measure in (2) is unique, has mass $\beta$ and has moments $K_j$. The order restriction in Theorem~\ref{I:p1:main} then disappears.
\end{theorem}
\begin{proof}
Partial fractions give (6) from (1), restricting to even prefixes. Conversely, add to each of the first $2d$ samples in (6) the corresponding transform of $e^{-y}\dd y$ multiplied by $1/d$. The two forms become positive definite. Compression of multiplication by $t$ as in Section~\ref{I:p2:sec2} gives positive representing measures for these perturbed prefixes.

For either construction put $\dd\sigma_N=(1+y)^{-1}\dd\lambda_N$. These measures have masses tending to $B_1$, so a subsequence converges weakly on $[0,\infty]$ to $\sigma$. For each fixed $i$ continuity on this compactification gives
\[
 B_i=\int_{[0,\infty)}\frac{1+y}{1+y/i^2}\dd\sigma(y)
        +i^2\sigma(\{\infty\}).
\]
Thus $0\le\sigma(\{\infty\})\le B_i/i^2\to0$. Taking $\dd\lambda=(1+y)\dd\sigma$ proves (2), and monotone convergence gives $\lambda([0,\infty))=\lim_i B_i=\beta$.

For fixed $j<N$, the partial fractions in \eqref{I:p1:momfinite} for general $N$ give
\[
  \Gamma\big(t^j\Pi/\Pi_N\big)
      =\int_0^\infty\frac{(y/45)^j}{\Pi_N(y/45)}\dd\lambda(y).
\]
On the left use normal convergence on compact sets and domination on the ray as in \eqref{I:p1:one}. On the right the first $j$ factors give a constant bound. Thus $h_j$ is the $j$th moment of the image $\eta$ of $\dd\lambda(y)/\Pi(y/45)$ under $t=y/45$.

Conversely, if $\eta$ represents the $h_j$, monotone summation and \eqref{I:p1:one} give
\[
 \int\Pi\dd\eta=\beta,\qquad
 \int\frac{\Pi(t)}{1+a_it}\dd\eta(t)=B_i,\qquad
 \int(45t)^j\Pi(t)\dd\eta(t)=K_j .
\]
This proves (2) and (1). The first identity gives $\eta$ a finite exponential moment in $\sqrt t$ of every rate below $\pi\sqrt{45}$. The law obtained by assigning the two signs to $\sqrt t$ equally is determined by its moments, since its Fourier transform is analytic in a strip. This proves uniqueness. The support is infinite by the factorial growth of $K_j$. In \eqref{I:p1:one} the resulting moment forms are strictly positive in every dimension, so the proof of Theorem~\ref{I:p1:main} applies.

The probability $\Pi\dd\eta/\beta$ gives (4), since at parameter $t$ the probability of the exact set $J$ is $t^{|J|}\prod_{i\in J}a_i/\Pi(t)$. The random set is finite almost surely since $\sum a_i<\infty$. Conversely, dividing the mixing law by $\Pi$ and multiplying by $\beta$ recovers all the moments $h_j$.

Finally the cosine transform of $\eta$ in the variable $\sqrt{45t}$ agrees with $\Psi(iy)$ by its Taylor series and analytic continuation. Conversely a positive definite $\Psi(iy)$ is the Fourier transform of a positive measure. Its derivatives of even order at zero give moments $45^jh_j$ by symmetric differences. Indeed Fatou's lemma applied to $(2\sin(sx/2)/s)^{2j}$ first gives finiteness, and dominated convergence gives equality. The image under $x\mapsto x^2/45$ proves (3).
\end{proof}

\begin{corollary}\label{I:p2:haus}
Each of the following is equivalent to Theorem~\ref{I:p2:equivalent}(2).
\begin{enumerate}
\item The minors in Theorem~\ref{I:p1:main} are positive in every order.
\item Just for the singletons $S=\{x_i\}$, $i<\infty$, the two Hankel forms with entries $U_{j+k}(x_i)$ and $U_{j+k+1}(x_i)$ are positive semidefinite in every size.
\item The following tests on the compact interval $[0,45]$ have zero negative mass at arbitrarily large orders.
\end{enumerate}
Let $\lambda_+$ be the image of $\nu$ under $t\mapsto45t$, restricted to $(45,\infty)$. Define a functional on fractions with denominator $P(y)=\prod_{i=1}^6(1+y/i^2)$ by partial fractions,
\[
 \mathcal L(y^j)=K_j-\int y^j\dd\lambda_+,\qquad
 \mathcal L((1+y/i^2)^{-1})=B_i-\int\frac{\dd\lambda_+}{1+y/i^2}
                    \quad(1\le i\le6).
\]
The negative mass at order $n$ is $\sum_{k=0}^n\max(0,-b_{n,k})$, where
\[
 b_{n,k}=\binom nk\mathcal L\left(\frac{(y/45)^k(1-y/45)^{n-k}}{P(y)}\right).
\]
One negative entry gives a lower bound by its modulus at every later order.
\end{corollary}
\begin{proof}
The first condition implies the second by the principal minors. The Stieltjes moment theorem gives a measure $\lambda_i$ with moments $U_j(x_i)$ in the second condition. Then $(1+y/i^2)\dd\lambda_i$ has moments $K_j$ by the recursion. Theorem~\ref{I:p1:asym} gives a finite exponential moment in $\sqrt y$ at small positive rates, hence uniqueness as before. The common measure represents every $B_i$.

For such a representing measure $\lambda$ put $T(w)=w\int(1+w^2y)^{-1}\dd\lambda(y)$ in $\Rea w>0$. It has positive real part since each kernel is $1/(w^{-1}+wy)$. The bounded analytic function
\[
                  \frac{T(w)-w f(-45w^2)}{1+T(w)}
\]
in a small disc $|w-a|<a$ vanishes at all sufficiently small $1/i$. The sum of their distances to the circle diverges, so the Blaschke condition forces identity. Continuation gives equality throughout the right half-disc $45|w|^2<1/R$. Thus the transform of $\lambda$ agrees there with \eqref{I:p1:measure}. By Stieltjes inversion the restriction of $\lambda$ to $(45,\infty)$ is $\lambda_+$, since the circle and the terms at zero are analytic across the corresponding cut. Hence $\mathcal L$ integrates against the remaining positive measure.

Conversely degree elevation gives
\[
 b_{n,k}=\frac{n+1-k}{n+1}b_{n+1,k}
                    +\frac{k+1}{n+1}b_{n+1,k+1}.
\]
The column sums are one, so the negative mass is nondecreasing. Condition (3) makes all entries nonnegative. The Hausdorff moment theorem gives a positive measure $\alpha$ on $[0,45]$ with moments $\mathcal L(y^j/P)$. Then $P\dd\alpha+\dd\lambda_+$ gives all the $K_j$ and the first six values. For $i\ge7$ expand the compact part geometrically. By \eqref{I:p1:measure} the part left after subtracting the same tail from $f(45x)$ is analytic for $|x|<1/45$ with exactly those Taylor coefficients. Thus every $B_i$ is represented.
\end{proof}
\par\endgroup

\clearpage
\begingroup
\piece{II}{Stability of the Hankel minors under perturbation}{unitII}
\definecolor{ink}{RGB}{26,69,101}
\definecolor{sea}{RGB}{24,101,91}
\definecolor{rust}{RGB}{155,58,35}
\definecolor{mist}{RGB}{220,240,236}
\newcommand{\dd}{\,d}
\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\HH}{\mathbb H}
\newcommand{\pf}[1]{\hyperref[II:proof:#1]{p.\,\pageref*{II:proof:#1}}}
\newcommand{\markpf}[1]{\phantomsection\label{II:proof:#1}}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Ima}{\operatorname{Im}}
\tikzset{>=Latex,every node/.style={font=\small},ax/.style={->,ink!85,semithick},arcplot/.style={line width=1.1pt,line cap=round,line join=round,ink}}

\newcommand{\cL}{\mathcal L}
\newcommand{\ddm}{\,d\mu}
\newcommand{\Hh}{H}

\section{Positivity under perturbation}
Consider an expansion whose coefficients are moments up to a convergent series,
\[
     c_n=\int_0^\infty t^n\ddm(t)+a_n,\qquad |a_n|\le C R^n .
\]
The positive measure $\mu$ has unbounded support and finite moments of every order. All sequences in the paper are real. The perturbation is negligible relative to each high moment. In a minor the moments cancel, and the order up to which positivity persists depends on the decay of the measure.

Write $H_N(c)=(c_{N+i+j})_{i,j\ge0}$. We take rows and columns in increasing order, allowing arbitrary gaps.
\begin{maintheorem}\label{II:model}
For $\ddm=e^{-t^\alpha}\dd t$, $\alpha>0$, put
\[
 h_\alpha(m)=
 \begin{cases}
 1&\alpha<1/2,\\
 \log(2m)&\alpha=1/2,\\
 m^{1-1/(2\alpha)}&\alpha>1/2 .
 \end{cases}
\]
For $N\ge C_1 h_\alpha(m)$ every minor of $H_N(c)$ through order $m$ is strictly positive. The constant depends only on $\alpha,C,R$.

If $\alpha\ge1/2$, take $a_n=-\epsilon(-1/2)^n$ with any $\epsilon>0$. For all sufficiently large $m$ and every integer $0\le N\le c_1 h_\alpha(m)$, an order-$m$ minor of $H_N(c)$ is negative.
\end{maintheorem}
The critical exponent is the one at which the Stieltjes moment problem changes from indeterminate to determinate. For the unshifted Hamburger problem, Berg, Chen and Ismail \cite{bci} characterized indeterminacy by a uniform positive lower bound on the least eigenvalues. Here both the shift and the size can vary. At the critical exponent the largest guaranteed order is exponential in the shift.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=.94cm]
\begin{scope}[shift={(0,.6)}]
\draw[ax](-.1,0)--(6,0)node[right]{$t$};
\draw[ink!65] (1.23,0) circle(.79);
\draw[sea,very thick](2.84,0)--(5.6,0);
\draw[ink!65,dashed](1.23,-.94)--(1.23,1.95);
\fill[rust](.65,.31)circle(2pt)node[above left]{$z$};
\draw[->,rust,thick](.76,.39) ..controls(2,2.07) and (3.32,1.73)..(3.69,.81);
\fill[mist] (2.87,0)--(2.87,1.52) ..controls (3.1,.43) and (3.57,.19)..(5.6,.09) --(5.6,0)--cycle;
\draw[sea,thick](2.87,1.52) ..controls (3.1,.43) and (3.57,.19)..(5.6,.09);
\draw[sea,very thick](2.84,0)--(5.6,0);
\node[below]at(2.84,0){$B$};\node[below]at(5.6,0){$X^2$};
\node[above,sea]at(4.85,.39){$\omega_z$};
\node[ink]at(3.2,2.26){$\log|P(z)|\ \le\ \int\log |P|\,d\omega_z+O(m/X)$};
\node at(3.05,-1.22){harmonic measure};
\end{scope}
\begin{scope}[shift={(7.85,.6)}]
\draw[ax](-.12,0)--(6.51,0)node[right]{$s$};
\foreach \x/\h/\a in {1/.56/1,2.15/.89/2,3.3/1.25/3,4.45/1.69/4,5.6/2.07/5}{
\draw[ink,thick](0,\h)--(\x,\h);
\fill[sea](\x,\h)circle(1.65pt);
\draw[sea,dotted](\x,0)--(\x,\h);
\node[below]at(\x,0){$2^{\a}$};}
\node[anchor=west,ink,fill=white,inner sep=1pt]at(2.43,.49){$\cos(d_j\theta_j)$};
\node[anchor=west,rust,fill=white,inner sep=1pt]at(3.61,1.19){$+\ i\cos(\theta_j/2)$};
\node[anchor=west,rust,fill=white,inner sep=1pt]at(4.25,.64){$\cdot\sin(d_j\theta_j)$};
\node at(3.06,-1.22){one factor on each scale};
\end{scope}
\end{tikzpicture}
\caption{Two estimates for the same evaluation. On the left the cost of the weight is its logarithm averaged over the interval. On the right the factors have modulus at most one for $s=\sqrt t\le2^j$. At a negative evaluation point their logarithmic gains add. The scale on the right is schematic.}\label{II:fig:scales}
\end{figure}

\subsection{A logarithmic integral}
Let $Q$ be positive and nondecreasing on $[1,\infty)$ and assume
\begin{equation}\label{II:doubling}
        1<b\le Q(2s)/Q(s)\le B_0<\infty \qquad (s\ge1).
\end{equation}
Write $X=2^J$ for the largest dyadic number at least one with $Q(X)\le m$, taking $X=1$ if necessary. Put
\begin{equation}\label{II:cost}
      H(m)=1+\int_1^X Q(s)\frac{\dd s}{s^2}
        \ \asymp\ 1+\sum_{j=1}^J 2^{-j}Q(2^j).
\end{equation}
Here and below $\asymp$ allows constants independent of $m,N$. For $Q(s)=s^{2\alpha}$ this is the function in Theorem~\ref{II:model} up to constants.

\begin{maintheorem}\label{II:general}
Suppose $\ddm(t)\ge e^{-Q(\sqrt t)}\dd t$ for all sufficiently large $t$. The positivity assertion in Theorem~\ref{II:model} holds with $H(m)$ in place of $h_\alpha(m)$. If $H(m)\to\infty$ and $\ddm(t)\le e^{-Q(\sqrt t)}\dd t$ for all sufficiently large $t$, the negative-minor assertion holds on scale $H(m)$.
\end{maintheorem}
The bounds are independent. By \eqref{II:doubling}, $Q$ and $cQ$ give the same scale for $c>0$. Thus $Q(s)=s/(\log s)^\gamma$ at infinity gives a bounded shift for $\gamma>1$, order $\log\log m$ for $\gamma=1$, and order $(\log m)^{1-\gamma}$ for $\gamma<1$.

\begin{center}\small
\renewcommand{\arraystretch}{1.12}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.29\linewidth}>{\raggedright\arraybackslash}Xr@{}}
\toprule \textbf{Subject}&\textbf{Result}&\textbf{Proof}\\ \midrule
Theorems~\ref{II:model}, \ref{II:general}&Sharp shift for all row and column choices&\pf{upper}, \pf{lower}\\
Theorem~\ref{II:remainders}, Cor.~\ref{II:grid}&Mixed derivatives and initial grid values&\pf{upper}\\
Theorem~\ref{II:criterion}&Criterion for a shift independent of size&\pf{criterion}\\
Theorem~\ref{II:finite}, Cor.~\ref{II:rigid}&A compact test for all orders on a grid&\pf{finite}\\
Theorem~\ref{II:observed}&Sharp distance to failure of representation&\pf{observed}\\
Corollaries~\ref{II:195}--\ref{II:cosine}&Bernstein errors and the Fourier test&\pf{195}, p.\,\pageref{II:cosine}\\
\bottomrule
\end{tabularx}
\end{center}
\section{Remainders and their divided differences}
Write $A(z)=\sum a_nz^n$ and $c_n$ as in the introduction. For small $x\ge0$ put
\[
 F(x)=A(-x)+\int\frac{\ddm(t)}{1+xt},\qquad
 U_N(x)=(-x)^{-N}\left(F(x)-\sum_{j<N}c_j(-x)^j\right),\quad U_N(0)=c_N .
\]
For $N=0$ use $U_0=F$. Given $\mathbf x=(x_0,\ldots,x_r)$ let
$D_N(\mathbf x)=(-1)^r[x_0,\ldots,x_r]U_N$, with repeated nodes interpreted by continuity.
\begin{maintheorem}\label{II:remainders}
Under the lower bound on $\mu$ in Theorem~\ref{II:general} there are $x_*>0$ and $C_*>0$ such that each minor $M(\mathbf x)$ of order $m$ of
\[
                     (D_{N+i+j}(\mathbf x))_{i,j\ge0}
\]
satisfies $(-1)^{|\ell|}\partial^\ell M(\mathbf x)>0$ for all multi-indices $\ell$ and $0\le x_i\le x_*$ whenever $N+r\ge C_*H(m)$. In fact one may add the least row and least column indices to $N+r$.
\end{maintheorem}
Thus a high divided difference alone suffices even when $N=0$. For instance, for a density comparable at infinity to $t^\gamma e^{-c\sqrt t}$ with $c>0$, one can take every $m\le\exp(c'(N+r))$ once $N+r$ is large, irrespective of $\gamma$.

\subsection{Polynomial evaluation on a disc}
Choose $R_0>\max(1,R)$ and $B>8R_0$ large enough that the lower bound holds past $B$. On polynomials, and on the rational functions below, write
\[
  \cL(g)=\int g\ddm+\int_{|z|=R_0}g(z)\dd\tau(z),
    \qquad \dd\tau(z)=A(1/z)\frac{\dd z}{2\pi i z}.
\]
Then $\cL(t^j)=c_j$. Geometric division followed by differencing gives
\begin{equation}\label{II:rep}
 D_N(\mathbf x)=\cL\left(\frac{t^{N+r}}{\prod_{i=0}^r(1+x_it)}\right).
\end{equation}

\begin{lemma}\label{II:eval}
For any polynomial $P$ of degree below $m$,
\[
    \max_{|z|\le R_0}|P(z)|^2\le e^{C_2 H(m)}
                    \int_B^\infty\frac{|P(t)|^2}{1+t}\ddm(t).
\]
\end{lemma}
\begin{proof}
For bounded $m$ use equivalence of norms, so assume $X^2\ge 4B$. Map the unit circle onto $[B,X^2]$ by
\[
       T(\zeta)= B+\tfrac14(X^2-B)(2-\zeta-\zeta^{-1}).
\]
For $T(\xi)=z$, $|\xi|<1$, we have $1-|\xi|\asymp X^{-1}$ and $|\arg\xi|\le C/X$ uniformly, by solving $(1-\xi)^2/\xi=4(B-z)/(X^2-B)$. Let $\omega_z$ be the image of Poisson measure at $\xi$. The submean inequality for $\log|\zeta^{m-1}P(T(\zeta))|$ gives
\[
           \log|P(z)|\le\int\log|P|\dd\omega_z+O(m/X).
\]
Here $m/X=O(H(m))$ by \eqref{II:doubling} and the last term in \eqref{II:cost}. On folding to $0<\theta<\pi$ the angular density is at most $CX/(1+X^2\theta^2)$. Since $\sqrt{T(e^{i\theta})}\le C(1+X\theta)$, integration and \eqref{II:doubling} give
\[
 \int Q(\sqrt t)\dd\omega_z\le C H(m),\qquad
 \int\left(\log(1+t)+\log^+\frac{\dd\omega_z}{\dd t}\right)\dd\omega_z\le C .
\]
For the last bound divide the angular density by $(X^2-B)\sin\theta/2$. On $(0,\pi/2)$ the positive logarithm is bounded by $C+\log^+(1/(X\theta))$, and at the other end use $C+|\log(\pi-\theta)|$. Jensen's inequality with respect to $\omega_z$ applied to $|P|^2 e^{-Q(\sqrt t)}(1+t)^{-1}\dd t/\dd\omega_z$ proves the lemma.
\end{proof}

\subsection{From squares to minors}
\begin{proof}[Proof of Theorem~\ref{II:remainders} and the upper bound in Theorem~\ref{II:general}]\markpf{upper}
We can absorb the least indices into $N$. Take $x_*\le 1/(8R_0)$. For integers $b_i,l\ge0$ and any nonzero real polynomial of degree below $m$,
\begin{equation}\label{II:squares}
 \cL\left(P^2\,t^l\frac{t^{N+r}}{\prod_i(1+x_it)}
                         \prod_i\left(\frac t{1+x_it}\right)^{b_i}\right)>0.
\end{equation}
Indeed pair $r$ factors $t$ with denominators, leaving $(1+x_0t)^{-1}$. Each ratio $t/(1+x_it)$ has modulus at most $8R_0/7$ on the circle and is at least $4R_0$ on $[B,\infty)$. Each bare power of $t$ gains a factor at least eight there. Lemma~\ref{II:eval} bounds the absolute circle contribution relative to the ray by $C e^{C_2H(m)}2^{-N-r}$, which is less than one for $C_*$ large.

Let the row and column lists be $I,J$. Expand the determinant under the integral in \eqref{II:rep} and symmetrize. The resulting integrand for $m!M$ is
\[
  \Delta(t)^2\,s_I(t)s_J(t)
       \prod_{k=1}^m\frac{t_k^{N+r}}{\prod_{i=0}^r(1+x_i t_k)}.
\]
Here $\Delta=\prod_{k<l}(t_l-t_k)$ and $s_I=\det(t_k^{I_l})/\Delta$ is a Schur polynomial, with nonnegative coefficients by the tableau formula. Differentiation by $x_i$ to order $\ell_i$, with sign $(-1)^{\ell_i}$, multiplies this by $\ell_i!$ times the complete homogeneous symmetric polynomial of degree $\ell_i$ in $t_k/(1+x_it_k)$. Differentiation under the integral follows from the moment bounds.

Expand only these symmetric polynomials. In each term the integral of $\Delta^2$ is a tensor product of positive definite forms \eqref{II:squares}, one in each variable, applied to $\Delta$ twice. The degree of $\Delta$ in each variable is $m-1$, regardless of any gap or differentiation order. Hence every term is positive. At $r=x_0=0$ this includes the asserted upper bound.
\end{proof}

\subsection{Arbitrary early values on a sequence}
\begin{corollary}\label{II:grid}
Fix distinct positive $x_j\to0$. Assign arbitrary real values to $F(x_j)$ at finitely many nodes, using the original formula at all others. Keep the coefficients at zero. The positivity in Theorem~\ref{II:remainders} holds for every selection of distinct grid points with a constant depending on the grid and the data. Derivatives of all orders are allowed in the variables at sufficiently small nodes.
\end{corollary}
\begin{proof}\markpf{grid}
Subtract the Stieltjes integral. The remaining data extend to an analytic function $G$ on a disc about zero and disjoint discs about the finitely many nodes outside it. Use $A(-x)$ on the central disc and constants on the others. Choose the boundary circles $\Gamma$ at positive distance $d$ from zero and all nodes. In place of the circle part of \eqref{II:rep} use
\[
     \frac{(-1)^{N+r}}{2\pi i}\int_\Gamma
          \frac{G(\zeta)\dd\zeta}{\zeta^N\prod_i(\zeta-x_i)} .
\]
Indeed $D_N=(-1)^{N+r}[0^{(N)},\mathbf x]F$ with $N$ copies of zero, so this is the Cauchy formula for the analytic part. This amounts to using $t=-1/\zeta$ with measure $G(\zeta)\dd\zeta/(2\pi i\zeta)$.

Take $R_0>\max(1,1/d)$ and $B>8R_0$. The paired factors on the circles are bounded by $1/d$. On the ray past $B$ they exceed $4R_0$ for $x_i\le1/(8R_0)$, and have a fixed positive lower bound at every other node. Only boundedly many of the latter occur, each at most once. The unpaired denominator costs at most a constant times $1+t$ on the ray. The comparison in \eqref{II:squares} follows with a new constant, including differentiation at the small nodes. The determinant proof is unchanged.
\end{proof}

\section{A rank-one perturbation that forces the shift}
We construct polynomials small on the ray with a prescribed value at $-1/2$. On one scale the Chebyshev polynomial gains a factor $\cosh u$ outside its interval. When the scale is near critical, many $u$ can be small. Summing $\log\cosh u$ would then count only their squares. We retain the sine term in Figure~\ref{II:fig:scales} until after multiplying the factors.

\begin{lemma}\label{II:construction}
Assume the upper density bound of Theorem~\ref{II:general} and $H(m)\to\infty$. There are $c_2,c_3>0$ such that for all sufficiently large $m$ and $0\le n\le c_2H(m)$ a real polynomial $P$ of degree below $m$ satisfies
\[
 P(-1/2)=1,\qquad
          \int t^n P(t)^2\ddm(t)\le 2^{-n} e^{-c_3 H(m)} .
\]
\end{lemma}
\begin{proof}
Set $k=\max(1,\lceil n/2\rceil)$, $S_j=2^j$ for $1\le j\le J$, and
\[
 d_j=\lfloor\epsilon Q(S_j)/k\rfloor,\quad
 D=\sum_{j=1}^J d_j/S_j .
\]
Choose $\epsilon>0$ small, then $c_2$ sufficiently small in terms of $\epsilon$. Doubling gives
\begin{equation}\label{II:budget}
         2k\sum_j d_j\le C\epsilon m<m,\qquad
         D\ge c\epsilon H(m)/k-2 .
\end{equation}
In particular $D$ can be made larger than any fixed constant throughout the indicated range.

Write $\cos\theta_j=1-2t/S_j^2$. For $0\le t\le S_j^2$ form
\[
  F_j^\pm(t)=\cos(d_j\theta_j)
             \ \pm\ i\cos(\theta_j/2)\sin(d_j\theta_j).
\]
The first term is a polynomial in $t$ of degree $d_j$. For $d_j>0$ the second, apart from $\pm i$, is
$2(\sqrt t/S_j)(1-t/S_j^2)U_{d_j-1}(1-2t/S_j^2)$ with $U$ the Chebyshev polynomial of the second kind. Thus
\[
                E(t)=\tfrac12\left(\prod_j F_j^+(t)+\prod_j F_j^-(t)\right)
\]
is a real polynomial of degree at most $2\sum_jd_j$. Indeed odd powers of $\sqrt t$ cancel, and a nonconstant factor has degree at most $2d_j+1$ in $\sqrt t$.

Each factor has modulus at most one on its own interval. For $t>S_j^2$ the polynomial formulas give $|F_j^\pm(t)|\le (C t/S_j^2)^{2d_j}$ by the Chebyshev recurrence. For $s=\sqrt t\ge1$,
\begin{equation}\label{II:real}
 \log |E(t)|\le\frac{C\epsilon}{k}
       \sum_{S_j<s} Q(S_j)(1+\log(s/S_j))
                         \le C'\epsilon Q(s)/k .
\end{equation}
The last sum is bounded by grouping the dyadic scales backwards from $s$ and using $b>1$.

At $t=-x$, $0<x\le1/2$, write $u_j=2d_j\operatorname{arsinh}(\sqrt x/S_j)$ and $v_j=\sqrt{1+x/S_j^2}$. The two factors become
$\cosh u_j\pm v_j\sinh u_j$ in some order, consistent across all $j$. The larger lies between $e^{u_j}$ and $e^{v_j u_j}$, by logarithmic differentiation. The modulus of the smaller divided by the larger is at most
$\max(e^{-2u_j},(v_j-1)/(v_j+1))$. The second entry is below $1/10$. Thus the ratio of the products is at most $\max(e^{-2\sum u_j},1/10)$. Since $\sum u_j\asymp\sqrt x D$, we obtain
\[
            E(-1/2)\ge c e^{cD},\qquad |E(-x)|\le e^{C\sqrt x D}.
\]

Choose $0<d<1/4$ so small that $C\sqrt d<c/2$. To compensate for the power $t^n$, set
\[
   P(t)=\left(\frac{E(t)-E(-d)}{E(-1/2)-E(-d)}
                     \frac{d-1/2}{t+d}\right)^k .
\]
The quotient is polynomial. From \eqref{II:budget} and \eqref{II:real}, for $t\ge0$,
\[
  t^n |P(t)|^2\le C_d^k
       \exp\{-c' kD + 2C'\epsilon Q(\max(1,\sqrt t))\},
\]
since $n\le2k$. First choose $\epsilon$ so that $2C'\epsilon<1/2$. The increasing exponential is integrable against $\mu$ by \eqref{II:doubling} and the upper density bound. Now choose $c_2$ small enough to absorb $C_d^k2^n$ and the loss $2k$ in \eqref{II:budget}. This proves the claim.
\end{proof}

\begin{proof}[Proof of sharpness and of Theorem~\ref{II:model}]\markpf{lower}
Let $n$ be the first even integer at least $N$. In rows $n-N,\ldots,n-N+m-1$ and columns $0,\ldots,m-1$ the matrix is a positive definite moment block minus $\epsilon 2^{-n}vv^\top$ with $v_j=(-1/2)^j$. The polynomial in Lemma~\ref{II:construction} gives a strictly negative quadratic form for $N\le c_2 H(m)/2$ and large $m$. Only one eigenvalue can be nonpositive, so the determinant is negative. This proves Theorem~\ref{II:general}. Taking $Q(s)=s^{2\alpha}$ gives Theorem~\ref{II:model}.
\end{proof}

\begin{corollary}\label{II:least}
Under both density bounds, possibly with different constant multiples of $Q$, let $\lambda_m$ be the least eigenvalue of the unperturbed moment block with rows and columns $0,\ldots,m-1$. If $H(m)\to\infty$, then
$-\log\lambda_m\asymp H(m)$. Otherwise $\inf_m\lambda_m>0$.
\end{corollary}
\begin{proof}
Use Lemma~\ref{II:eval} on the unit circle and Parseval. For the reverse bound take $n=0$ in Lemma~\ref{II:construction}. Evaluation at $-1/2$ has norm at most $2/\sqrt3$ on coefficient space.
\end{proof}

\section{Stability in every order}
The next criterion uses only the moments. A Hamburger moment problem is indeterminate if two distinct positive measures on the real line have its moments.

\begin{maintheorem}\label{II:criterion}
For any $\mu$ as in the introduction the following are equivalent.
\begin{enumerate}
\item For every real sequence of at most geometric growth added to its moments, some shift gives strict positivity of all minors.
\item For every $B>0$ there is an integer $l\ge0$ such that
$\mathbf 1_{[B,\infty)}(t)t^l\ddm(t)$ has an indeterminate Hamburger moment problem.
\item For every analytic germ $A$ real at real arguments, Theorem~\ref{II:remainders} holds for all sufficiently large $N$, independently of $m$ and $r$.
\end{enumerate}
The stronger assertion in (3) with a threshold on $N+r$ alone holds if and only if for every $B>0$ the measure $\mathbf 1_{[B,\infty)}\mu/(1+t)$ has an indeterminate Hamburger moment problem.
\end{maintheorem}
\begin{proof}\markpf{criterion}
The third condition implies the first. For the converse implication from the first to the second subtract the moments below $B$ and those of a unit atom at $-1$. Pass to an even shift $l$ at least as large as the one given by the first condition. The resulting positive Hankel form has a representing measure on $\RR$ by the Hamburger theorem \cite{akh}. Adding back the atom gives a second representation of the weighted tail.

Assume the second condition. Take $B>8R_0$ and write $\lambda=\mathbf 1_{[B,\infty)}t^l\mu$. There is a nonreal $z_0$ with $\Rea z_0<-R_0$ at which the Cauchy transforms of two solutions differ, by uniqueness of the Cauchy transform. Their difference on the integral of $P(t)/(t-z_0)$ equals $P(z_0)$ times that difference by polynomial division. Cauchy--Schwarz thus gives $|P(z_0)|\le C\|P\|_{L^2(\lambda)}$. The same bound holds on $|z|\le R_0$, since each orthonormal polynomial for $\lambda$ has its zeros in $[B,\infty)$ and is bounded on the disc by its modulus at $z_0$. Sum the squared moduli to compare the norms of evaluation.

In \eqref{II:squares} reserve $l+1$ bare powers from $N$ on the ray. Together with $(1+x_0t)^{-1}$ these dominate $c t^l$ on $[B,\infty)$. Each remaining bare or paired power gives the same gain over the circle as before, so sufficiently large $N$ works in all orders.

If the last indeterminacy condition holds, use the evaluation bound for $\mathbf 1_{[B,\infty)}\mu/(1+t)$ directly. All $N+r$ powers are then available. Conversely subtract the same compact part and atom as above. Set $N=0$ and take a sufficiently large even $r$ and all nodes equal to a fixed $0<x<\min(1,x_*)$. Positivity at every size gives
\[
     \int_B^\infty |P(t)|^2\frac{\ddm(t)}{1+t}
    \ \ge\ c_{x,r}\int_B^\infty |P(t)|^2\frac{t^r\ddm(t)}{(1+xt)^{r+1}}
    \ \ge\ \frac{c_{x,r}}{(1-x)^{r+1}} |P(-1)|^2 .
\]
Subtract an atom at $-1$ of the indicated mass from the moment functional and apply the Hamburger theorem as before.
\end{proof}

\subsection{The compact part of a representation}
The approximate Carleman theorem reduces the representation problem to a compact interval.

\begin{corollary}[Chalendar--Partington and Hausdorff]\label{II:rigid}
Suppose $\sum_{n\ge1} m_n^{-1/(2n)}=\infty$ for $m_n=\int t^n\ddm(t)$. For any $R>0$ with $a_n=O(R^n)$, the following are equivalent.
\begin{enumerate}
\item The $c_n$ are Stieltjes moments.
\item The numbers $d_n=a_n+\int_{[0,R]} t^n\ddm(t)$ are moments of a positive measure on $[0,R]$.
\item For $u_n=d_n/R^n$ we have $(-1)^k\Delta^ku_n\ge0$ for all $k,n\ge0$, where $\Delta u_n=u_{n+1}-u_n$.
\end{enumerate}
The representing measure in (1) is unique and coincides with $\mu$ on $(R,\infty)$. Its Stieltjes transform $\int(1+xt)^{-1}\dd\lambda(t)$ equals $F(x)$ for $0\le x<1/R$.
\end{corollary}
\begin{proof}\markpf{rigid}
The equivalence of (2) and (3) is Hausdorff's theorem. Adding the tail to a solution of (2) gives (1) and the transform formula by a geometric series.

Conversely, if $\lambda$ represents the $c_n$ on $[0,\infty)$, the $n$th moment of $\mu+\lambda$ is $2m_n+a_n\sim2m_n$, since $m_n^{1/n}\to\infty$. The difference of moments is $O(R^n)$. The approximate Carleman theorem of Chalendar and Partington \cite[Theorem 4.1]{cp} therefore puts the support of $\lambda-\mu$ in $[0,R]$. Restriction gives (2), and compact moment uniqueness gives the rest.
\end{proof}

\subsection{A single test including the exceptional data}
Fix $R>0$ as in Corollary~\ref{II:rigid}, with its Carleman hypothesis. On a grid of distinct positive nodes tending to zero suppose the data agree with $F$ whenever $x<1/R$. Choose $R$ so that $1/R$ is off the grid. Write $y_1,\ldots,y_h$ for the finitely many nodes above $1/R$, and $f_i$ for the prescribed values there. Put
\[
       P(t)=\prod_{i=1}^h(1+y_i t),\qquad
       d_j=c_j-\int_{(R,\infty)}t^j\ddm(t).
\]
The following functional is specified by partial fractions on rational functions with denominator $P$ by the values
\[
    L(t^j)=d_j,\qquad
    L((1+y_i t)^{-1})=f_i-\int_{(R,\infty)}\frac{\ddm(t)}{1+y_i t}.
\]
Define $v_j=R^{-j}L(t^j/P(t))$ and, for $0\le k\le n$, set
\begin{equation}\label{II:haus}
        b_{n,k}=\binom nk(-1)^{n-k}\Delta^{n-k} v_k,\qquad
        h_n=\sum_{k=0}^n\max(0,-b_{n,k}).
\end{equation}

\begin{maintheorem}\label{II:finite}
The following assertions are equivalent.
\begin{enumerate}
\item For every finite nonempty selection of distinct grid nodes, possibly including zero, every minor of $(D_{i+j}(\mathbf x))_{i,j\ge0}$ is strictly positive.
\item For each singleton consisting of zero or an exceptional node $y_i$, the two matrices $(U_{k+l}(x))_{k,l\ge0}$ and $(U_{k+l+1}(x))_{k,l\ge0}$ are positive semidefinite on finitely supported vectors.
\item The nondecreasing numbers $h_n$ tend to zero.
\end{enumerate}
When these hold, a unique positive measure represents the coefficients and all grid values simultaneously by its moments and its Stieltjes transform.
\end{maintheorem}

\begin{proof}\markpf{finite}
The first assertion implies the second by the principal minor test. Under the second, the two Hankel forms give a Stieltjes representation at every indicated singleton by the Stieltjes moment theorem \cite{akh}. At zero let the representing measure be $\lambda$. For $x=y_i$ let it be $\lambda_i$. Since $c_j=U_j(y_i)+y_i U_{j+1}(y_i)$, the measure $(1+y_i t)\dd\lambda_i$ represents $c_j$. By Corollary~\ref{II:rigid} it equals $\lambda$, whose restriction above $R$ equals that of $\mu$. Hence $L$ is integration against $\lambda$ on $[0,R]$.

The numbers $b_{n,k}$ are $L$ applied to the Bernstein basis polynomials of degree $n$ in $t/R$, divided by $P(t)$. Degree elevation gives
\[
        b_{n,k}=\frac{n+1-k}{n+1} b_{n+1,k}
                       +\frac{k+1}{n+1} b_{n+1,k+1}.
\]
Thus $h_n$ increases weakly for all data and vanishes for the positive representation just obtained.

Conversely (3) makes every $b_{n,k}$ nonnegative. By Hausdorff's theorem there is a positive measure $\alpha$ on $[0,R]$ with moments $R^jv_j$. Therefore $L$ is integration against $P\dd\alpha$ on its entire domain, since the functions $t^j/P$ span that domain. Add the original tail above $R$. This gives a measure with all the required moments and exceptional values. Corollary~\ref{II:rigid} gives all other values. Formula \eqref{II:rep} now holds with that positive measure alone. Its support is unbounded, so the squared Vandermonde argument proves strict positivity in every order.
\end{proof}

For example, if the data are at $x_n=n^{-2}$ and the analytic part has coefficients $O(45^j)$ with the formula valid for $n\ge7$, one takes $R=45$ and $P(t)=\prod_{i=1}^6(1+t/i^2)$. The six prescribed values enter only in the partial fractions. A single negative entry in \eqref{II:haus} gives a persistent obstruction, since all later negative masses are at least its modulus.

\section{A test using only the observed values}
Let $x_i>0$ be distinct and prescribe real $f_i$ at $1\le i\le m$. A representation means a finite positive measure $\lambda$ on $[0,\infty)$ such that $f_i=\int(1+x_it)^{-1}\dd\lambda(t)$. Put
\[
     z_i=-1/x_i,\quad a_i^*=\prod_{k\ne i}(1+x_k z_i)^{-1},\qquad
     u_j=\sum_i a_i^* f_i z_i^j\quad(0\le j<m).
\]
For $s=0,1$ set $d_s=\lfloor(m-1-s)/2\rfloor+1$ and define
\[
     A_s=(u_{j+k+s})_{0\le j,k<d_s},\qquad
     C_s=\left(\sum_i |a_i^*|\,|z_i|^s z_i^{j+k}\right)_{0\le j,k<d_s}.
\]
Ignore an empty matrix. The signs in $C_s$ retain the correlations between entries when one datum changes.

\begin{maintheorem}\label{II:observed}
If the $A_s$ are positive definite, the minimum support size of a representation is $\lceil m/2\rceil$. The distance in the maximum norm from these data to the set of data having no representation is
\begin{equation}\label{II:radius}
                   \min_{s=0,1}\min_{v\ne0}
                        \frac{v^\top A_s v}{v^\top C_s v}.
\end{equation}
For a bounded infinite sequence $f_i$ on a grid $x_i\to0$, a common representation exists if and only if both $A_s$ are positive semidefinite for arbitrarily long initial segments. If $\sum_i\sqrt{x_i}=\infty$, this representation is unique.
\end{maintheorem}

\begin{proof}\markpf{observed}
Let $P_m(t)=\prod_i(1+x_it)$. Partial fractions give
\[
       \frac{t^j}{P_m(t)}=\sum_i\frac{a_i^* z_i^j}{1+x_it},
                    \qquad 0\le j<m .
\]
Hence $u_j$ must be the moments of $\dd\lambda/P_m$. Conversely a finite atomic measure with these moments gives a representation by multiplication by $P_m$, since the $m$ fractions form a basis.

Put $d=d_0$. If $m=2d-1$, extend by one moment so that the shifted block of size $d$ is positive definite. Its leading block already is, so the Schur complement permits this. Now the moments through $2d-1$ define an inner product on polynomials of degree below $d$ and a positive definite self-adjoint operator $T$ there by $\langle Tp,q\rangle=L_m(tpq)$, where $L_m(t^j)=u_j$. We have $T^j1=t^j$ for $0\le j<d$. The spectral measure of $1$ therefore has all the required moments by splitting powers between the two arguments, using $T$ once more for the last moment. It has $d$ positive atoms, and fewer are impossible by the rank of $A_0$.

Each $C_s$ is positive definite by distinctness. Over a box $|\Delta f_i|\le r$ the smallest possible matrix in the positive semidefinite order is $A_s-rC_s$, attained at $\Delta f_i=-r\operatorname{sgn}(a_i^* z_i^s)$. Indeed each summand is a signed multiple of a rank-one positive matrix. Strict positivity suffices and a negative direction precludes representation, proving \eqref{II:radius}.

For arbitrarily long segments with semidefinite blocks, add $1/m$ times the data of a fixed positive measure with infinite support to get strict positivity. Let $\lambda_m$ represent these perturbed data. On the compactified half-line take a weak limit of a subsequence of $\dd\lambda_m/(1+x_1t)$, whose masses are bounded. The limit integrates $(1+x_1t)/(1+x_i t)$ to $f_i$ for every $i$, so has no mass at infinity since $x_1/x_i\to\infty$. Multiplying back by $1+x_1t$ gives a finite measure by Fatou's lemma and boundedness of $f_i$.

For uniqueness the function $z\int(1+z^2t)^{-1}\dd\lambda(t)$ has nonnegative real part on $\Rea z>0$, since the integrand is $1/(z^{-1}+zt)$. Map the right half-plane to the disc in both argument and value. Two such bounded analytic functions agreeing at the images of $\sqrt{x_i}$ agree identically by the Blaschke condition, since the distances to the circle have divergent sum. Stieltjes inversion proves uniqueness.
\end{proof}

Under the hypotheses of Theorem~\ref{II:finite} a common representation of the grid data also represents the $c_j$. Indeed along $x_i\to0$ its mass is $c_0$ by monotone convergence along a decreasing subsequence. Inductively, geometric division gives $U_j(x_i)=\int t^j(1+x_i t)^{-1}\dd\lambda$, so its $j$th moment is $c_j$. Thus the infinite test in Theorem~\ref{II:observed} is equivalent to the three tests in Theorem~\ref{II:finite}.

\subsection{The Bernstein approximation errors}
Let $E_k$ be the distance from $|x|$ to the polynomials of degree at most $k$ in the uniform norm on $[-1,1]$, and $B_i=2i E_{2i}$. The next result uses only polynomial alternation and the data test.
\begin{corollary}\label{II:195}
There are positive weights $w_k$ and distinct $t_k>0$ such that
\[
               B_i=\sum_{k=1}^{98}\frac{w_k}{1+t_k/i^2}
                          \qquad(1\le i\le195).
\]
The same holds after any perturbation of maximum norm at most $2^{-1213}$. In each case $98$ atoms are necessary. Replacing $B_i$ by $B_i+(-1)^i 2^{-1212}$ precludes any positive representation.
\end{corollary}

\begin{proof}\markpf{195}
We describe the integer certificate in \texttt{check\_grid.py}. For each $i$, \texttt{extrema.cpp} proposes an even polynomial $p$ of degree at most $2i$, scaled error $H_i$ and $i$ interior points of $[0,1]$, with denominator $2^{1700}$. Include the endpoints, numbering from zero, and put $v(x)=p(x)-x$. The computed $2i(-1)^jv(x_j)$ are within $2^{-1610}$ of $H_i$ at every point. The checker verifies disjoint interior brackets $x_j\pm2^{-1590}$ with opposite derivative signs at their ends and computed magnitudes between $2^{-1660}$ and $2^{-1200}$. Horner evaluation at the dyadic arguments loses at most $(i+1)2^{-1700}$ before scaling, since each multiplication rounds down by less than $2^{-1700}$ and the arguments have modulus at most one.

Descartes' rule gives at most $i$ positive roots of $v'$ and $i-1$ of $v''$. Thus every bracket contains one extremum and Rolle's theorem puts every positive zero of $v''$ between brackets. The variation of $v$ inside each bracket is below $2^{-2700}$. The uniform norm and alternation in $x^2$ now give $|B_i-H_i|<2^{-1600}$.

At $x_i=i^{-2}$ one has $a_i^*=2(-1)^{i-1}\binom{390}{195-i}/\binom{390}{195}$. For the data $H_i$ form $A_s-r C_s$ with $r=2^{-1213}+2^{-1600}$. After clearing a common positive factor, divide each row and corresponding column by the power of two given by half the diagonal bit length rounded up. Schur elimination encloses each entry between multiples of $2^{-1024}$, taking all endpoint products and dividing outwards by the positive pivot interval. All $98$ and $97$ pivots respectively have positive lower bounds. With $s=0$ and $r=2^{-1212}-2^{-1600}$, the first $97$ pivots stay positive and the last has negative upper bound. For the $B_i$ the alternating perturbation gives a matrix at most this last tested matrix in the positive semidefinite order. Theorem~\ref{II:observed} proves the result.
\end{proof}

\begin{corollary}\label{II:loewner}
Let $F(i^{-2})=B_i$ on the first $195$ nodes, allowing the perturbations of size $2^{-1213}$ in Corollary~\ref{II:195}. For any two disjoint increasing lists $x_1,\ldots,x_k$ and $y_1,\ldots,y_k$ of these nodes, both matrices
\[
   \left(\frac{F(y_j)-F(x_i)}{x_i-y_j}\right)_{i,j=1}^k,\qquad
   \left(\frac{x_iF(x_i)-y_jF(y_j)}{x_i-y_j}\right)_{i,j=1}^k
\]
have strictly positive determinant. This includes $k=97$ and arbitrary interlacing.
\end{corollary}
\begin{proof}
For $z=x,y$ form the $k$ by $98$ matrix $C_z$ with entries $(1+z_i t_l)^{-1}$. The two matrices are $C_x D C_y^\top$, with diagonal entries of $D$ equal to $w_l t_l$ and $w_l$, respectively. Order the atoms increasingly. Every maximal minor of either $C_z$ has sign $(-1)^{k(k-1)/2}$ by the Cauchy determinant formula. Cauchy--Binet gives the claim.
\end{proof}

\subsection{The inverse-square grid}
For $x_k=k^{-2}$ there is a second test using one fixed sequence of derivatives.
\begin{corollary}\label{II:cosine}
Suppose $\sum_{k\ge1}|f_k-\beta|<\infty$. The data have a common representation if and only if
\[
       \Psi(s)=\beta+2\sum_{k\ge1}(-1)^k(\beta-f_k)\cos(ks)
\]
is real analytic on $(-\pi,\pi)$ and $(\Psi^{(2j)}(0))_{j\ge0}$ is a Stieltjes moment sequence.
\end{corollary}
\begin{proof}
Write $P(t)=\sinh(\pi\sqrt t)/(\pi\sqrt t)$ with $P(0)=1$. If $\lambda$ represents the data then its mass is $\beta$ and
\begin{equation}\label{II:reconstruct}
         \Psi(s)=\int\cosh(s\sqrt t)\,\frac{\dd\lambda(t)}{P(t)} .
\end{equation}
Indeed the mean of the hyperbolic cosine on $[0,\pi]$ is $P(t)$ and its integral against $\cos(ks)\dd s/\pi$ is $(-1)^kP(t)t/(k^2+t)$. Fubini applies by the mean identity, so Fourier uniqueness gives \eqref{II:reconstruct} in the interior. The right side is analytic for $|\Rea s|<\pi$ and gives the stated moments.

Conversely let $\alpha$ represent the derivatives. The Taylor series has nonnegative coefficients, so its radius is at least $\pi$. Otherwise it has a singularity at the positive radius by Pringsheim's theorem, contrary to real analyticity there. Equivalently, expand about a positive point just inside that radius and interchange the two nonnegative sums at a point just beyond it. Thus $\Psi(s)=\int\cosh(s\sqrt t)\dd\alpha(t)$ in the interior. Taking the mean gives $\int P\dd\alpha=\beta$ by Tonelli. The same cosine integrals show that $P\dd\alpha$ represents the data.
\end{proof}

\begin{research}\label{question-3}
Does a single finite positive measure $\lambda$ on $[0,\infty)$ give $B_i=\int(1+t/i^2)^{-1}\dd\lambda(t)$ for every $i\ge1$? By Theorem~\ref{II:observed} such a measure would be unique. Equivalently, are both moment forms in Theorem~\ref{I:p2:equivalent} positive semidefinite for arbitrarily large even prefixes?
\end{research}
\begin{research}\label{question-4}
For $\ddm=e^{-\sqrt t}\dd t$ and $a_n=-(-1/2)^n$, let $N_m$ be the least shift making all minors through order $m$ positive. Does $N_m/\log m$ converge, and what is its limit? This requires polynomial evaluation at a fixed negative point for a weight whose exponent at zero grows with the logarithm of the degree.
\end{research}
\par\endgroup

\par\Needspace{7\baselineskip}


\begin{thebibliography}{99}\raggedright
\bibitem{graf} L. Grafakos, \href{https://grafakos.missouri.edu/preprints/pichorides.pdf}{Best bounds for the Hilbert transform on $L^p(\mathbb R^1)$}, \emph{Math. Res. Lett.} \textbf{4} (1997), 469--471.
\bibitem{lub} D. S. Lubinsky,
\href{https://lubinsky.math.gatech.edu/Research\%20papers/BrnstnDec05CA.pdf}{On the Bernstein constants of polynomial approximation},
\emph{Constr. Approx.} \textbf{25} (2007), 303--366.
\bibitem{npvy} F. Nazarov, F. Peherstorfer, A. Volberg and P. Yuditskii,
\href{https://arxiv.org/abs/0903.3652v1}{Asymptotics of the best polynomial approximation of $|x|^p$ and of the best Laurent polynomial approximation of $\operatorname{sgn}(x)$ on two symmetric intervals},
arXiv:0903.3652v1 (2009), Appendix~1, Conjecture~7.1.
\bibitem{vc} R. S. Varga and A. J. Carpenter, \href{https://www.math.kent.edu/~varga/pub/paper_150.pdf}{On the Bernstein conjecture in approximation theory}, \emph{Constr. Approx.} \textbf{1} (1985), 333--348.
\bibitem{akh} N. I. Akhiezer, \emph{The Classical Moment Problem and Some Related Questions in Analysis}, Oliver \& Boyd, Edinburgh, 1965.
\bibitem{bci} C. Berg, Y. Chen and M. E. H. Ismail, \href{https://arxiv.org/abs/math/9907110}{Small eigenvalues of large Hankel matrices. The indeterminate case}, \emph{Math. Scand.} \textbf{91} (2002), 67--81.
\bibitem{cp} I. Chalendar and J. R. Partington, \href{https://arxiv.org/abs/math/0703809}{Multivariable approximate Carleman-type theorems for complex measures}, \emph{Ann. Probab.} \textbf{35} (2007), 384--396.
\end{thebibliography}
\end{document}